\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[a4paper,margin=1.1in]{geometry}
\usepackage{booktabs}
\usepackage{enumitem}
\usepackage[colorlinks=true,linkcolor=black,citecolor=black,urlcolor=black]{hyperref}
\setlist{leftmargin=2.2em}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\qbin}[2]{\genfrac{[}{]}{0pt}{}{#1}{#2}}
\newcommand{\CT}{\operatorname{CT}}
\newcommand{\Rl}{\operatorname{rule}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Np}{\mathcal{N}^{+}}
\newcommand{\Nm}{\mathcal{N}^{-}}
\newcommand{\Qi}{(Q)_\infty}

\title[Negative coefficients of the Maass forms of Bringmann, Lovejoy and Rolen]{The negative coefficients of the $q$-hypergeometric Maass forms of Bringmann, Lovejoy and Rolen, for every $k$}
\author{Mario Klingemann}
\address{Munich, Germany}
\date{23 December 2026}

\begin{document}

\begin{abstract}
Bringmann, Lovejoy and Rolen attached Maass cusp forms of eigenvalue $1/4$ to four families $F_j(k,\ell;q)$ of $q$-hypergeometric series, whose coefficients are the positive Fourier coefficients of the forms, and asked for $q$-hypergeometric interpretations of the negative coefficients and for their relation to the series under $q\mapsto1/q$. For $k=1$ and the families $F_1$, $F_3$ an earlier paper gave the negative coefficients as two double sums. Here we treat every $k\ge1$ and all four families. We define an algebraic operation on the series, the rule: read the summand at $q=1/Q$ and replace the divergent sum over the last index by the value of a linear functional. The functional is determined by a three-term relation and two power series, and these are the two double sums of $k=1$. We prove that the rule, applied to the series of positive coefficients, gives the series of negative coefficients, for every $k$ and every component of the vector of Maass forms that contains the forms of $F_1$ and $F_3$; for the components that are not in the original families we first give $q$-hypergeometric series for the positive coefficients. For $F_2$ and $F_4$ the same holds with a two-term relation and with Ramanujan's functions $\sigma^*(Q^2)$ and $\sigma(-Q)$ as the two power series. All these statements are identities of formal power series between multiple sums and Hecke-type sums over a cone, and their proofs use formal power series only. Apart from the two Bailey pairs of Bringmann, Lovejoy and Rolen, which enter on the positive side, the identities are formalised in Lean~4.
\end{abstract}

\maketitle

\section{Introduction}

\subsection{The question}
Andrews, Dyson and Hickerson \cite{ADH} determined the coefficients of Ramanujan's series $\sigma(q)=\sum_{n\ge0}q^{n(n+1)/2}/(-q;q)_n$ and of its companion $\sigma^*(q)=2\sum_{n\ge1}(-1)^nq^{n^2}/(q;q^2)_n$ arithmetically, and Cohen \cite{Co} showed that they are the positive and the negative Fourier coefficients of one Maass form of eigenvalue $1/4$. Bringmann, Lovejoy and Rolen \cite{BLR} constructed four families $F_j(k,\ell;q)$, $k\ge1$, $1\le\ell\le k$, of $q$-hypergeometric multiple sums with the same property for the positive coefficients \cite[Theorem 1.1]{BLR}; for $k=1$ the families $F_2$ and $F_4$ contain $\sigma$ and $\sigma^*$. In the last section of their paper they ask for $q$-hypergeometric interpretations of the negative coefficients of their forms, whether these are related to the series by $q\mapsto1/q$ as $\sigma$ and $\sigma^*$ are, and for interpretations of the coefficients of the other components of the vectors in which their forms lie.

For $k=1$ and the families $F_1$, $F_3$ the first question was answered in \cite{K1}: the negative coefficients of the two forms are the double sums \eqref{eq:u0} below. The present paper treats every $k$ and all four families.

\subsection{The answer}
The series $F_j(k,\ell;q)$ do not converge for $|q|>1$, and for $k\ge2$ we do not know a convergent $q$-hypergeometric series for the negative coefficients. What we prove is that the negative coefficients are obtained from the \emph{same multiple sum}, read at $q=1/Q$, by one algebraic operation that we call the rule. At $q=1/Q$ the dependence of the summand on the last index $n$ is a factor $Q^{-n(n+1)}(Q;Q)_n$ times a Laurent polynomial in $Q^n$. The rule replaces the divergent sums $\sum_{n\ge0}Q^{jn}\,Q^{-n(n+1)}(Q;Q)_n$ by power series $u_j$ that satisfy the three-term relation which these sums satisfy formally; such a family is determined by $u_0$ and $u_{-1}$, and these are taken to be the two double sums of $k=1$. Then (Theorem \ref{thm:C}): for every $k$, the rule applied to $F_1(k,\ell;q)$ and to $F_3(k,\ell;q)$ is, up to sign, the series of negative coefficients of the same Maass form. The same is true for all $k(k+1)$ components of the vector, once $q$-hypergeometric series for their positive coefficients are given (Theorem \ref{thm:A}); there one Laurent polynomial has to be added, read at $q$ on one side and at $1/q$ on the other. For $F_2$ and $F_4$ the relation of the formal sums has two terms, the two power series are $-\tfrac12\sigma^*(Q^2)$ and $-\tfrac12Q\,\sigma(-Q)$, and the statement is the same without correction (Theorem \ref{thm:D}); it extends to the other forms of that family (Theorem \ref{thm:E}).

So the case $k=1$ carries the data for every $k$: two power series and a relation. The rule is a definition. Nothing is claimed about an analytic continuation of the series across the unit circle.

\subsection{The proofs in outline}
The statement about positive coefficients (Theorem \ref{thm:A}) is proved with the two Bailey pairs of \cite{BLR} and Bailey's lemma, specialised at points where a factor of the infinite product vanishes. The statements about the rule use neither Bailey pairs nor identities of Rogers--Ramanujan type. For the first family the steps are these.
\begin{enumerate}
\item \emph{Collapse.} The multiple sum of the rule is a sum over paths in a strip of $k$ heights. Cut at one vertex, it becomes a finite matrix of power series, applied to single sums over the values $u_{-\kappa}$, $\kappa\ge0$, with finitized characters at $1/Q$ as weights.
\item \emph{The values $u_{-\kappa}$ are moments.} By \cite{K1}, $u_{-\kappa}$ is the constant term of a product of two theta series and a double series against the continuous $q$-Hermite polynomial $H_\kappa$.
\item \emph{Orthogonality.} Paired with the theta series, the finitized characters sum to a difference of two monomials. The single sums become double sums over a quadrant with theta coefficients.
\item \emph{A product of two theta series.} The sum over the rows of the matrix of step 1 is a product of two theta series in other coordinates.
\item \emph{Folding.} The quadrant folds along its diagonal onto the cone of the negative coefficients; the diagonal is the edge of the cone and gets the weight $\tfrac12$.
\item \emph{The other components.} At $1/Q$ the weights of Theorem \ref{thm:A} satisfy recurrences that let them act on the rows of step 1; the correction polynomials arise here.
\end{enumerate}
For the second family step 2 is replaced by its analogue, which is proved here, and the cone has no points on its edge.

\subsection{Related work}
\emph{Negative coefficients and $q\mapsto1/q$.} Li, Ngo and Rhoades \cite[Definition 1.2]{LNR} define a renormalisation of a $q$-hypergeometric series $\sum_nH_n(q)$ whose coefficients are one half of the Fourier coefficients of a Maass form: if the terms $H_n(q^{-1})$, read as power series, tend to a power series $H_\infty(q^{-1})$, then the sum of the tails $\sum_n(H_n(q^{-1})-H_\infty(q^{-1}))$, corrected by a function that vanishes to infinite order at roots of unity, is expected to be minus the other half. They verify this for $\sigma$, where it gives $-\sigma^*$, and for one further series. The hypothesis is not satisfied by the series of \cite{BLR} as they are defined: at $q=1/Q$ the $n$-th term has a pole in $Q$ whose order grows quadratically with $n$ (it is $kn(n+1)$ for $F_1$, $F_2$ and $kn^2$ for $F_3$, $F_4$, for every $k\ge1$; computed for $k\le3$, compare \cite[(1.3)]{BLR}). Krauel, Rolen and Woodbury \cite[Theorem 1.1]{KRW} prove that ten series of \cite{LNR} are halves of Maass waveforms, and they record relations between the two halves under $q\mapsto q^{-1}$ that were found by computation, with the comment that ``the general phenomenon behind these relations remains a mysterious direction meriting further investigation'' \cite[Remarks (1)]{KRW}.

The first of the five questions at the end of \cite{BLR} asks for hypergeometric representations of the series of negative coefficients of their forms and whether these are related to the series $F_j$ as $\sigma^*$ is to $\sigma$; the authors add that they ``were unable to identify suitable Bailey pairs to make this idea work''. Theorems \ref{thm:C} and \ref{thm:D} answer the second half of this question, and the first half in the following form: the negative coefficients are given by the multiple sum of $F_j$ itself with the functional $\Lambda$ in place of the last summation, which is a representation, but not a $q$-hypergeometric series in the classical sense. Their second question, on the other components of the vector, is answered for the first family by Theorems \ref{thm:A} and \ref{thm:C}. Their questions 3) to 5) are not touched here.

\emph{Roots of unity.} Hikami and Lovejoy \cite[Theorem 1.2]{HL} relate the series of Kontsevich--Zagier type attached to torus knots at a root of unity to another $q$-series at the inverse root; for $\sigma$ and $\sigma^*$ the corresponding statement is in \cite[Corollary 4.2 and the proof of Corollary 4.3]{Co}. These are statements at roots of unity. The statements of the present paper are identities of formal power series in $Q$; what they imply at roots of unity is not studied here.

\emph{Recurrences.} We have not found, in the papers named in this section, a place where a divergent sum at $1/q$ is replaced by a power series through a recurrence. The nearest relatives are the recurrence of Fine in \cite[(3.2)]{LNR2}, which gives a value to certain series inside the unit disc whose terms do not tend to $0$, and the averaging of partial sums by which \cite{BLR} define $F_2$. For $k=1$ the rule and both theorems are in \cite{K1}.

\emph{The collapse.} The sources of Section \ref{sec:collapse} are named there: \cite{ABF}, \cite{FW}, \cite{BP1}, \cite{BP2}, \cite{Wa}. The nearest formulas in print are \cite[(3.19)]{BP1}, \cite[(4.6)]{BP2} and, most recently, \cite[(3.3)]{BD}, which contains identities of both papers \cite[Theorems 3.1 and 3.2]{BD} and is stated there with its proof announced for another place. In all of these a finite sum of Andrews--Gordon type with a linear term in the exponent is a sum of products of two finitized Andrews--Gordon sums, one at $q$ and one at $1/q$. In Proposition \ref{prop:collapse} the two factors are finitized characters of $M(k,k+1)$, and the sum is a part of theirs (Remark \ref{rem:lit}). We did not find the formula of Proposition \ref{prop:collapse} in the papers that cite \cite{BP1}, \cite{BP2}, \cite{Wa}, \cite{FW} or \cite{GIS} (searched in December 2026, by titles and abstracts); we do not claim it as new.

\subsection{Scope and status of the claims}
The identities of Theorems \ref{thm:A}, \ref{thm:C}, \ref{thm:D}, \ref{thm:E} are identities of formal series, and Sections 3 to 10 contain complete proofs. Three things are taken from the literature and are named where they enter: the two Bailey pairs of \cite[Lemma 3.1]{BLR}, used in the proof of Theorem \ref{thm:A} only; the theorem of Zwegers \cite{Zw} together with the criterion of \cite{BLR}, by which the cone sums are the two halves of the Fourier expansions of Maass forms (they are not used in any proof of an identity); and the results of \cite{K1} for $k=1$. The proofs of Theorems \ref{thm:C}, \ref{thm:D}, \ref{thm:E}, and that of Theorem \ref{thm:A} given the Bailey pairs, are formalised in Lean~4 with Mathlib (Section \ref{sec:comp}).

\section{Setting and results}\label{sec:setting}

\subsection{Conventions}
$q$ and $Q$ are indeterminates; $q$ is the variable of the positive coefficients and $Q$ that of the negative ones. We write $(x)_n=(x;q)_n=\prod_{i=0}^{n-1}(1-xq^i)$ where the base is $q$ and $(x)_n=(x;Q)_n$ where it is $Q$; other bases are written out. $\qbin{A}{B}$ is the Gaussian binomial coefficient in the base at hand, and it is $0$ unless $0\le B\le A$. For an expression $f(q)$ that is a Laurent polynomial in $q$, ``$f$ at $q=1/Q$'' is the Laurent polynomial $f(1/Q)$ in $Q$. Identities are identities in $\Z((q))$ or in $\Q((Q))$; a sum over infinitely many terms is meant in the sense that every coefficient receives contributions from finitely many terms only.

\subsection{The series of Bringmann, Lovejoy and Rolen}
Let $k\ge1$ and $1\le\ell\le k$, and put $\chi_r=1$ for $r<\ell$ and $\chi_r=0$ otherwise. For $b\in\{0,1\}$ the polynomials of \cite[(1.1)]{BLR} are
\begin{equation}\label{eq:H}
\begin{aligned}
H_n(k,\ell;b;q)&=\sum_{n=n_k\ge n_{k-1}\ge\dots\ge n_1\ge0}\ \prod_{i=1}^{k-1}q^{n_i^2+(1-b)n_i}\qbin{n_{i+1}-n_i+c_i}{n_{i+1}-n_i},\\
c_i&=\sum_{r\le i}(2n_r+\chi_r)-b\,i,
\end{aligned}
\end{equation}
so that $H_n(1,1;b;q)=1$. The series of the first two families are
\begin{equation}\label{eq:F13}
\begin{aligned}
F_1(k,\ell;q)&=\sum_{n\ge0}(-1)^nq^{n(n+1)/2}(q)_n\,H_n(k,\ell;0;q),\\
F_3(k,\ell;q)&=\sum_{n\ge1}(-1)^nq^{n(n+1)/2}(q)_{n-1}\,H_n(k,\ell;1;q).
\end{aligned}
\end{equation}

\subsection{Components and cone sums}
In Sections \ref{sec:setting} to 7 let $p=2k+3$, $p'=2k+1$ and $\beta=2k-2\ell+1$. A \emph{component} is a pair $(\alpha,\beta)$ of odd integers with $1\le\alpha\le2k+1$ and $1\le\beta\le2k-1$. For $(n,\nu)\in\Z^2$ put $X=2pn+\alpha$, $Y=2p'\nu+\beta$ and $c=\alpha^2/(8p)-\beta^2/(8p')$, and
\begin{align}
\Np_{(\alpha,\beta)}(q)&=\sum_{p'|X|>p|Y|}(-1)^{n+\nu}\,q^{X^2/(8p)-Y^2/(8p')-c},\label{eq:Np}\\
\Nm_{(\alpha,\beta)}(Q)&=\sum_{|X|\le|Y|}w\,(-1)^{n+\nu}\,Q^{Y^2/(8p')-X^2/(8p)+c},\qquad w=\tfrac12\text{ if }|X|=|Y|,\ w=1\text{ otherwise}.\label{eq:Nm}
\end{align}
The exponents are integers, bounded below, and each occurs finitely often.

By \cite[Theorems 2.4 and 2.6]{Zw} and \cite[Theorem 1.2 and Proposition 2.6]{BLR}, $q^{c}\Np_{(\alpha,\beta)}$ and $Q^{-c}\Nm_{(\alpha,\beta)}$ are, with the same constant in front, the series of positive and of negative Fourier coefficients of one Maass form $u_{\alpha,\beta}$ of eigenvalue $1/4$, for every component; the weight $\tfrac12$ on the edge $|X|=|Y|$ is the value $0$ of the sign function at $0$ in \cite[Definition 2.1]{Zw}. (For the forms of \cite{BLR} themselves $u_{\alpha,\beta}$ is a cusp form \cite[Theorem 1.1]{BLR}; for a general component this is not claimed.) By \cite[Theorem 2.4]{Zw} the vector of the $k(k+1)$ forms $u_{\alpha,\beta}$ is mapped to itself by $\tau\mapsto-1/\tau$; we do not use this. The forms of \cite{BLR} are those with $\alpha=2k+1$ and $\alpha=1$:
\begin{equation}\label{eq:pos}
\Np_{(2k+1,\beta)}(q)=F_1(k,\ell;q),\qquad \Np_{(1,\beta)}(q)=-F_3(k,\ell;q).
\end{equation}
These facts give the cone sums their meaning. No proof below uses them; \eqref{eq:pos} is contained in Theorem \ref{thm:A}.

\subsection{Two series for every component}
For $j\ge0$ and $m\ge1$ define Laurent polynomials in $x$ over $\Z[q,q^{-1}]$ by
\begin{align*}
\varphi_1(x)&=x,\qquad \varphi_{2j+3}(x)=x+\sum_{r=0}^{j}q^{-(r+1)(j-r)}\qbin{j+r+2}{2r+2}\,x^{-r}(x)_{r+1},\\
\psi_m(x)&=\sum_{r=0}^{m-1}q^{-r(m-1-r)}\qbin{m+r}{2r+1}\,x^{-r}(qx)_r,
\end{align*}
and for odd $1\le\alpha\le2k+1$, with $m=(p-\alpha)/2$,
\begin{align}
A_\alpha(k,\ell;q)&=\sum_{n\ge1}(-1)^nq^{n(n-1)/2}(q)_{n-1}\,\varphi_\alpha(q^n)\,H_n(k,\ell;1;q),\label{eq:A}\\
B_\alpha(k,\ell;q)&=\sum_{n\ge0}(-1)^nq^{n(n+1)/2}(q)_{n}\,\psi_m(q^n)\,H_n(k,\ell;0;q).\label{eq:B}
\end{align}
The first polynomials are $\varphi_3=1$, $\psi_1=1$, $\psi_2=1+x^{-1}$, so that $A_1=F_3$ and $B_{2k+1}=F_1$.

\begin{theorem}\label{thm:A}
Assume the two Bailey pairs of \cite[Lemma 3.1]{BLR}. For every $k\ge1$ and every component $(\alpha,\beta)$, with $d=(\alpha-\beta)/2$ and $e=(\beta-\alpha)/2$,
\[
A_\alpha(k,\ell;q)=-\Np_{(\alpha,\beta)}(q)-\sum_{i=1}^{d-1}q^{-i(d-i)},\qquad B_\alpha(k,\ell;q)=+\Np_{(\alpha,\beta)}(q)+\sum_{i=0}^{e}q^{-i(e-i)},
\]
where empty sums are $0$.
\end{theorem}

So every component has two $q$-hypergeometric series for its positive coefficients, and they are the series $F_3$ and $F_1$ with one more Laurent polynomial in $q^n$ in the summand. For $\alpha=2k+1$ and $\alpha=1$ the theorem is \eqref{eq:pos}.

\subsection{The lattice values of \texorpdfstring{$k=1$}{k = 1}}
Let
\begin{equation}\label{eq:u0}
u_0=\frac12\sum_{i,j\ge0}\frac{(Q)_{i+j}^2}{(Q)_i\,(Q)_j}\,Q^{i+j+1},\qquad u_{-1}=-\frac Q2\Bigl(1-\sum_{i+j\ge1}\frac{(Q)_{i+j-1}\,(Q)_{i+j}}{(Q)_i\,(Q)_j}\,Q^{i+j}\Bigr),
\end{equation}
two elements of $\tfrac12\Z[[Q]]$ ($u_0=\tfrac12Q+Q^2+\tfrac12Q^3+\dots$), and let $u_j\in\Q((Q))$, $j\in\Z$, be given by
\begin{equation}\label{eq:three}
u_j=1-Q^{j-1}u_{j-1}+Q^{j-2}u_{j-2}\qquad(j\in\Z).
\end{equation}
This is the relation that the divergent sums $s_j=\sum_{n\ge0}Q^{jn}\,Q^{-n(n+1)}(Q)_n$ satisfy formally: by $(Q)_n=(Q)_{n-1}(1-Q^n)$ and the shift $n\mapsto n+1$, $s_j=1+Q^{j-2}s_{j-2}-Q^{j-1}s_{j-1}$. The relation determines all $u_j$ from two of them, in both directions, and $u_j\in\tfrac12\Z[[Q]]$ for every $j$ (Lemma \ref{lem:lattice}). We call the $u_j$ the lattice values of $k=1$.

\begin{theorem}[\cite{K1}, Theorems 1.1 and 1.3]\label{thm:B}
For $k=1$,
\[
\Nm_{(3,1)}(Q)=-u_0,\qquad \Nm_{(1,1)}(Q)=-Q^{-1}u_{-1},
\]
and for every $\kappa\ge0$, with the notation of Section \ref{sec:rows},
\[
u_{-\kappa}=-\tfrac12\,Q^{\kappa/2}\,\CT\bigl[\Theta(z)\,E(z)\,H_\kappa(z)\,L(Q^{1/2}z)\bigr].
\]
\end{theorem}

In \cite{K1} the right sides of \eqref{eq:u0} are written with the Rogers--Szeg\H{o} polynomials $h_n=\sum_i\qbin{n}{i}$, the cone sums are $P_1=\Nm_{(3,1)}$ and $P_3=\Nm_{(1,1)}$, and the constant term in the second statement is the sequence $y_\kappa$: there $y_0=2P_1$, $y_1=2QP_3$ and $y_{\kappa+2}=Q^{\kappa+2}(y_\kappa+2)+Q\,y_{\kappa+1}$, which is \eqref{eq:three} for $-2u_{-\kappa}$.

\subsection{The rule}
Fix $k$, $\ell$ and $\alpha$. Expanding $H_n$ by \eqref{eq:H}, the series $B_\alpha(k,\ell;q)$ is a sum over $0\le n_1\le\dots\le n_{k-1}\le n$. Only the factor $i=k-1$ of the product in \eqref{eq:H} contains $n$, and
\[
(1/Q;1/Q)_n=(-1)^nQ^{-n(n+1)/2}(Q)_n,\qquad \qbin{N+c}{N}\text{ at }q=1/Q\ =\ Q^{-Nc}\,\frac{(Q^{N+1})_c}{(Q)_c}.
\]
Hence for every tuple $\mathbf n=(n_1,\dots,n_{k-1})$ there is a Laurent polynomial $R_{\mathbf n}(x)$ in $x$ with coefficients in $\Z((Q))$, given explicitly in Lemma \ref{lem:R}, such that the term of $B_\alpha$ with indices $(\mathbf n,n)$, at $q=1/Q$, is
\[
Q^{-n(n+1)}\,(Q)_n\,R_{\mathbf n}(Q^n)\qquad(n\ge n_{k-1}),
\]
and $R_{\mathbf n}(Q^n)=0$ for $0\le n<n_{k-1}$ (Lemma \ref{lem:R}). In the same way the term of $A_\alpha$ with indices $(\mathbf n,n)$, at $q=1/Q$, is $Q^{-n^2}(Q)_{n-1}\,R_{\mathbf n}(Q^n)$ for $n\ge\max(1,n_{k-1})$, with a Laurent polynomial $R_{\mathbf n}$ that vanishes at $Q^n$ for $1\le n<n_{k-1}$.

\begin{definition}\label{def:rule}
Let $\Lambda$ and $\Lambda'$ be the $\Q((Q))$-linear functionals on Laurent polynomials in $x$ with
\[
\Lambda[x^j]=u_j,\qquad \Lambda'[x^j]=Q^{j-1}u_{j-1}\qquad(j\in\Z).
\]
For the series $S=B_\alpha(k,\ell;q)$ and $S=A_\alpha(k,\ell;q)$ put
\[
\Rl(B_\alpha)=\sum_{\mathbf n}\Lambda[R_{\mathbf n}],\qquad \Rl(A_\alpha)=\sum_{\mathbf n}\Lambda'[R_{\mathbf n}],
\]
the sums over all $0\le n_1\le\dots\le n_{k-1}$.
\end{definition}

So the divergent sum over $n$ is replaced by the value of the functional. $\Lambda'$ is $\Lambda$ after the shift $n\mapsto n+1$: formally $\sum_{n\ge1}Q^{jn}Q^{-n^2}(Q)_{n-1}=Q^{j-1}s_{j-1}$. For $k=1$ there is one term: $\Rl(F_1(1,1))=u_0$ and $\Rl(F_3(1,1))=-Q^{-1}u_{-1}$.

\begin{proposition}\label{prop:summable}
For every $k$, $\ell$, $\alpha$ the families $(\Lambda[R_{\mathbf n}])_{\mathbf n}$ and $(\Lambda'[R_{\mathbf n}])_{\mathbf n}$ are summable in $\Q((Q))$: the order in $Q$ of the term of $\mathbf n$ is bounded below and tends to infinity with $n_{k-1}$.
\end{proposition}

\begin{remark}\label{rem:rule}
Three things are to be kept apart: the series $S$, which is a power series in $q$; its summand at $q=1/Q$, which does not give a summable family; and $\Rl(S)$, a power series in $Q$ defined by an algebraic operation. The functional is not chosen freely: it has to respect the identity $(Q)_n=(Q)_{n-1}(1-Q^n)$ of the summands, which is \eqref{eq:three}, so that its only input is the two series \eqref{eq:u0}.
\end{remark}

\subsection{The negative coefficients, first family}

\begin{theorem}\label{thm:C}
For every $k\ge1$, every $1\le\ell\le k$ and every odd $1\le\alpha\le2k+1$, with $d$ and $e$ as in Theorem \ref{thm:A},
\begin{align*}
\Rl\bigl(A_\alpha(k,\ell)\bigr)&=+\Nm_{(\alpha,\beta)}(Q)-\sum_{i=1}^{d-1}Q^{i(d-i)},\\
\Rl\bigl(B_\alpha(k,\ell)\bigr)&=-\Nm_{(\alpha,\beta)}(Q)+\sum_{i=0}^{e}Q^{i(e-i)}.
\end{align*}
In particular $\Rl(F_1(k,\ell))=-\Nm_{(2k+1,\beta)}$ and $\Rl(F_3(k,\ell))=+\Nm_{(1,\beta)}$.
\end{theorem}

Together with Theorem \ref{thm:A}: the pair (series, rule of the series) is $(\mp\Np,\pm\Nm)$ up to one Laurent polynomial, read at $q$ and at $1/q$. For the forms of \cite{BLR} there is no polynomial: the series of positive coefficients, read at $1/q$ through the rule, is minus the series of negative coefficients. For $k=1$ the statement is Theorem \ref{thm:B} and the relation \eqref{eq:three}.

\subsection{The second family}
The other two families of \cite{BLR} are
\begin{equation}\label{eq:F24}
\begin{aligned}
F_2(k,\ell;q)&=\sum_{n\ge0}(-1)^n(q^2;q^2)_n\,H_n(k,\ell;0;q),\\
F_4(k,\ell;q)&=2\sum_{n\ge1}(-q)^n(q^2;q^2)_{n-1}\,H_n(k,\ell;1;q),
\end{aligned}
\end{equation}
where the first sum is the limit of the averages of two consecutive partial sums. (In \cite[(1.4)]{BLR} the second series is written with the factor $(-1;q)_n(q)_{n-1}$, which is $2(q^2;q^2)_{n-1}$.) For $k=1$, $2F_2(1,1;q)=\sigma(q^2)$ and $F_4(1,1;q)=-\sigma^*(-q)$.

In this subsection and in Sections \ref{sec:second} and \ref{sec:second2} let $p=2k+2$, $p'=2k+1$, and let $(\alpha,\beta)$ be a pair with $\alpha$ even, $0\le\alpha\le2k$, and $\beta$ odd, $1\le\beta\le2k-1$. The cone sums $\mathcal N^{\pm}_{(\alpha,\beta)}$ are defined by \eqref{eq:Np}, \eqref{eq:Nm} with these $p$, $p'$; now $X$ is even and $Y$ is odd, so $|X|\ne|Y|$ and the weight $\tfrac12$ does not occur.

At $q=1/Q$ the term of $F_2$ is $Q^{-n(n+1)}(Q^2;Q^2)_n\,R_{\mathbf n}(Q^n)$ and that of $F_4$ is $-2\,Q^{-n^2}(Q^2;Q^2)_{n-1}\,R_{\mathbf n}(Q^n)$, with Laurent polynomials $R_{\mathbf n}$ as before. The formal sums $\sum_{n\ge0}Q^{jn}Q^{-n(n+1)}(Q^2;Q^2)_n$ satisfy a relation with two terms. Let $V_j\in\Q((Q))$, $j\in\Z$, be given by
\begin{equation}\label{eq:V}
V_0=-\tfrac12\,\sigma^*(Q^2),\qquad V_{-1}=-\tfrac12\,Q\,\sigma(-Q),\qquad (1+Q^{j})\,V_j=1+Q^{j-2}\,V_{j-2},
\end{equation}
and let $\Lambda_2[x^j]=V_j$, $\Lambda_2'[x^j]=Q^{j-1}V_{j-1}$. As in Definition \ref{def:rule}, $\Rl(F_2(k,\ell))=\sum_{\mathbf n}\Lambda_2[R_{\mathbf n}]$ and $\Rl(F_4(k,\ell))=-2\sum_{\mathbf n}\Lambda_2'[R_{\mathbf n}]$; these families are summable (Section \ref{sec:second}, after Corollary \ref{cor:V}).

\begin{theorem}\label{thm:D}
For every $k\ge1$ and $1\le\ell\le k$, with $\beta=2k-2\ell+1$,
\[
\Rl\bigl(F_2(k,\ell)\bigr)=-\tfrac12\,\Nm_{(2k,\beta)}(Q),\qquad \Rl\bigl(F_4(k,\ell)\bigr)=+\Nm_{(0,\beta)}(Q).
\]
\end{theorem}

For $k=1$ the theorem says $\Nm_{(2,1)}(Q)=\sigma^*(Q^2)$ and $\Nm_{(0,1)}(Q)=\sigma(-Q)$, that is
\begin{align*}
\sigma(-Q)&=\sum_{|8n|<|6\nu+1|}(-1)^{\nu+n}Q^{\nu(3\nu+1)/2-2n^2},\\
\sigma^*(Q^2)&=\sum_{|8n+2|<|6\nu+1|}(-1)^{\nu+n}Q^{\nu(3\nu+1)/2-n(2n+1)}.
\end{align*}
The first formula is \cite[(6.4)]{ADH} with $q=-Q$. For $\sigma^*$, Cohen \cite[(8)]{Co} gives two formulas of this type, one over $\Z[\sqrt2]$ and one over $\Z[\sqrt3]$, with other cones. The second formula above is over $\Z[\sqrt3]$ as well (it is a series in $Q$ whose odd powers cancel), but we did not find an elementary substitution that turns one into the other. Neither formula is claimed as new. Both are proved here, as Corollary \ref{cor:hecke}, from the constant-term formula of Theorem \ref{thm:Vct} and without \cite{ADH} or \cite{Co}.

For $r\ge1$ let
\[
\omega_r(x)=\sum_{t=0}^{\lfloor(r-1)/2\rfloor}(-1)^t\,q^{-t^2-2tm-m(m+1)/2}\,(-q;q)_m\,\qbin{r-1-t}{t}_{q^2}\,x^{-m},
\]
where $m=r-1-2t$ in the term of $t$, and let $T_r(k,\ell)$ denote the formal sum $\sum_{n\ge0}(-1)^n(q^2;q^2)_n\,\omega_r(q^n)\,H_n(k,\ell;0;q)$; so $\omega_1=1$ and $T_1=F_2$. Its term at $q=1/Q$ has the shape of that of $F_2$, and $\Rl(T_r)$ is defined in the same way. Put $\tilde\gamma_m=\sum_{b=0}^{m-1}Q^{b(2m-1-b)/2}$ for $m\ge1$ and $\tilde\gamma_m=0$ for $m\le0$.

\begin{theorem}\label{thm:E}
For every $k\ge1$, $1\le\ell\le k$ and $1\le r\le k+1$,
\[
\Rl\bigl(T_r(k,\ell)\bigr)=-\tfrac12\,\Nm_{(2k+2-2r,\,\beta)}(Q)+\tilde\gamma_{r-\ell}.
\]
\end{theorem}

For $r\ge2$ the terms of $T_r$ grow like $q^{-(r-1)n}$, and $T_r$ is not a series in $q$: for these forms the half at $1/Q$ is a statement about a multiple sum, and no $q$-hypergeometric series for the positive coefficients is given here.

\begin{proposition}\label{prop:maass2}
For every pair $(\alpha,\beta)$ of this subsection, $q^{2c}\Np_{(\alpha,\beta)}(q^2)$ and $Q^{-2c}\Nm_{(\alpha,\beta)}(Q^2)$ are, with the same constant in front, the series of positive and of negative Fourier coefficients of one Maass form of eigenvalue $1/4$ on a congruence subgroup, by \cite[Definition 2.1 and Theorem 2.4]{Zw} and \cite[Theorem 1.2]{BLR}. The forms of \cite{BLR} are those with $\alpha=2k$ and $\alpha=0$:
\[
\Np_{(2k,\beta)}(q)=2F_2(k,\ell;q),\qquad \Np_{(0,\beta)}(q)=-F_4(k,\ell;q).
\]
\end{proposition}

The proof is in Section \ref{sec:rowsE}. In \cite{BLR} the positive halves are treated; the statement on $\Nm$ is read off from the second sum in Zwegers' function, and in this family no lattice point lies on the edge of a cone.

\subsection{Plan of the paper}
Section \ref{sec:pos}: Theorem \ref{thm:A}. Section \ref{sec:rule}: the lattice values and Proposition \ref{prop:summable}. Section \ref{sec:collapse}: the collapse. Section \ref{sec:rows}: the matrix of the collapse, the moments, the product of two theta series, and the folding; Theorem \ref{thm:C} for $F_1$, $A_3$, $F_3$. Section \ref{sec:weights}: the weights at $1/Q$; Theorem \ref{thm:C}. Section \ref{sec:second}: the lattice values of the second family. Section \ref{sec:second2}: these lattice values as constant terms; Theorem \ref{thm:D}. Section \ref{sec:rowsE}: Theorem \ref{thm:E} and Proposition \ref{prop:maass2}. Section \ref{sec:comp}: computations, formalisation, concordance with the project repository.

\section{The positive coefficients: proof of Theorem \ref{thm:A}}\label{sec:pos}

In this section the base is $q$. For integers $r\ge0$ put
\[
\sigma_r=\sum_{\nu=-r}^{r}(-1)^\nu q^{-(p'\nu^2+\beta\nu)/2},\qquad \sigma_r^{-}=\sum_{\nu=-r}^{r-1}(-1)^\nu q^{-(p'\nu^2+\beta\nu)/2};
\]
the exponents are integers, because $p'$ and $\beta$ are odd.

\subsection{The input from \cite{BLR}}

\begin{lemma}[{\cite[Lemma 3.1]{BLR}}]\label{lem:pairs}
For $n\ge1$, respectively $n\ge0$,
\begin{align}
H_n(k,\ell;1;q)&=\sum_{r=1}^{n}\frac{a_r}{(q)_{n-r}(q)_{n+r}},& a_r&=-q^{(k+1)r^2-r}\,(1-q^{2r})\,\sigma_r^{-},\label{eq:pair1}\\
H_n(k,\ell;0;q)&=\sum_{r=0}^{n}\frac{a'_r}{(q)_{n-r}(q^2;q)_{n+r}},& a'_r&=\frac{1-q^{2r+1}}{1-q}\,q^{(k+1)r^2+kr}\,\sigma_r.\label{eq:pair2}
\end{align}
\end{lemma}

In the language of Bailey pairs, \eqref{eq:pair1} says that $(a_r,H_r(k,\ell;1;q))$, with both entries put equal to $0$ at $r=0$ ($H_0(k,\ell;1;q)$ itself is $1$ for $\ell=k$ and $0$ otherwise), is a Bailey pair relative to $1$, and \eqref{eq:pair2} that $(a'_r,H_r(k,\ell;0;q))$ is one relative to $q$. In \cite{BLR} the first is taken from Hikami and Lovejoy \cite{HL} and the second from Lovejoy \cite{Lo}. Lemma \ref{lem:pairs} is the only statement of this paper that we do not prove; everything below is proved from it. The orders in $q$ satisfy
\begin{equation}\label{eq:orders}
\operatorname{ord}a_r\ge\tfrac12r(r-1),\qquad \operatorname{ord}\,(1-q)a'_r\ge\tfrac12r(r+1),
\end{equation}
since the largest value of $(p'\nu^2+\beta\nu)/2$ on the range of $\nu$ is $(p'r^2-\beta r)/2$, respectively $(p'r^2+\beta r)/2$, and $\beta\ge1$, $\beta\le 2k-1$.

\subsection{The unit sums}

\begin{lemma}\label{lem:unit}
\textup{(i)} For integers $j\ge-1$ and $r\ge1$,
\[
\sum_{n\ge r}\frac{(-1)^nq^{n(n-1)/2-jn}\,(q)_{n+j}}{(q)_{n-r}(q)_{n+r}}=(-1)^rq^{r(r-1)/2-jr}\cdot
\begin{cases}(q^{r-j})_{2j+1},&j\ge0,\\[2pt] 1/(1-q^r),&j=-1.\end{cases}
\]
\textup{(ii)} For integers $j\ge0$ and $r\ge0$,
\[
\sum_{n\ge r}\frac{(-1)^nq^{n(n+1)/2-jn}\,(q)_{n+j}}{(q)_{n-r}(q^2;q)_{n+r}}=(1-q)\,(-1)^rq^{r(r+1)/2-jr}\,(q^{r+1-j})_{2j}.
\]
The right sides are $0$ for $r\le j$ in \textup{(i)} and for $r<j$ in \textup{(ii)}.
\end{lemma}

\begin{proof}
We use the summation
\begin{equation}\label{eq:1phi1}
\sum_{s\ge0}\frac{(b)_s\,(-c/b)^s\,q^{s(s-1)/2}}{(q)_s\,(c)_s}=\frac{(c/b)_\infty}{(c)_\infty}
\end{equation}
\cite[(II.5)]{GR}, for $b=q^{B}$ and $c=q^{C}$ with integers $B,C\ge1$; for such $b$, $c$ the term of index $s$ has order at least $s(s-1)/2+(C-B)s$, so both sides are Laurent series in $q$. In (i) write $n=r+s$. Then $(q)_{n+j}=(q)_{r+j}(q^{r+j+1})_s$, $(q)_{n+r}=(q)_{2r}(q^{2r+1})_s$ and $n(n-1)/2-jn=r(r-1)/2-jr+s(s-1)/2+(r-j)s$, so the left side is
\[
(-1)^rq^{r(r-1)/2-jr}\,\frac{(q)_{r+j}}{(q)_{2r}}\sum_{s\ge0}\frac{(q^{r+j+1})_s\,(-q^{r-j})^s\,q^{s(s-1)/2}}{(q)_s\,(q^{2r+1})_s}
=(-1)^rq^{r(r-1)/2-jr}\,\frac{(q)_{r+j}\,(q^{r-j})_\infty}{(q)_\infty}
\]
by \eqref{eq:1phi1} with $b=q^{r+j+1}$ and $c=q^{2r+1}$ (here $r+j+1\ge1$). If $r\le j$ the product $(q^{r-j})_\infty$ has the factor $1-q^0$; if $r>j$ the quotient is $(q)_{r+j}/(q)_{r-j-1}$, which is $(q^{r-j})_{2j+1}$ for $j\ge0$ and $1/(1-q^r)$ for $j=-1$. In (ii) the same substitution, with $(q^2;q)_{n+r}=(q^2;q)_{2r}(q^{2r+2})_s$ and $n(n+1)/2-jn=r(r+1)/2-jr+s(s-1)/2+(r+1-j)s$, and \eqref{eq:1phi1} with $b=q^{r+j+1}$, $c=q^{2r+2}$ give $(-1)^rq^{r(r+1)/2-jr}(q)_{r+j}(q^{r+1-j})_\infty/(q^2;q)_\infty$, and $(q)_{r+j}(q^{r+1-j})_\infty/(q^2;q)_\infty=(1-q)(q^{r+1-j})_{2j}$.
\end{proof}

\begin{lemma}\label{lem:transfer}
\textup{(i)} For $j\ge-1$,
\[
\sum_{n\ge1}(-1)^nq^{n(n-1)/2-jn}\,(q)_{n+j}\,H_n(k,\ell;1;q)=\sum_{r\ge1}(-1)^rq^{r(r-1)/2}\,g_j(q^r)\,\frac{a_r}{1-q^r},
\]
where $g_j(x)=x^{-j}(1-x)(xq^{-j})_{2j+1}$ for $j\ge0$ and $g_{-1}(x)=x$.

\textup{(ii)} For $j\ge0$,
\[
\sum_{n\ge0}(-1)^nq^{n(n+1)/2-jn}\,(q)_{n+j}\,H_n(k,\ell;0;q)=(1-q)\sum_{r\ge0}(-1)^rq^{r(r+1)/2}\,h_j(q^r)\,a'_r,
\]
where $h_j(x)=x^{-j}(xq^{1-j})_{2j}$.
\end{lemma}

\begin{proof}
Insert \eqref{eq:pair1}, respectively \eqref{eq:pair2}, and sum over $n$ first. The term with indices $(n,r)$, $r\le n$, has order at least $n(n-1)/2-jn+r(r-1)/2$ by \eqref{eq:orders}, which tends to infinity with $n$; so the double series is summable and the order of summation may be changed. The inner sums are those of Lemma \ref{lem:unit}.
\end{proof}

\subsection{The weights}
For a Laurent polynomial $f$ in $x$ write
\begin{align*}
\mathcal A[f]&=\sum_{n\ge1}(-1)^nq^{n(n-1)/2}(q)_{n-1}\,f(q^n)\,H_n(k,\ell;1;q),\\
\mathcal B[f]&=\sum_{n\ge0}(-1)^nq^{n(n+1)/2}(q)_{n}\,f(q^n)\,H_n(k,\ell;0;q),
\end{align*}
so that $A_\alpha=\mathcal A[\varphi_\alpha]$ and $B_\alpha=\mathcal B[\psi_m]$. Since $(q)_{n+j}=(q)_{n-1}(q^n)_{j+1}=(q)_n(q^{n+1})_j$, the left sides of Lemma \ref{lem:transfer} are $\mathcal A[x^{-j}(x)_{j+1}]$ (and $\mathcal A[x]$ for $j=-1$) and $\mathcal B[x^{-j}(qx)_j]$. The polynomials $\varphi_\alpha$ and $\psi_m$ are the combinations of these for which the weights on the right become simple:

\begin{lemma}\label{lem:weights}
With $g_r$, $h_r$ as in Lemma \ref{lem:transfer}: for $j\ge0$ and $m\ge1$,
\begin{align}
x+\sum_{r=0}^{j}q^{-(r+1)(j-r)}\qbin{j+r+2}{2r+2}\,g_r(x)&=\frac{x^{-j}(1+x^{2j+3})}{1+x},\label{eq:W1}\\
\sum_{r=0}^{m-1}q^{-r(m-1-r)}\qbin{m+r}{2r+1}\,h_r(x)&=\frac{x^{1-m}(1-q^mx^{2m})}{1-qx^2}.\label{eq:W2}
\end{align}
\end{lemma}

\begin{proof}
We use the following consequence of the two forms of Pascal's rule: for $N\ge2$ and all integers $K$,
\begin{equation}\label{eq:pascal3}
\qbin{N}{K}=q^{N-K}\qbin{N-2}{K-2}+(1+q^K)\qbin{N-1}{K}-q^K\qbin{N-2}{K}.
\end{equation}
Indeed $\qbin NK-\qbin{N-1}K=q^{N-K}\qbin{N-1}{K-1}$, $\qbin{N-1}K-\qbin{N-2}K=q^{N-1-K}\qbin{N-2}{K-1}$ and $\qbin{N-1}{K-1}=\qbin{N-2}{K-2}+q^{K-1}\qbin{N-2}{K-1}$, so the right side of \eqref{eq:pascal3} minus $\qbin{N-1}K$ is $q^{N-K}\bigl(\qbin{N-2}{K-2}+q^{K-1}\qbin{N-2}{K-1}\bigr)=q^{N-K}\qbin{N-1}{K-1}$.

\emph{Proof of \eqref{eq:W1}.} Put $y=x+x^{-1}$, $s_i=q^i+q^{-i}$ and $P_r(y)=\prod_{i=1}^{r}(y-s_i)$. Since $(1-xq^i)(1-xq^{-i})=x(y-s_i)$ and $(1-x)^2=x(y-2)$, we have $g_r(x)=x\,(y-2)\,P_r(y)$. Let $C_n=x^{-n}(1+x^{2n+1})/(1+x)$; then $C_0=1$, $C_1=y-1$ and $C_{n+1}=yC_n-C_{n-1}$, so $C_n$ is a polynomial in $y$ with $C_n(2)=1$, and $R_j=(C_{j+1}-1)/(y-2)$ is a polynomial with
\[
R_{-1}=0,\qquad R_0=1,\qquad R_j=1+yR_{j-1}-R_{j-2}\quad(j\ge1).
\]
The right side of \eqref{eq:W1} is $x\,C_{j+1}=x+x(y-2)R_j$. So \eqref{eq:W1} says that $S_j:=\sum_{r}c_{j,r}P_r$ equals $R_j$, where $c_{j,r}=q^{-(r+1)(j-r)}\qbin{j+r+2}{2r+2}$ (which is $0$ unless $0\le r\le j$). We have $S_{-1}=0$ and $S_0=1$. Since $yP_r=P_{r+1}+s_{r+1}P_r$, the recurrence $S_j=1+yS_{j-1}-S_{j-2}$ follows from
\[
c_{j,r}=\delta_{r,0}+c_{j-1,r-1}+(q^{r+1}+q^{-r-1})\,c_{j-1,r}-c_{j-2,r}\qquad(j\ge1,\ r\ge0).
\]
Multiplied by $q^{(r+1)(j-r)}$ this is \eqref{eq:pascal3} with $N=j+r+2$, $K=2r+2$; for $r=0$ the term $\delta_{r,0}$ becomes $q^{j}=q^{N-K}\qbin{N-2}{0}$.

\emph{Proof of \eqref{eq:W2}.} Put $z=x^{-1}+qx$, $t_i=q^i+q^{1-i}$ and $Q_r(z)=\prod_{i=1}^{r}(z-t_i)$. Since $(1-xq^i)(1-xq^{1-i})=x(z-t_i)$, we have $h_r(x)=Q_r(z)$. The right side of \eqref{eq:W2}, $D_m$ say, satisfies $D_0=0$, $D_1=1$ and $D_m=zD_{m-1}-qD_{m-2}$, because $x^{-1}$ and $qx$ are the roots of $\lambda^2-z\lambda+q$. With $d_{m,r}=q^{-r(m-1-r)}\qbin{m+r}{2r+1}$ and $zQ_r=Q_{r+1}+t_{r+1}Q_r$, the same recurrence for $\sum_rd_{m,r}Q_r$ follows from
\[
d_{m,r}=d_{m-1,r-1}+(q^{r+1}+q^{-r})\,d_{m-1,r}-q\,d_{m-2,r}\qquad(m\ge2,\ r\ge0),
\]
which, multiplied by $q^{r(m-1-r)}$, is \eqref{eq:pascal3} with $N=m+r$, $K=2r+1$. The initial values agree: the sum is $0$ for $m=0$ and $1$ for $m=1$.
\end{proof}

\begin{remark}
The left sides of \eqref{eq:W1} and \eqref{eq:W2} are expansions of polynomials of Chebyshev type in the Newton bases $P_r(y)$ and $Q_r(z)$; at $q=1$ they are the expansions of Chebyshev polynomials in powers of $y-2$. The maps $x^{-j}(x)_{j+1}\mapsto g_j$ and $x^{-j}(qx)_j\mapsto h_j$ are injective, so $\varphi_\alpha$ and $\psi_m$ are the only Laurent polynomials in the span of $x$ and the $x^{-j}(x)_{j+1}$, respectively of the $x^{-j}(qx)_j$, with the images on the right. We do not use this.
\end{remark}

\subsection{Hecke-type forms}

\begin{proposition}\label{prop:hecke}
For every $k\ge1$, $1\le\ell\le k$ and odd $\alpha$ with $1\le\alpha\le2k+1$, with $m=(p-\alpha)/2$,
\begin{align}
A_\alpha(k,\ell;q)&=-\sum_{n\ge1}\ \sum_{\nu=-n}^{n-1}(-1)^{n+\nu}\,q^{pn^2/2-\alpha n/2-(p'\nu^2+\beta\nu)/2}\,(1+q^{\alpha n}),\label{eq:heckeA}\\
B_\alpha(k,\ell;q)&=\sum_{n\ge0}\ \sum_{\nu=-n}^{n}(-1)^{n+\nu}\,q^{pn^2/2+\alpha n/2-(p'\nu^2+\beta\nu)/2}\,(1-q^{m(2n+1)}).\label{eq:heckeB}
\end{align}
\end{proposition}

\begin{proof}
Let $\alpha=2j+3$ with $j\ge-1$. By the definition of $\varphi_\alpha$, by Lemma \ref{lem:transfer} (i) for each term, and by \eqref{eq:W1} (for $j=-1$ directly),
\[
A_\alpha=\sum_{r\ge1}(-1)^rq^{r(r-1)/2}\,\frac{q^{-jr}(1+q^{\alpha r})}{1+q^r}\cdot\frac{a_r}{1-q^r}
=-\sum_{r\ge1}(-1)^rq^{r(r-1)/2-jr+(k+1)r^2-r}\,(1+q^{\alpha r})\,\sigma_r^{-},
\]
and $r(r-1)/2-jr+(k+1)r^2-r=pr^2/2-\alpha r/2$. In the same way, by Lemma \ref{lem:transfer} (ii) and \eqref{eq:W2},
\begin{align*}
B_\alpha&=(1-q)\sum_{r\ge0}(-1)^rq^{r(r+1)/2}\,\frac{q^{(1-m)r}(1-q^{m(2r+1)})}{1-q^{2r+1}}\,a'_r\\
&=\sum_{r\ge0}(-1)^rq^{r(r+1)/2+(1-m)r+(k+1)r^2+kr}\,(1-q^{m(2r+1)})\,\sigma_r,
\end{align*}
and $r(r+1)/2+(1-m)r+(k+1)r^2+kr=pr^2/2+(p/2-m)r=pr^2/2+\alpha r/2$.
\end{proof}

For $\alpha=1$ and $\alpha=2k+1$ these are the formulas for $F_3$ and $F_1$ in \cite[Proposition 3.2]{BLR}.

\subsection{From the Hecke-type forms to the cone}

\begin{proof}[Proof of Theorem \ref{thm:A}]
For $(n,\nu)\in\Z^2$ put $E(n,\nu)=pn^2/2+\alpha n/2-(p'\nu^2+\beta\nu)/2$; this is the exponent $X^2/(8p)-Y^2/(8p')-c$ of \eqref{eq:Np}. Let $a=\alpha/(2p)$ and $b=\beta/(2p')$, so $0<a,b<\frac12$, and let
\[
\mathcal C=\{(n,\nu):\ |n+a|>|\nu+b|\}
\]
be the set of summation of \eqref{eq:Np}. Row by row,
\begin{equation}\label{eq:cone}
\mathcal C\cap\{n\}\times\Z=\begin{cases}
\{-n\le\nu\le n-1\}\ \cup\ \{\nu=n\text{ if }b<a\},&n\ge0,\\
\{1-|n|\le\nu\le |n|-1\}\ \cup\ \{\nu=n\text{ if }a<b\},&n\le-1.
\end{cases}
\end{equation}
(For $n\ge0$ and $\nu\ge0$ the condition is $\nu-n<a-b$, and $-\frac12<a-b<\frac12$; for $\nu<0$ it is $-\nu-n<a+b$, and $0<a+b<1$. For $n=-|n|\le-1$ and $\nu\ge0$ it is $\nu-|n|<-a-b$; for $\nu<0$ it is $-\nu-|n|<b-a$.) Moreover $a\ne b$: if $\alpha>\beta$ then $\alpha p'-\beta p=(\alpha-\beta)p'-2\beta\ge2p'-2\beta>0$, so $b<a$; if $\alpha\le\beta$ then $\alpha p'\le\beta p'<\beta p$, so $a<b$. On the diagonal the sign $(-1)^{n+\nu}$ is $+1$ and, with $d=(\alpha-\beta)/2$,
\begin{equation}\label{eq:diag}
E(n,n)=n^2+dn.
\end{equation}

\emph{The series $A_\alpha$.} In \eqref{eq:heckeA} the term without $q^{\alpha n}$ has the exponent $E(-n,\nu)$ and the term with $q^{\alpha n}$ the exponent $E(n,\nu)$; the sign $(-1)^{n+\nu}$ is the same at $(n,\nu)$ and $(-n,\nu)$. So
\[
A_\alpha=-\sum_{(n,\nu)\in\mathcal D}(-1)^{n+\nu}q^{E(n,\nu)},\qquad \mathcal D=\{(n,\nu):\ n\ne0,\ -|n|\le\nu\le|n|-1\}.
\]
By \eqref{eq:cone}: if $a<b$ then $\mathcal D=\mathcal C$, so $A_\alpha=-\Np_{(\alpha,\beta)}$; here $d\le0$ and the sum in the theorem is empty. If $b<a$ then $\mathcal C\setminus\mathcal D=\{(n,n):n\ge0\}$ and $\mathcal D\setminus\mathcal C=\{(-i,-i):i\ge1\}$, so by \eqref{eq:diag}
\[
A_\alpha=-\Np_{(\alpha,\beta)}+\sum_{n\ge0}q^{n^2+dn}-\sum_{i\ge1}q^{i^2-di}=-\Np_{(\alpha,\beta)}-\sum_{i=1}^{d-1}q^{-i(d-i)},
\]
because $d\ge1$ and the terms with $i\ge d$ of the second sum are those of the first ($i=n+d$).

\emph{The series $B_\alpha$.} In \eqref{eq:heckeB}, $E(n,\nu)+m(2n+1)=E(-n-1,\nu)$, because $p-\alpha=2m$, and the sign at $(-n-1,\nu)$ is $-(-1)^{n+\nu}$. So
\[
B_\alpha=\sum_{(n,\nu)\in\mathcal D'}(-1)^{n+\nu}q^{E(n,\nu)},\qquad \mathcal D'=\{n\ge0,\ |\nu|\le n\}\cup\{n\le-1,\ |\nu|\le|n|-1\}.
\]
By \eqref{eq:cone}: if $b<a$ then $\mathcal D'=\mathcal C$, so $B_\alpha=\Np_{(\alpha,\beta)}$; here $e=-d<0$ and the sum in the theorem is empty. If $a<b$ then $\mathcal D'\setminus\mathcal C=\{(n,n):n\ge0\}$ and $\mathcal C\setminus\mathcal D'=\{(-i,-i):i\ge1\}$, so with $e=-d\ge0$
\[
B_\alpha=\Np_{(\alpha,\beta)}+\sum_{n\ge0}q^{n^2-en}-\sum_{i\ge1}q^{i^2+ei}=\Np_{(\alpha,\beta)}+\sum_{i=0}^{e}q^{-i(e-i)},
\]
because the terms with $n\ge e+1$ of the first sum are those of the second ($n=i+e$).
\end{proof}

\begin{remark}\label{rem:second}
\textup{(a)} $A_\alpha+B_\alpha$ is a Laurent polynomial in $q$. For $\alpha=2k+1$, where $d=\ell$, this gives a second series for $F_1$, with the polynomials $H_n(k,\ell;1;q)$:
\[
F_1(k,\ell;q)=-A_{2k+1}(k,\ell;q)-\sum_{i=1}^{\ell-1}q^{-i(\ell-i)}.
\]
\textup{(b)} The first cases beyond \cite{BLR} are
\begin{align*}
A_3&=\sum_{n\ge1}(-1)^nq^{n(n-1)/2}(q)_{n-1}H_n(k,\ell;1;q),\\
B_{2k-1}&=\sum_{n\ge0}(-1)^n(q)_n\bigl(q^{n(n+1)/2}+q^{n(n-1)/2}\bigr)H_n(k,\ell;0;q):
\end{align*}
the series of $F_3$ with the factor $q^n$ removed, and the series of $F_1$ plus the same series with $q^{-n}$ inserted.

\textup{(c)} For $|q|<1$ all series of this section converge absolutely and the identities hold as identities of analytic functions.
\end{remark}

\section{The lattice values and the rule}\label{sec:rule}

In this section the base is $Q$. We prove the statements about the lattice values and about the polynomials $R_{\mathbf n}$ that were used in Section \ref{sec:setting}, and Proposition \ref{prop:summable}.

\subsection{The lattice values}

\begin{lemma}\label{lem:lattice}
$u_j\in\tfrac12\Z[[Q]]$ for every $j\in\Z$, and $\operatorname{ord}u_{-\kappa}\ge\kappa$ for every $\kappa\ge0$.
\end{lemma}

\begin{proof}
In \eqref{eq:u0} the quotients are
\[
\frac{(Q)_{i+j}^2}{(Q)_i(Q)_j}=\qbin{i+j}{i}(Q)_{i+j},\qquad \frac{(Q)_{i+j-1}(Q)_{i+j}}{(Q)_i(Q)_j}=\qbin{i+j}{i}(Q)_{i+j-1},
\]
polynomials with integer coefficients, and the powers $Q^{i+j+1}$, $Q^{i+j}$ make the two double sums summable. So $u_0,u_{-1}\in\tfrac12\Z[[Q]]$, $\operatorname{ord}u_0\ge1$ and $\operatorname{ord}u_{-1}\ge1$. The relation \eqref{eq:three} for the index $2-\kappa$ reads
\[
u_{-\kappa}=Q^{\kappa}\,(u_{2-\kappa}-1)+Q\,u_{1-\kappa},
\]
which gives the statements for $\kappa\ge2$ by induction. For $j=1$ the relation is $u_1=1-u_0+Q^{-1}u_{-1}$, and for $j\ge2$ it contains only non-negative powers of $Q$.
\end{proof}

\subsection{The polynomials \texorpdfstring{$R_{\mathbf n}$}{R\_n}}
For a Laurent polynomial $w(x)=\sum_{i,e}w_{i,e}\,q^ex^i$ in $x$ over $\Z[q,q^{-1}]$ put
\[
w^{\vee}(x)=\sum_{i,e}w_{i,e}\,Q^{-e}x^{-i},
\]
so that $w(q^n)$ at $q=1/Q$ is $w^\vee(Q^n)$. Let $k\ge2$, $b\in\{0,1\}$ and $\mathbf n=(n_1,\dots,n_{k-1})$ with $0\le n_1\le\dots\le n_{k-1}$. We write
\[
\mu=n_{k-1},\qquad c_i=\sum_{r\le i}(2n_r+\chi_r-b)\quad(0\le i\le k-1),\qquad c=c_{k-1},
\]
as in \eqref{eq:H}, and
\begin{equation}\label{eq:e0}
P_{\mathbf n}=\prod_{i=1}^{k-2}\qbin{n_{i+1}-n_i+c_i}{c_i},\qquad
e_0(\mathbf n)=-\sum_{i=1}^{k-1}\bigl(n_i^2+(1-b)n_i\bigr)-\sum_{i=1}^{k-2}(n_{i+1}-n_i)\,c_i+\mu c .
\end{equation}
$P_{\mathbf n}$ is a polynomial in $Q$ with non-negative integer coefficients; it is $0$ if some $c_i$ with $i\le k-2$ is negative, which can happen only for $b=1$. For $k=1$ there is one (empty) tuple, and we put $\mu=c=e_0=0$ and $P_{\mathbf n}=1$.

\begin{lemma}\label{lem:R}
Let $m=(p-\alpha)/2$. The Laurent polynomials of Section \ref{sec:setting} are, for $B_\alpha$ (with $b=0$) and for $A_\alpha$ (with $b=1$; $R_{\mathbf n}=0$ if $c<0$),
\begin{align}
R_{\mathbf n}(x)&=Q^{e_0(\mathbf n)}\,P_{\mathbf n}\;\psi_m^\vee(x)\;x^{-c}\,\frac{(xQ^{1-\mu})_c}{(Q)_c},\label{eq:RB}\\
R_{\mathbf n}(x)&=-\,Q^{e_0(\mathbf n)}\,P_{\mathbf n}\;x\,\varphi_\alpha^\vee(x)\;x^{-c}\,\frac{(xQ^{1-\mu})_c}{(Q)_c}.\label{eq:RA}
\end{align}
Their coefficients lie in $\Z((Q))$. In both cases $R_{\mathbf n}(Q^n)=0$ for the integers $n$ with $\mu-c\le n<\mu$, and these include all $n$ with $0\le n<\mu$, respectively $1\le n<\mu$.
\end{lemma}

\begin{proof}
At $q=1/Q$ we have $(q)_n=(-1)^nQ^{-n(n+1)/2}(Q)_n$, so $(-1)^nq^{n(n+1)/2}(q)_n=Q^{-n(n+1)}(Q)_n$ and $(-1)^nq^{n(n-1)/2}(q)_{n-1}=-Q^{n}\cdot Q^{-n^2}(Q)_{n-1}$; and $\qbin{N+c}{N}$ becomes $Q^{-Nc}\qbin{N+c}{c}$. In \eqref{eq:H} the factors with $i\le k-2$ become $Q^{-n_i^2-(1-b)n_i-(n_{i+1}-n_i)c_i}\qbin{n_{i+1}-n_i+c_i}{c_i}$, and the factor $i=k-1$, where $n_k=n$, becomes
\[
Q^{-\mu^2-(1-b)\mu-(n-\mu)c}\,\qbin{n-\mu+c}{c}=Q^{-\mu^2-(1-b)\mu+\mu c}\;(Q^n)^{-c}\,\frac{(Q^{n}Q^{1-\mu})_c}{(Q)_c}\qquad(n\ge\mu).
\]
Multiplying, and writing $x$ for $Q^n$, gives \eqref{eq:RB} and \eqref{eq:RA}; the factor $-x$ in \eqref{eq:RA} is the factor $-Q^n$ above. The coefficients are in $\Z[Q,Q^{-1}]$ divided by $(Q)_c$. The product $(Q^{n+1-\mu})_c$ contains the factor $1-Q^0$ exactly if $\mu-c\le n\le\mu-1$. For $b=0$ we have $c\ge2\mu$, so $\mu-c\le0$. For $b=1$ and $P_{\mathbf n}\ne0$ we have $c_{k-2}\ge0$ and $c=c_{k-2}+2\mu+\chi_{k-1}-1\ge2\mu-1$, so $\mu-c\le1$.
\end{proof}

So the formula ``$Q^{-n(n+1)}(Q)_nR_{\mathbf n}(Q^n)$'' gives the term of the series for $n\ge\mu$ and gives $0$ for $n<\mu$, where the series has no term: for each tuple the sum over $n$ may be taken over all $n\ge0$.

\subsection{The exponent}

\begin{lemma}\label{lem:E}
For $b\in\{0,1\}$, every tuple $\mathbf n$ and every integer $j$,
\begin{equation}\label{eq:E}
e_0(\mathbf n)+\frac{j(j-1)}2+(1-\mu)j=\sum_{i=1}^{k-2}(n_i^2-n_i)+\Bigl(\frac{\mu^2}2-\mu\Bigr)+\frac{(j-\mu)^2}2+\frac j2+\sum_{i=1}^{k-1}\chi_in_i .
\end{equation}
We call this integer $E(\mathbf n,j)$. For $j\ge0$ it is non-negative, and $E(\mathbf n,j)\ge\frac12(\mu^2-2\mu)+\frac12(j-\mu)^2$.
\end{lemma}

\begin{proof}
Since $c_i-c_{i-1}=2n_i+\chi_i-b$ and $c_0=0$, summation by parts gives $\sum_{i\le k-2}(n_{i+1}-n_i)c_i=\mu c_{k-2}-\sum_{i\le k-2}n_i(2n_i+\chi_i-b)$, and $\mu(c-c_{k-2})=\mu(2\mu+\chi_{k-1}-b)$. Inserting this into \eqref{eq:e0}, the terms with $b$ cancel:
\[
e_0(\mathbf n)=\sum_{i=1}^{k-2}(n_i^2-n_i+\chi_in_i)+\mu^2-\mu+\chi_{k-1}\mu .
\]
And $\mu^2-\mu+j(j-1)/2+(1-\mu)j=\mu^2/2-\mu+(j-\mu)^2/2+j/2$. Each $n_i^2-n_i$ is non-negative and $\mu^2/2-\mu\ge-\frac12$, so for $j\ge0$ the integer $E$ is at least $-\frac12$, hence non-negative.
\end{proof}

\subsection{Proof of Proposition \ref{prop:summable}}
By the $q$-binomial theorem, $(z)_c=\sum_{j=0}^{c}(-1)^jQ^{j(j-1)/2}\qbin cj z^j$, and $\qbin cj/(Q)_c=1/((Q)_j(Q)_{c-j})$. So
\begin{equation}\label{eq:expand}
x^{-c}\,\frac{(xQ^{1-\mu})_c}{(Q)_c}=\sum_{j=0}^{c}\frac{(-1)^j\,Q^{j(j-1)/2+(1-\mu)j}}{(Q)_j\,(Q)_{c-j}}\;x^{j-c}.
\end{equation}
Write $\psi_m^\vee(x)=\sum_ia_ix^i$ and $\varphi_\alpha^\vee(x)=\sum_ia_ix^i$, finite sums with $a_i\in\Z[Q,Q^{-1}]$. By Lemma \ref{lem:R}, \eqref{eq:expand}, Lemma \ref{lem:E} and Definition \ref{def:rule},
\begin{align}
\Lambda[R_{\mathbf n}]&=\sum_{j=0}^{c}\sum_i(-1)^j\,Q^{E(\mathbf n,j)}\,\frac{P_{\mathbf n}\,a_i}{(Q)_j(Q)_{c-j}}\;u_{j-c+i},\label{eq:LamB}\\
\Lambda'[R_{\mathbf n}]&=-\sum_{j=0}^{c}\sum_i(-1)^j\,Q^{E(\mathbf n,j)}\,\frac{P_{\mathbf n}\,a_i}{(Q)_j(Q)_{c-j}}\;Q^{j-c+i}u_{j-c+i}.\label{eq:LamA}
\end{align}
Here $P_{\mathbf n}/((Q)_j(Q)_{c-j})\in\Z[[Q]]$, the finitely many $a_i$ have order at least $-C$ for a constant $C$ that depends on $\alpha$ only, and both $u_t$ and $Q^tu_t$ lie in $\tfrac12\Z[[Q]]$ for all $t$ (for $t<0$ by the second statement of Lemma \ref{lem:lattice}). So the term with indices $(\mathbf n,j,i)$ has order at least
\[
E(\mathbf n,j)-C\ \ge\ \tfrac12(\mu^2-2\mu)+\tfrac12(j-\mu)^2-C.
\]
For a given bound only finitely many $\mu$ and $j$ are below it, and for each $\mu$ there are finitely many tuples, because $n_i\le\mu$. Hence the family of all terms, indexed by $(\mathbf n,j,i)$, is summable in $\Q((Q))$; in particular $(\Lambda[R_{\mathbf n}])_{\mathbf n}$ and $(\Lambda'[R_{\mathbf n}])_{\mathbf n}$ are summable, the order of the term of $\mathbf n$ is at least $\frac12(\mu^2-2\mu)-C$, and $\Rl(B_\alpha),\Rl(A_\alpha)\in\tfrac12\Z((Q))$. \qed

\begin{remark}\label{rem:regroup}
Because the family indexed by $(\mathbf n,j,i)$ is summable, the terms of the rule may be grouped in any way. In Section \ref{sec:collapse} they are grouped by $s=j$ and $\kappa=c-j$.
\end{remark}

\section{The collapse}\label{sec:collapse}

In this section the base is $Q$ and $k\ge2$. We show that the terms of the rule, grouped as in Remark \ref{rem:regroup}, are bilinear forms in the finitized characters of the minimal model $M(k,k+1)$, one factor taken at $Q$ and one at $1/Q$ (Proposition \ref{prop:collapse}). Nothing in this section is claimed as new. The tuples of \eqref{eq:H} are turned into paths in a strip of $k$ heights by a transformation of Foda and Welsh \cite{FW}; a linear term in the exponent then shifts the path, the shifted path is cut at one vertex, and one of the two pieces is read at $1/Q$, which is the argument of Berkovich and Paule \cite{BP1,BP2} for the Andrews--Gordon sums; and the generating functions of the pieces are given by the formula of Andrews, Baxter and Forrester \cite{ABF}. We give complete proofs in our notation.

\subsection{The terms of the rule}
For $b\in\{0,1\}$ and integers $\mu,N\ge0$ let
\begin{equation}\label{eq:Phi}
\Phi^{(b)}(\mu,N)=\sum_{\mathbf n:\ n_{k-1}=\mu,\ c=N}Q^{e_0(\mathbf n)}\,P_{\mathbf n},\qquad e_0(\mathbf n)=\sum_{i=1}^{k-1}(n_i^2-n_i+\chi_in_i),
\end{equation}
the sum over the tuples $0\le n_1\le\dots\le n_{k-1}=\mu$ with $c_i\ge0$ for all $i$ and $c_{k-1}=N$ (the $c_i$ depend on $b$; $e_0$ of \eqref{eq:e0} has this form by the proof of Lemma \ref{lem:E}). For $s,\kappa\ge0$ put
\begin{equation}\label{eq:N}
\mathsf N^{(b)}(s,\kappa)=Q^{s(s+1)/2}\sum_{\mu\ge0}Q^{-\mu s}\,\Phi^{(b)}(\mu,s+\kappa)=\sum_{\mathbf n:\ c=s+\kappa}Q^{E(\mathbf n,s)}\,P_{\mathbf n},
\end{equation}
a polynomial in $Q$ by Lemma \ref{lem:E}; it depends on $k$ and $\ell$. Grouping the terms of \eqref{eq:LamB} and \eqref{eq:LamA} by $s=j$ and $\kappa=c-j$ gives, by Remark \ref{rem:regroup},
\begin{align}
\Rl(B_\alpha)&=\sum_{s,\kappa\ge0}\frac{(-1)^s\,\mathsf N^{(0)}(s,\kappa)}{(Q)_s\,(Q)_\kappa}\;\Lambda\bigl[x^{-\kappa}\,\psi_m^\vee(x)\bigr],\label{eq:ruleB}\\
\Rl(A_\alpha)&=-\sum_{s,\kappa\ge0}\frac{(-1)^s\,\mathsf N^{(1)}(s,\kappa)}{(Q)_s\,(Q)_\kappa}\;\Lambda'\bigl[x^{1-\kappa}\,\varphi_\alpha^\vee(x)\bigr].\label{eq:ruleA}
\end{align}

\subsection{Finitized characters}
For integers $r,s$ and $L\ge0$ with $L\equiv r-s\pmod 2$ let
\begin{equation}\label{eq:X}
\begin{split}X_L(r,s)=\sum_{j\in\Z}\Bigl\{&Q^{j(k(k+1)j+(k+1)r-ks)}\qbin{L}{\frac{L-r+s}2-(k+1)j}\\&-Q^{(kj+r)((k+1)j+s)}\qbin{L}{\frac{L-r-s}2-(k+1)j}\Bigr\},\end{split}
\end{equation}
a Laurent polynomial in $Q$; for $L\not\equiv r-s\pmod 2$ we put $X_L(r,s)=0$. Let $\widetilde X_L(r,s)$ be $X_L(r,s)$ with $Q$ replaced by $1/Q$. For $1\le r\le k-1$ and $1\le s\le k$ these are the finitized characters of $M(k,k+1)$ of \cite{ABF}; we need $r=k$ as well.

\begin{lemma}\label{lem:Xrec}
For all integers $r$, all $1\le s\le k$ and $L\ge1$ with $L\equiv r-s\pmod2$,
\[
X_L(r,s)=X_{L-1}(k-r,\,k+1-s)+Q^{(L-r+s)/2}\,X_{L-1}(r-1,\,s).
\]
Moreover $X_L(0,s)=0$, and $X_0(r,s)=\delta_{r,s}$ for $0\le r\le k$.
\end{lemma}

\begin{proof}
Apply $\qbin La=\qbin{L-1}{a-1}+Q^a\qbin{L-1}{a}$ to both binomials in \eqref{eq:X}. With $a=\frac{L-r+s}2-(k+1)j$ the term $Q^a\qbin{L-1}a$ of the first binomial is $Q^{(L-r+s)/2}$ times the first term of $X_{L-1}(r-1,s)$ with the same $j$, because the exponent of the latter is smaller by $(k+1)j$; and with $a'=\frac{L-r-s}2-(k+1)j$ the term $Q^{a'}\qbin{L-1}{a'}$ of the second binomial is $Q^{(L-r+s)/2}$ times the second term of $X_{L-1}(r-1,s)$, whose exponent is smaller by $(k+1)j+s$. The remaining terms are $\qbin{L-1}{a-1}=\qbin{L-1}{L-a}$ and $\qbin{L-1}{a'-1}=\qbin{L-1}{L-a'}$; here $L-a=\frac{L+r-s}2+(k+1)j$ is the lower entry of the first term of $X_{L-1}(k-r,k+1-s)$ with index $-j$, and $L-a'=\frac{L+r+s}2+(k+1)j$ is that of its second term with index $-j-1$, and in both cases the exponents of $Q$ agree. For $r=0$ the substitution $j\mapsto-j$ in the second sum of \eqref{eq:X} and the symmetry of the binomial show that the two sums are equal. For $L=0$ a term is non-zero only if its lower entry is $0$: this needs $s-r=2(k+1)j$, respectively $r+s=-2(k+1)j$, and for $0\le r\le k$, $1\le s\le k$ only $j=0$, $r=s$ in the first sum is possible.
\end{proof}

\subsection{Words and paths}
A \emph{word} is a finite sequence $g=g_1g_2\dots g_C$ of steps $D$ (down, $-1$) and $U$ (up, $+1$); $C=|g|$ is its length. Its walk from $a$ has the heights $h_0=a$, $h_v=a+g_1+\dots+g_v$; the vertices are $v=0,\dots,C$. The word is a \emph{path in the strip $[1,w]$ from $a$ to $b$} if all $h_v$ lie in $[1,w]$ and $h_C=b$. For $0\le v\le C-1$ the vertex $v$ is a \emph{turning vertex} if $v=0$ and $g_1=U$, or $v\ge1$ and $g_v\ne g_{v+1}$; otherwise it is \emph{straight}. (The vertex $0$ is judged as if a down-step came before the word; the last vertex is not judged.) We write $\varepsilon_v(g)=1$ or $0$ accordingly,
\[
E(g)=\sum_v\varepsilon_v(g),\qquad W(g)=\sum_vv\,\varepsilon_v(g),
\]
and $n(g)$ for the number of maximal runs of up-steps of $g$. Every word has a unique \emph{canonical form} $g=D^{\rho_1}U^{\rho_2}D^{\rho_3}\cdots$ with $R$ factors, $\rho_1\ge0$ and $\rho_j\ge1$ for $j\ge2$ (the empty word has $R=1$, $\rho_1=0$). Its turning vertices are $\rho_1+\dots+\rho_j$ for $1\le j\le R-1$, so $E(g)=R-1$ and $n(g)=\lfloor R/2\rfloor$.

\begin{lemma}[paths with a tail; \cite{ABF}]\label{lem:Y}
Let $1\le r,\rho\le k$ and $L\ge0$ with $L\equiv r-\rho\pmod2$. For a word $g$ of length $L$ put $g_{L+1}=U$ and let $S(g)$ be the sum of the $u\in[1,L]$ with $g_u=g_{u+1}$. Then
\[
Y_L(r,\rho):=\sum_gQ^{S(g)/2}=Q^{(r-\rho)(r-\rho+1)/4}\,X_L(r,\rho),
\]
the sum over the paths $g$ of $L$ steps in $[1,k]$ from $\rho$ to $r$.
\end{lemma}

\begin{proof}
Put $Y_L(0,\rho)=0$; clearly $Y_0(r,\rho)=\delta_{r,\rho}$. Let $L\ge1$. If $g_L=U$, the vertex $L$ counts, with $L/2$, and $g_1\dots g_{L-1}$ is a path from $\rho$ to $r-1$ whose last vertex is judged with the next step $g_L=U$, its tail: these $g$ contribute $Q^{L/2}Y_{L-1}(r-1,\rho)$. If $g_L=D$, the vertex $L$ does not count, and $g_1\dots g_{L-1}$ goes from $\rho$ to $r+1$ with a down-step as tail. Exchanging $U$ and $D$ maps the paths from $\rho$ to $r+1$ onto the paths from $k+1-\rho$ to $k-r$, keeps the strip and keeps which vertices count, and the tail becomes an up-step: these $g$ contribute $Y_{L-1}(k-r,k+1-\rho)$ (nothing if $r=k$). So
\[
Y_L(r,\rho)=Y_{L-1}(k-r,\,k+1-\rho)+Q^{L/2}\,Y_{L-1}(r-1,\,\rho)\qquad(1\le r\le k).
\]
With $e(r,\rho)=(r-\rho)(r-\rho+1)/4$ we have $e(k-r,k+1-\rho)=e(r,\rho)$ and $L/2+e(r-1,\rho)=e(r,\rho)+(L-r+\rho)/2$, so by Lemma \ref{lem:Xrec} the right side of the claim satisfies the same recurrence, with the same values for $r=0$ and for $L=0$.
\end{proof}

We use the lemma in three forms. Let $g$ be a path of $L$ steps in $[1,k]$.
\begin{itemize}
\item[(F)] Over the paths from $\ell$ to $\rho$, the sum of $Q$ to the power $\frac12\sum(L-v)$, $v$ running over the straight vertices in $[0,L-1]$, is $Y_L(\ell,\rho)$. (Reverse the word, in order and in direction: it becomes a path from $\rho$ to $\ell$, the vertex $v$ becomes $L-v$, inner vertices keep their kind, and the vertex $0$, straight if $g_1=D$, becomes the vertex $L$, which counts for the tail $U$.)
\item[(B)] Over the paths from $\rho$ to $1$, the sum of $Q$ to the power $-\frac12\sum u$, $u$ running over the straight vertices in $[1,L-1]$, is $Y_L(1,\rho)$ at $1/Q$, that is $Q^{-(\rho-1)(\rho-2)/4}\,\widetilde X_L(1,\rho)$. (Such a path arrives at $1$ by a down-step, so the vertex $L$ does not count for the tail $U$.)
\item[(B$'$)] Over the paths from $\rho$ to $k$, the same sum is $Q^{-(\rho-k)(\rho-k+1)/4}\,\widetilde X_L(1,k+1-\rho)$. (Exchange $U$ and $D$: the paths from $k+1-\rho$ to $1$.)
\end{itemize}

\subsection{Cuttings and the contraction}
A \emph{cutting} of a word $h$ of length $C$ into $R$ blocks is an $r\in\Z_{\ge0}^R$ with $h=D^{r_1}U^{r_2}D^{r_3}\cdots$ ($R$ alternating factors, the first a power of $D$, any of them possibly empty). Its \emph{cuts} are $t_j=r_1+\dots+r_j$, $1\le j\le R-1$.

\begin{lemma}\label{lem:cut}
Let $h$ be a word of length $C\ge1$ and $R\ge1$ with $R-1\equiv E(h)\pmod2$. The cuttings of $h$ into $R$ blocks correspond to the sequences $d\in\Z_{\ge0}^{C+1}$ with $d_0+\dots+d_C=\mathfrak d:=(R-1-E(h))/2$: the number of cuts equal to $v$ is $\varepsilon_v(h)+2d_v$ for $v<C$ and $2d_C$ for $v=C$. Hence $\sum_jt_j=W(h)+2\sum_vv\,d_v$ and
\[
\sum_rQ^{(t_1+\dots+t_{R-1})/2}=Q^{W(h)/2}\,\qbin{C+\mathfrak d}{C}
\]
(zero if $\mathfrak d<0$). The empty word has exactly one cutting into $R$ blocks, for every $R$, and all its cuts are $0$.
\end{lemma}

\begin{proof}
A cutting is determined by its cuts $0\le t_1\le\dots\le t_{R-1}\le C$, that is by the numbers $m_v\ge0$ of cuts equal to $v$, with $\sum_vm_v=R-1$. Put $M_v=m_0+\dots+m_v$. The step $i$ lies in the block with the number $1+M_{i-1}$, and a sequence of cuts is a cutting of $h$ exactly if every step lies in a block of its own letter: $h_i=U$ if and only if $M_{i-1}$ is odd. For $i=1$ this says $m_0\equiv\varepsilon_0(h)$; given it for $i-1$, it holds for $i$ exactly if $m_{i-1}\equiv[h_i\ne h_{i-1}]=\varepsilon_{i-1}(h)$. So the cuttings are the $m$ with $m_v\equiv\varepsilon_v(h)\pmod2$ for $v<C$, and then $m_C=R-1-\sum_{v<C}m_v\equiv R-1-E(h)\equiv0$. Finally $\sum_jt_j=\sum_vv\,m_v$, and $\sum_dQ^{\sum_vv\,d_v}$ over the $d$ with $\sum_vd_v=\mathfrak d$ is the generating function of the partitions with at most $\mathfrak d$ parts, each at most $C$, which is $\qbin{C+\mathfrak d}{C}$.
\end{proof}

\begin{lemma}[the contraction]\label{lem:contract}
Let $w\ge1$, $\sigma\in\{0,1\}$, $1\le a\le w$, and $a=w$ if $\sigma=1$. Let either $R\ge1$ be odd and $(\beta,\beta')=(1,1)$, or $R\ge2$ be even and $(\beta,\beta')=(w+1,w)$. Let $\mathcal G$ be the set of the paths $g$ in $[1,w+1]$ from $a+\sigma$ to $\beta$ whose canonical form $D^{\rho_1}U^{\rho_2}\cdots$ has exactly $R$ factors. For $g\in\mathcal G$ put $r(g)=(\rho_1-\sigma,\rho_2-1,\dots,\rho_R-1)$ and $h(g)=D^{r_1}U^{r_2}D^{r_3}\cdots$. Then
\begin{itemize}
\item[(i)] $r(g)\in\Z_{\ge0}^R$, and $h(g)$ is a path in $[1,w]$ from $a$ to $\beta'$ of length $|g|-\sigma-(R-1)$;
\item[(ii)] $g\mapsto(h(g),r(g))$ is a bijection from $\mathcal G$ onto the pairs $(h,r)$ of a path $h$ in $[1,w]$ from $a$ to $\beta'$ and a cutting $r$ of $h$ into $R$ blocks;
\item[(iii)] $W(g)=t_1+\dots+t_{R-1}+(R-1)\sigma+(R-1)(R-2)/2$, with the cuts $t_j$ of $r(g)$.
\end{itemize}
\end{lemma}

\begin{proof}
If $\sigma=1$, $g$ starts at the top $w+1$ of its strip and is not empty (it ends at $1$, or $R\ge2$), so $g_1=D$ and $\rho_1\ge1$; hence $r(g)\in\Z_{\ge0}^R$. Let $p_j$ be the height of $g$ after its first $j$ factors and $p'_j$ the height of the walk of $h(g)$ from $a$ after the first $j$ blocks of $r(g)$. Then $p_0=p'_0+\sigma$, $p_1=a+\sigma-\rho_1=p'_1$, and for $j\ge2$ the $j$-th factor changes the height by $(-1)^j\rho_j=(-1)^j(r_j+1)$, so
\[
p_j=p'_j+[j\text{ even}]\qquad(1\le j\le R).
\]
Inside a factor the heights are monotone, down in the odd factors and up in the even ones. So $g$ stays in $[1,w+1]$ exactly if $p_0\le w+1$, $p_j\ge1$ for odd $j$ and $p_j\le w+1$ for even $j$; and $h(g)$ stays in $[1,w]$ exactly if $a\le w$, $p'_j\ge1$ for odd $j$ and $p'_j\le w$ for even $j$. Given $1\le a\le w$ these are the same conditions. The ends: $p_R=p'_R$ for odd $R$ and $p_R=p'_R+1$ for even $R$. The lengths: $\sum\rho_j=\sum r_j+\sigma+R-1$. This is (i). Conversely, for a pair $(h,r)$ the word $D^{r_1+\sigma}U^{r_2+1}D^{r_3+1}\cdots$ is in canonical form with exactly $R$ factors, and by the same comparison it is a path in $[1,w+1]$ from $a+\sigma$ to $\beta$; the two maps are inverse to each other. This is (ii). The turning vertices of $g$ are $\rho_1+\dots+\rho_j=t_j+\sigma+(j-1)$ for $1\le j\le R-1$, which gives (iii).
\end{proof}

In words: in a strip of $w+1$ heights every run of a path has at least one step. Taking one step from every run (and none from the first run if $\sigma=0$) lowers every peak by one and keeps every valley; the result fits into a strip of $w$ heights, and runs of one step disappear. The cutting records where they were. This is the $\mathcal B$-transform of \cite{FW}, read backwards.

\subsection{The tuples are paths}

\begin{lemma}\label{lem:paths}
For all $\mu\ge0$ and $N\ge0$,
\[
\Phi^{(0)}(\mu,N)=Q^{-(N-\ell+1)/4}\sum_gQ^{W(g)/2},\qquad\Phi^{(1)}(\mu,N)=Q^{(N-k+\ell)/4}\sum_gQ^{W(g)/2},
\]
the sums over the paths $g$ of $N$ steps in $[1,k]$ with $n(g)=\mu$, from $\ell$ to $1$ in the first formula and from $\ell$ to $k$ in the second.
\end{lemma}

\begin{proof}
For $0\le i\le k-1$ and integers $n,C$ let
\[
\Phi_i(n,C)=\sum Q^{\sum_{r\le i}(n_r^2-n_r+\chi_rn_r)}\prod_{r\le i-1}\qbin{n_{r+1}-n_r+c_r}{c_r},
\]
the sum over $0\le n_1\le\dots\le n_i=n$ with $c_i=C$ and $c_r\ge0$ for all $r\le i$; $\Phi_0(n,C)=\delta_{n,0}\delta_{C,0}$, and $\Phi_{k-1}=\Phi^{(b)}$. Since $c_{i+1}=c_i+2n_{i+1}+\chi_{i+1}-b$,
\begin{equation}\label{eq:PhiRec}
\Phi_{i+1}(n',C')=Q^{n'^2-n'+\chi_{i+1}n'}\sum_{n\le n'}\qbin{n'-n+C}{C}\,\Phi_i(n,C),\qquad C=C'-2n'-\chi_{i+1}+b
\end{equation}
(no terms if $C<0$). Put $a_i=\min(i+1,\ell)$, so that $\chi_1+\dots+\chi_i=a_i-1$. We claim, for $0\le i\le k-1$:
\begin{align*}
\Phi_i(n,C)&=Q^{-(C-a_i+1)/4}\sum_hQ^{W(h)/2}&&(b=0),\\
\Phi_i(n,C)&=Q^{(C-i+a_i-1)/4}\sum_hQ^{W(h)/2}&&(b=1),
\end{align*}
the sums over the paths $h$ of $C$ steps in $[1,i+1]$ with $n(h)=n$, from $a_i$ to $1$ for $b=0$ and from $a_i$ to $i+1$ for $b=1$.
For $i=k-1$ this is the lemma, since $a_{k-1}=\ell$. For $i=0$ the strip is $[1,1]$, $a_0=1$, and the only path is the empty one, with $n=0$ and $W=0$: both sides are $\delta_{n,0}\delta_{C,0}$.

\emph{The step from $i$ to $i+1$.} We apply Lemma \ref{lem:contract} with $w=i+1$, $\sigma=\chi_{i+1}$ and $a=a_i$; then $a_i\le w$, and if $\sigma=1$ then $\ell>i+1$, so $a_i=i+1=w$; and $a_i+\sigma=a_{i+1}$.

\emph{$b=0$.} Let $n',C'\ge0$. A path $g$ in $[1,i+2]$ from $a_{i+1}$ to $1$ is empty or ends with $D$, so its canonical form has an odd number $R=2n(g)+1$ of factors. By Lemma \ref{lem:contract} with $R=2n'+1$, the paths $g$ of $C'$ steps with $n(g)=n'$ correspond to the pairs $(h,r)$ of a path $h$ in $[1,i+1]$ from $a_i$ to $1$ of $C=C'-\chi_{i+1}-2n'$ steps (so there is no such $g$ if $C<0$) and a cutting $r$ of $h$ into $2n'+1$ blocks, and $W(g)=\sum_jt_j+2n'\chi_{i+1}+n'(2n'-1)$. Such an $h$ is empty or ends with $D$, so $E(h)=2n(h)$, and by Lemma \ref{lem:cut} (for $C=0$ directly)
\[
\sum_gQ^{W(g)/2}=Q^{n'\chi_{i+1}+n'^2-n'/2}\sum_hQ^{W(h)/2}\,\qbin{C+n'-n(h)}{C}.
\]
By the claim for $i$ and \eqref{eq:PhiRec},
\begin{align*}
\Phi_{i+1}(n',C')&=Q^{n'^2-n'+\chi_{i+1}n'-(C-a_i+1)/4}\sum_hQ^{W(h)/2}\qbin{n'-n(h)+C}{C}\\
&=Q^{-n'/2-(C-a_i+1)/4}\sum_gQ^{W(g)/2},
\end{align*}
and $C'-a_{i+1}+1=C-a_i+1+2n'$. This is the claim for $i+1$.

\emph{$b=1$.} A non-empty path in $[1,i+2]$ from $a_{i+1}$ to $i+2$ ends with $U$, so its canonical form has $R=2n(g)$ factors and $n(g)\ge1$. First let $n'=0$: the only path with $n(g)=0$ is the empty one, which exists exactly if $C'=0$ and $a_{i+1}=i+2$, that is $\chi_{i+1}=1$. In \eqref{eq:PhiRec} only $n=0$ occurs, and by the claim for $i$, $\Phi_i(0,C)$ is $1$ if $C=0$ and $a_i=i+1$, and $0$ otherwise; here $C=C'-\chi_{i+1}+1=0$ means $C'=0$ and $\chi_{i+1}=1$, and then $a_i=i+1$. So both sides of the claim for $i+1$ are $1$ in this case and $0$ otherwise. Now let $n'\ge1$. By Lemma \ref{lem:contract} with $R=2n'$ the paths $g$ of $C'$ steps with $n(g)=n'$ correspond to the pairs $(h,r)$ of a path $h$ in $[1,i+1]$ from $a_i$ to $i+1$ of $C=C'-\chi_{i+1}-(2n'-1)$ steps, which is the $C$ of \eqref{eq:PhiRec}, and a cutting $r$ of $h$ into $2n'$ blocks; and $W(g)=\sum_jt_j+(2n'-1)\chi_{i+1}+(2n'-1)(n'-1)$. If $C\ge1$, $h$ ends with $U$ and $E(h)=2n(h)-1$, so $\mathfrak d=n'-n(h)$ in Lemma \ref{lem:cut}; if $C=0$ there is one cutting and $n(h)=0$. In both cases
\[
\sum_gQ^{W(g)/2}=Q^{(2n'-1)\chi_{i+1}/2+(2n'-1)(n'-1)/2}\sum_hQ^{W(h)/2}\,\qbin{C+n'-n(h)}{C}.
\]
Now $(2n'-1)\chi_{i+1}/2+(2n'-1)(n'-1)/2=n'^2-n'+\chi_{i+1}n'-n'/2+(1-\chi_{i+1})/2$, and $C'-(i+1)+a_{i+1}-1=C-i+a_i-1+2n'-2(1-\chi_{i+1})$. With the claim for $i$ and \eqref{eq:PhiRec} this gives $\Phi_{i+1}(n',C')=Q^{(C'-i-1+a_{i+1}-1)/4}\sum_gQ^{W(g)/2}$.
\end{proof}

\subsection{The collapse}

\begin{proposition}\label{prop:collapse}
For all $s,\kappa\ge0$,
\begin{align}
\mathsf N^{(0)}(s,\kappa)&=\sum_{\substack{1\le\rho\le k\\ \rho\equiv\kappa+1\ (2)}}Q^{\,(s^2+\kappa^2-2\kappa+(\ell-1)(\ell+3-2\rho))/4}\;X_s(\ell,\rho)\;\widetilde X_\kappa(1,\rho),\label{eq:coll0}\\
\mathsf N^{(1)}(s,\kappa)&=\sum_{\substack{1\le\rho\le k\\ \rho\equiv\kappa+k\ (2)}}Q^{\,(s^2+\kappa^2+\ell^2+2\ell-2\ell\rho+2(k-1)\rho-k^2)/4}\;X_s(\ell,\rho)\;\widetilde X_\kappa(1,k+1-\rho).\label{eq:coll1}
\end{align}
\end{proposition}

\begin{proof}
Let $N=s+\kappa$. By \eqref{eq:N} and Lemma \ref{lem:paths},
\[
\mathsf N^{(0)}(s,\kappa)=Q^{s(s+1)/2-(N-\ell+1)/4}\sum_gQ^{W(g)/2-s\,n(g)}
\]
over all paths $g$ of $N$ steps in $[1,k]$ from $\ell$ to $1$. Such a $g$ has $E(g)=2n(g)$ turning vertices among $0,\dots,N-1$, so
\[
\frac{W(g)}2-s\,n(g)=\frac12\sum_{v\text{ turning}}(v-s)=\frac{N(N-1)}4-\frac{Ns}2+\frac12\sum_{v\text{ straight}}(s-v),
\]
and $s(s+1)/2+N(N-1)/4-Ns/2-(N-\ell+1)/4=(s^2+\kappa^2-2\kappa+\ell-1)/4$. Now cut $g$ at the vertex $s$: $g=g'g''$ with $g'$ a path of $s$ steps from $\ell$ to $\rho$ and $g''$ a path of $\kappa$ steps from $\rho$ to $1$, where $\rho$ is the height at the vertex $s$; every such pair occurs once. The straight vertices $v<s$ are those of $g'$, with $s-v$ the distance to its end; the vertex $s$ has weight $0$; the straight vertices $v$ with $s<v<N$ are the straight vertices $u=v-s\in[1,\kappa-1]$ of $g''$, with $s-v=-u$. So by the forms (F) and (B) of Lemma \ref{lem:Y},
\[
\sum_gQ^{\frac12\sum_{v\text{ straight}}(s-v)}=\sum_\rho Y_s(\ell,\rho)\,Q^{-(\rho-1)(\rho-2)/4}\,\widetilde X_\kappa(1,\rho),
\]
where $Y_s(\ell,\rho)=Q^{(\ell-\rho)(\ell-\rho+1)/4}X_s(\ell,\rho)$, and $(\ell-\rho)(\ell-\rho+1)-(\rho-1)(\rho-2)=(\ell-1)(\ell+2-2\rho)$. This gives \eqref{eq:coll0}; the terms with $\rho\not\equiv\kappa+1$ are absent because there is no path of $\kappa$ steps from $\rho$ to $1$.

For $b=1$, $\mathsf N^{(1)}(s,\kappa)=Q^{s(s+1)/2+(N-k+\ell)/4}\sum_gQ^{W(g)/2-s\,n(g)}$ over the paths $g$ of $N$ steps from $\ell$ to $k$. A non-empty $g$ ends with $U$ and has $E(g)=2n(g)-1$, so $W(g)/2-s\,n(g)=\frac12\sum_{v\text{ turning}}(v-s)-\frac s2=N(N-1)/4-Ns/2-s/2+\frac12\sum_{v\text{ straight}}(s-v)$; for the empty $g$ ($N=0$, $s=0$) both sides are $0$. The constant is $s(s+1)/2+(N-k+\ell)/4+N(N-1)/4-Ns/2-s/2=(s^2+\kappa^2+\ell-k)/4$. Cutting at the vertex $s$ as before, with the forms (F) and (B$'$),
\[
\sum_gQ^{\frac12\sum_{v\text{ straight}}(s-v)}=\sum_\rho Q^{((\ell-\rho)(\ell-\rho+1)-(\rho-k)(\rho-k+1))/4}X_s(\ell,\rho)\,\widetilde X_\kappa(1,k+1-\rho),
\]
and $(\ell-\rho)(\ell-\rho+1)-(\rho-k)(\rho-k+1)=\ell^2-2\ell\rho+\ell+2(k-1)\rho-k^2+k$. This gives \eqref{eq:coll1}.
\end{proof}

\begin{remark}\label{rem:lit}
\textup{(a)} By \cite[(1.3)]{BLR} and \cite[Theorem 5]{Wa}, for $b=0$ and $n\ge0$ and for $b=1$ and $n\ge1$ (the values that occur in $B_\alpha$ and $A_\alpha$), $H_n(k,\ell;b;1/Q)$ is a power of $Q$ times the generating function of the partitions $\sum_{j=1}^{2n-b}j\,f_j$ with $f_1\le\ell-1$, $f_{2n-b}\le k-1$ and $f_j+f_{j+1}\le k-1$ for all $j$. (For $b=1$, $n=0$ and $\ell<k$ the hypothesis of \cite[Theorem 5]{Wa} is not satisfied.) In terms of the tuples of \eqref{eq:H} the number of parts of such a partition is $\sum_{t<k}(n-n_t)$ (compare \cite[Section 3, the sentence before (3.1)]{BP2}), and $c=(k-1)(2n-b)+\ell-1-2\sum_{t<k}(n-n_t)$. So the index $c=s+\kappa$ of this section sorts these partitions by their number of parts.

\textup{(b)} Berkovich and Paule \cite[(3.19)]{BP1} put a linear term into the exponent of the finite Andrews--Gordon sums and obtain one sum of products of two finitized characters of $M(2,2k+1)$, one at $q$ and one at $1/q$. The sum \eqref{eq:N} for $b=0$ is a power of $Q$ times a part of their sum at $q=1/Q$, namely the summands with $m_\nu=0$ in the notation of \cite[(3.6)]{BP1} ($\nu=k-1$; $m_\nu$ is the quantity defined there, not a summation index). One can show that in the language of paths these are the paths without horizontal steps, and that they are the paths of Lemma \ref{lem:paths}, reversed and lowered by one; for $k=2$ compare \cite[Section 2]{BP1}, where the paths have horizontal steps at height $0$ and the argument is given with paths. Proposition \ref{prop:collapse} is their argument for this part: the linear term is their shift of the path, the cut at the vertex $s$ is their cut at $0$, and one piece is read at $1/Q$. We do not use the comparison. For $k=2$ the formula of Berkovich and Paule is \cite[Proposition 1]{AKP} (a finite sum, for non-negative shifts), whose limit is \cite[(3.5)]{GIS}. The most general identity of this kind that we know is \cite[(3.3)]{BD}, with several length parameters; its factors are again finitizations of the whole Andrews--Gordon sums.
\end{remark}

\section{The matrix of the collapse, the moments, and the folding}\label{sec:rows}

In this section we sum the bilinear forms of Proposition \ref{prop:collapse} over $s$, which gives a $k\times k$ matrix $C$ that is the same for all components and both families (Proposition \ref{prop:matrix}), and we evaluate the sums over the lattice values that remain in the three cases $F_1=B_{2k+1}$, $A_3$ and $F_3=A_1$ (Theorem \ref{thm:rows}, Corollary \ref{cor:three}). The other components need the weights and are the subject of Section \ref{sec:weights}.

\subsection{Notation}
Let $K=k+1$, so that $p'=2K-1$ and $p=2K+1$. Series are in $\Q((Q^{1/2}))$. Let $\mathcal R=\Q[z,z^{-1}][[Q^{1/2}]]$, and write $\CT$ for the constant term in $z$ and $[z^d]f$ for the coefficient of $z^d$. As in \cite{K1} let, in $\mathcal R$,
\begin{gather*}
\Theta(z)=\Qi\,(z^2)_\infty\,(z^{-2})_\infty,\qquad E(z)=\frac{1}{(Q^{1/2}z)_\infty\,(Q^{1/2}/z)_\infty},\qquad H_\kappa(z)=\sum_{m=0}^{\kappa}\qbin{\kappa}{m}z^{\kappa-2m},\\
L(x)=\sum_{a,b\ge0}Q^{ab}x^{a+b+1}=\sum_{n\ge1}\gamma_nx^n,\qquad\gamma_n=\sum_{b=0}^{n-1}Q^{b(n-1-b)} .
\end{gather*}
With these the second statement of Theorem \ref{thm:B} reads
\[
u_{-\kappa}=-\tfrac12\,Q^{\kappa/2}\,\CT\bigl[\Theta(z)\,E(z)\,H_\kappa(z)\,L(Q^{1/2}z)\bigr]\qquad(\kappa\ge0).
\]
For integers $\rho,\sigma$ with $1\le\rho\le k$, $1\le\sigma\le2k$, and for $1\le\ell,\rho\le k$, let
\begin{gather*}
N(\rho,\sigma)=\sum_{n\in\Z}\Bigl(Q^{n(Kp'n+p'\rho-K\sigma)}-Q^{(Kn+\rho)(p'n+\sigma)}\Bigr),\\
C_{\ell,\rho}=(-1)^{\ell-\rho}\,Q^{((\ell-\rho)^2+\ell-1)/2}\,\frac{N(\rho,2\ell)}{\Qi}.
\end{gather*}
All exponents in $N(\rho,\sigma)$ are non-negative, because $|p'\rho-K\sigma|<Kp'$; so $N(\rho,\sigma)\in\Z[[Q]]$ and $C_{\ell,\rho}\in\Z[[Q^{1/2}]]$. (The $N(\rho,\sigma)$ are the numerators of the characters of the minimal model $M(k+1,2k+1)$; we do not use this.)

\subsection{The sum over \texorpdfstring{$s$}{s}}

\begin{lemma}\label{lem:durfee}
For $1\le r,s\le k$,
\[
\sum_{\substack{L\ge0\\ L\equiv r-s\ (2)}}Q^{L^2/4}\,\frac{X_L(r,s)}{(Q)_L}=Q^{(r-s)^2/4}\,\frac{N(s,2r)}{\Qi}.
\]
\end{lemma}

\begin{proof}
For every integer $t$,
\begin{equation}\label{eq:durfee}
\sum_{\substack{L\ge|t|\\ L\equiv t\ (2)}}\frac{Q^{L^2/4}}{(Q)_L}\qbin{L}{\frac{L+t}2}=\frac{Q^{t^2/4}}{\Qi}.
\end{equation}
Indeed with $a=(L-|t|)/2$ the term is $Q^{t^2/4}\,Q^{a(a+|t|)}/((Q)_a(Q)_{a+|t|})$, and $\sum_{a\ge0}Q^{a(a+|t|)}/((Q)_a(Q)_{a+|t|})=1/\Qi$ by Durfee rectangles: a partition $\lambda$ has a largest $a\ge0$ with $\lambda_a\ge a+|t|$; removing the rectangle with $a$ rows and $a+|t|$ columns leaves a partition with at most $a$ parts to its right and a partition with parts at most $a+|t|$ below it.

In \eqref{eq:X} all exponents of $Q$ are non-negative for $1\le r,s\le k$ (because $|Kr-ks|<kK$), so the terms of the left side of the lemma, indexed by $L$, $j$ and the two sums of \eqref{eq:X}, have order at least $L^2/4$, and for every $L$ only finitely many are not zero: the family is summable. Sum over $L$ first, by \eqref{eq:durfee}. In the first sum of \eqref{eq:X} the binomial is $\qbin{L}{(L+t)/2}$ with $t=s-r-2Kj$, and
\[
j(kKj+Kr-ks)+\tfrac14(r-s+2Kj)^2=\tfrac14(r-s)^2+Kp'j^2+(2Kr-p's)j .
\]
In the second sum $t=-s-r-2Kj$, and
\begin{align*}
(kj+r)(Kj+s)+\tfrac14(r+s+2Kj)^2&=\tfrac14(r-s)^2+Kp'j^2+(2Kr+p's)j+2rs\\
&=\tfrac14(r-s)^2+(Kj+s)(p'j+2r).
\end{align*}
With $n=-j$ in the first case and $n=j$ in the second these are $\frac14(r-s)^2$ plus the exponents of $N(s,2r)$.
\end{proof}

For integers $r$ and $\kappa\ge0$ and $1\le\rho\le k$ let
\[
V_\kappa(r,\rho)=Q^{(\kappa^2-(\rho-r)^2)/4}\,\widetilde X_\kappa(r,\rho)\quad\text{if }\kappa\equiv r-\rho\pmod2,\qquad V_\kappa(r,\rho)=0\quad\text{otherwise.}
\]

\begin{lemma}\label{lem:V}
\begin{itemize}
\item[(i)] $V_\kappa(r,\rho)=\sum_{j\in\Z}\Bigl(Q^{Kj^2-\rho j}\qbin{\kappa}{\frac{\kappa-r+\rho}2-Kj}-Q^{Kj^2+\rho j}\qbin{\kappa}{\frac{\kappa-r-\rho}2-Kj}\Bigr)$; it is a polynomial in $Q$ with integer coefficients.
\item[(ii)] $V_\kappa(k,\rho)=Q^{(k-\rho-\kappa)/2}\,V_\kappa(1,k+1-\rho)$.
\item[(iii)] $V_0(k+1,\rho)=0$, and $V_\kappa(k+1,\rho)=Q^{(k+1-\rho-\kappa)/2}\,(1-Q^\kappa)\,V_{\kappa-1}(1,k+1-\rho)$ for $\kappa\ge1$.
\item[(iv)] The order of $V_\kappa(1,\rho)$ in $Q$ is at least $(\kappa-\rho+1)/4$.
\end{itemize}
\end{lemma}

\begin{proof}
(i) At $1/Q$ the binomial $\qbin\kappa m$ becomes $Q^{-m(\kappa-m)}\qbin\kappa m$, and $m(\kappa-m)=(\kappa^2-t^2)/4$ for $m=(\kappa+t)/2$. In the first sum of $\widetilde X_\kappa(r,\rho)$ the term $j$ has $t=\rho-r-2Kj$, and its exponent, with the factor in front, is
\[
\tfrac14\bigl(t^2-(\rho-r)^2\bigr)-j(kKj+Kr-k\rho)=K^2j^2-Kj(\rho-r)-kKj^2-Kjr+kj\rho=Kj^2-\rho j .
\]
In the second sum $t=-\rho-r-2Kj$, $\frac14(t^2-(\rho-r)^2)=r\rho+Kj(\rho+r)+K^2j^2$, and subtracting $(kj+r)(Kj+\rho)$ leaves $Kj^2+\rho j$. For $1\le\rho\le k$ both exponents are non-negative.

(ii), (iii) From \eqref{eq:X}, for all integers $r,s$:
\begin{equation}\label{eq:Xsym}
X_L(-r,-s)=X_L(r,s),\qquad X_L(r,-s)=-Q^{-rs}\,X_L(r,s).
\end{equation}
For the first, replace $j$ by $-j$ and use $\qbin Lm=\qbin L{L-m}$. For the second, $(kj+r)(Kj+s)=j(kKj+Kr+ks)+rs$, so the second term of $X_L(r,s)$ is $Q^{rs}$ times the first term of $X_L(r,-s)$, and the second term of $X_L(r,-s)$ is $Q^{-rs}$ times the first term of $X_L(r,s)$. Now let $1\le s\le k$. By Lemma \ref{lem:Xrec} with $r=1$ and with $r=k$, for $L\ge1$,
\begin{align*}
X_L(1,s)&=X_{L-1}(k-1,k+1-s),\\
X_L(k,s)&=Q^{(L-k+s)/2}X_{L-1}(k-1,s)=Q^{(L-k+s)/2}X_L(1,k+1-s),
\end{align*}
and $X_L(k,s)=Q^{(L-k+s)/2}X_L(1,k+1-s)$ holds for $L=0$ too (both sides are $\delta_{s,k}$). By Lemma \ref{lem:Xrec} with $r=k+1$, by \eqref{eq:Xsym} in the form $X_{L-1}(-1,t)=X_{L-1}(1,-t)=-Q^{-t}X_{L-1}(1,t)$ with $t=k+1-s$, and by the formula for $X_{L-1}(k,s)$,
\begin{align*}
X_L(k+1,s)&=X_{L-1}(-1,k+1-s)+Q^{(L-k-1+s)/2}X_{L-1}(k,s)\\
&=-Q^{s-k-1}(1-Q^{L})\,X_{L-1}(1,k+1-s)\qquad(L\ge1),
\end{align*}
and $X_0(k+1,s)=0$, since in \eqref{eq:X} with $L=0$ a term is not zero only if $s\equiv\pm(k+1)\pmod{2K}$. Replacing $Q$ by $1/Q$ gives $\widetilde X_\kappa(k,\rho)=Q^{-(\kappa-k+\rho)/2}\widetilde X_\kappa(1,k+1-\rho)$ and $\widetilde X_\kappa(k+1,\rho)=Q^{k+1-\rho-\kappa}(1-Q^\kappa)\widetilde X_{\kappa-1}(1,k+1-\rho)$. The factors in the definition of $V$ are the same for $V_\kappa(k,\rho)$ and $V_\kappa(1,k+1-\rho)$, which gives (ii); for (iii) they differ by $Q$ to the power $\frac14(\kappa^2-(\rho-k-1)^2)-\frac14((\kappa-1)^2-(k-\rho)^2)=(\kappa-k+\rho-1)/2$.

(iv) For $k=1$, $V_\kappa(1,1)=\delta_{\kappa,0}$ by Lemma \ref{lem:Xrec} ($X_L(1,1)=X_{L-1}(0,1)=0$ for $L\ge1$). Let $k\ge2$. By the form (B) of Lemma \ref{lem:Y}, $Q^{-(\rho-1)(\rho-2)/4}\widetilde X_\kappa(1,\rho)$ is a sum of powers $Q^{-\frac12\sum u}$ with $u$ running over a subset of $[1,\kappa-1]$, so its order is at least $-\kappa(\kappa-1)/4$, and $\frac14(\kappa^2-(\rho-1)^2)+\frac14(\rho-1)(\rho-2)-\frac14\kappa(\kappa-1)=\frac14(\kappa-\rho+1)$.
\end{proof}

For a Laurent polynomial $w$ in $x$ over $\Z[q,q^{-1}]$, with $w^\vee$ as in Section \ref{sec:rule}, for $1\le\rho\le k$ and an integer $r$ let
\begin{align*}
\mathfrak M_\rho[w]&=\sum_{\kappa\ge0}\frac{Q^{-\kappa/2}\,V_\kappa(1,\rho)}{(Q)_\kappa}\;\Lambda\bigl[x^{-\kappa}w^\vee(x)\bigr],\\
\mathfrak M'_\rho[w]&=Q^{-\rho/2}\sum_{\kappa\ge0}\frac{V_\kappa(1,k+1-\rho)}{(Q)_\kappa}\;\Lambda'\bigl[x^{1-\kappa}w^\vee(x)\bigr],\\
\mathfrak N_{r,\rho}&=\sum_{\kappa\ge0}\frac{Q^{-\kappa/2}\,V_\kappa(r,\rho)}{(Q)_\kappa}\;u_{-\kappa}.
\end{align*}
These sums converge in $\Q((Q^{1/2}))$. By Lemma \ref{lem:lattice}, $u_t\in\frac12\Z[[Q]]$ for all $t$ and $u_{-\kappa}$ has order at least $\kappa$; so $\Lambda[x^{-\kappa}w^\vee]$ has order at least $\kappa-c_w$ and $\Lambda'[x^{1-\kappa}w^\vee]$ has order at least $-c_w$, with a constant $c_w$. Hence the terms of $\mathfrak M_\rho[w]$ and of $\mathfrak N_{r,\rho}$ have order at least $\kappa/2-c_w$, and those of $\mathfrak M'_\rho[w]$ have order at least $(\kappa-k)/4-c_w$ by Lemma \ref{lem:V} (iv).

\begin{proposition}\label{prop:matrix}
Let $k\ge2$. For every component $(\alpha,\beta)$, with $m=(p-\alpha)/2$,
\[
\Rl(B_\alpha)=\sum_{\rho=1}^{k}C_{\ell,\rho}\;\mathfrak M_\rho[\psi_m],\qquad
\Rl(A_\alpha)=-Q^{1/2}\sum_{\rho=1}^{k}C_{\ell,\rho}\;\mathfrak M'_\rho[\varphi_\alpha].
\]
Moreover $\mathfrak M_\rho[1]=\mathfrak N_{1,\rho}$, $\mathfrak M'_\rho[1]=Q^{-k/2}\,\mathfrak N_{k,\rho}$ and $\mathfrak M'_\rho[x]=Q^{-(k+1)/2}\,\mathfrak N_{k+1,\rho}$, so that
\begin{gather*}
\Rl(F_1(k,\ell))=\sum_\rho C_{\ell,\rho}\,\mathfrak N_{1,\rho},\qquad
\Rl(A_3(k,\ell))=-Q^{(1-k)/2}\sum_\rho C_{\ell,\rho}\,\mathfrak N_{k,\rho},\\
\Rl(F_3(k,\ell))=-Q^{-k/2}\sum_\rho C_{\ell,\rho}\,\mathfrak N_{k+1,\rho}.
\end{gather*}
\end{proposition}

\begin{proof}
By \eqref{eq:ruleB} and \eqref{eq:coll0}, and since $Q^{(\kappa^2-2\kappa)/4}\widetilde X_\kappa(1,\rho)=Q^{(\rho-1)^2/4}Q^{-\kappa/2}V_\kappa(1,\rho)$, the rule of $B_\alpha$ is the sum over $s,\kappa\ge0$ and $1\le\rho\le k$ of
\[
(-1)^s\,\frac{Q^{s^2/4}X_s(\ell,\rho)}{(Q)_s}\;Q^{((\ell-1)(\ell+3-2\rho)+(\rho-1)^2)/4}\;\frac{Q^{-\kappa/2}V_\kappa(1,\rho)}{(Q)_\kappa}\;\Lambda\bigl[x^{-\kappa}\psi_m^\vee(x)\bigr]
\]. By Lemma \ref{lem:Y}, $Q^{(\ell-\rho)(\ell-\rho+1)/4}X_s(\ell,\rho)$ is a polynomial in $Q^{1/2}$, so the term has order at least $s^2/4+\kappa/2-c$ with a constant $c$: the family indexed by $(s,\kappa,\rho)$ is summable, and its sums over $\rho$ are the terms of \eqref{eq:ruleB}, which are a grouping of the summable family of Section \ref{sec:rule} (Remark \ref{rem:regroup}). So we may sum over $s$ first. The term vanishes unless $s\equiv\ell-\rho\pmod 2$, and by Lemma \ref{lem:durfee} with $(r,s)=(\ell,\rho)$,
\[
\sum_{s}(-1)^s\,\frac{Q^{s^2/4}X_s(\ell,\rho)}{(Q)_s}=(-1)^{\ell-\rho}\,Q^{(\ell-\rho)^2/4}\,\frac{N(\rho,2\ell)}{\Qi}.
\]
Since $(\ell-1)(\ell+3-2\rho)+(\rho-1)^2+(\ell-\rho)^2=2(\ell-\rho)^2+2(\ell-1)$, the coefficient of the sum over $\kappa$ is $C_{\ell,\rho}$. This is the first formula.

For $A_\alpha$, by \eqref{eq:ruleA} and \eqref{eq:coll1} and $Q^{\kappa^2/4}\widetilde X_\kappa(1,k+1-\rho)=Q^{(k-\rho)^2/4}V_\kappa(1,k+1-\rho)$, the rule is minus the sum of
\[
(-1)^s\,\frac{Q^{s^2/4}X_s(\ell,\rho)}{(Q)_s}\;Q^{(\ell^2+2\ell-2\ell\rho+2(k-1)\rho-k^2+(k-\rho)^2)/4}\;\frac{V_\kappa(1,k+1-\rho)}{(Q)_\kappa}\;\Lambda'\bigl[x^{1-\kappa}\varphi_\alpha^\vee(x)\bigr],
\]
a summable family by Lemma \ref{lem:V} (iv). The sum over $s$ is as before, and $\ell^2+2\ell-2\ell\rho+2(k-1)\rho-k^2+(k-\rho)^2+(\ell-\rho)^2=2(\ell-\rho)^2+2(\ell-1)+2(1-\rho)$. So the coefficient of $\sum_\kappa V_\kappa(1,k+1-\rho)\Lambda'[\,\cdot\,]/(Q)_\kappa$ is $-C_{\ell,\rho}\,Q^{(1-\rho)/2}$, which is the second formula.

The three special cases. $\Lambda[x^{-\kappa}]=u_{-\kappa}$ gives $\mathfrak M_\rho[1]=\mathfrak N_{1,\rho}$. Next $\Lambda'[x^{1-\kappa}]=Q^{-\kappa}u_{-\kappa}$, and by Lemma \ref{lem:V} (ii) $V_\kappa(1,k+1-\rho)=Q^{(\kappa+\rho-k)/2}V_\kappa(k,\rho)$; so $\mathfrak M'_\rho[1]=Q^{-k/2}\sum_\kappa Q^{-\kappa/2}V_\kappa(k,\rho)u_{-\kappa}/(Q)_\kappa$. Finally $x^\vee=x^{-1}$ and $\Lambda'[x^{-\kappa}]=Q^{-\kappa-1}u_{-\kappa-1}$, and by Lemma \ref{lem:V} (iii) with $\kappa+1$ in place of $\kappa$, $V_\kappa(1,k+1-\rho)/(Q)_\kappa=Q^{(\kappa+\rho-k)/2}\,V_{\kappa+1}(k+1,\rho)/(Q)_{\kappa+1}$; so
\[
\mathfrak M'_\rho[x]=Q^{-(k+1)/2}\sum_{\kappa\ge0}\frac{Q^{-(\kappa+1)/2}\,V_{\kappa+1}(k+1,\rho)}{(Q)_{\kappa+1}}\,u_{-\kappa-1}=Q^{-(k+1)/2}\,\mathfrak N_{k+1,\rho},
\]
because $V_0(k+1,\rho)=0$. The last line of the proposition follows with $\psi_1=1$, $\varphi_3=1$, $\varphi_1=x$.
\end{proof}

\subsection{Moments}
For integers $N$ and $\kappa\ge0$ let $\mu_{N,\kappa}=\CT[\Theta(z)\,z^N H_\kappa(z)]$, a polynomial in $Q$. For $1\le\rho\le k$ and an integer $r$ let, in $\mathcal R$,
\[
\vartheta_{\pm\rho}(z)=\sum_{j\in\Z}Q^{Kj^2\mp\rho j}\,z^{\pm\rho-2Kj},\qquad G_{r,\rho}(z)=(z^{-r}-z^{r})\bigl(\vartheta_\rho(z)-\vartheta_{-\rho}(z)\bigr).
\]

\begin{lemma}\label{lem:moments}
\begin{itemize}
\item[(i)] \textup{(\cite[Lemma 4.1]{K1})} $\mu_{N,\kappa}=0$ unless $N\equiv\kappa\pmod2$ and $|N|\ge\kappa$; $\mu_{\pm\kappa,\kappa}=(Q)_\kappa$ for $\kappa\ge1$ and $\mu_{0,0}=2$; and $\mu_{-N,\kappa}=\mu_{N,\kappa}$.
\item[(ii)] For every integer $N$, $z^N+z^{-N}=\sum_{\kappa\ge0}\mu_{N,\kappa}\,H_\kappa(z)/(Q)_\kappa$, a finite sum.
\item[(iii)] For all integers $N$ and $r$ and $1\le\rho\le k$: $\sum_{\kappa\ge0}V_\kappa(r,\rho)\,\mu_{N,\kappa}/(Q)_\kappa=[z^N]\,G_{r,\rho}(z)$, a finite sum; and $G_{r,\rho}(1/z)=G_{r,\rho}(z)$.
\end{itemize}
\end{lemma}

\begin{proof}
(i) In \cite[Lemma 4.1 (ii), (iii)]{K1}, $\CT[\Theta H_\kappa z^{\kappa+2j}]$ is computed for all $j$: it is $0$ for $-\kappa<j<0$, it is $(Q)_\kappa$ for $j=0$, $\kappa\ge1$, and $2$ for $j=\kappa=0$, and $\CT[\Theta H_\kappa z^N]=0$ for $N\not\equiv\kappa$. The symmetry holds because $\Theta$ and $H_\kappa$ are invariant under $z\to1/z$.

(ii) By (i), $\CT[\Theta H_\kappa H_\lambda]=0$ for $\kappa\ne\lambda$, since the polynomial with the smaller index has only exponents of absolute value below the larger index; and $\CT[\Theta H_\kappa^2]=\CT[\Theta H_\kappa(z^\kappa+z^{-\kappa})]=2(Q)_\kappa$ for $\kappa\ge1$, $\CT[\Theta H_0^2]=2$. Let $N\ge0$. Since $H_\kappa=z^\kappa+z^{-\kappa}+{}$(terms of smaller exponents) for $\kappa\ge1$ and $H_0=1$, the symmetric Laurent polynomial $z^N+z^{-N}$ is a combination $\sum_{\kappa\le N}a_\kappa H_\kappa$. Pairing with $\Theta H_\lambda$ gives $2\mu_{N,\lambda}=2a_\lambda(Q)_\lambda$. For $N<0$ use $\mu_{-N,\kappa}=\mu_{N,\kappa}$.

(iii) Taking the coefficient of $z^t$ in (ii): $\sum_\kappa\qbin{\kappa}{(\kappa+t)/2}\mu_{N,\kappa}/(Q)_\kappa=\delta_{t,N}+\delta_{t,-N}$ for all integers $t$ (the binomial is $0$ if $\kappa\not\equiv t$). For a given $N$ only $\kappa\le|N|$ contribute, and each $V_\kappa$ is a finite sum over $j$. By Lemma \ref{lem:V} (i), with $t_1=\rho-r-2Kj$ and $t_2=-\rho-r-2Kj$ (and $\qbin\kappa m=\qbin\kappa{\kappa-m}$),
\[
\sum_\kappa\frac{V_\kappa(r,\rho)\,\mu_{N,\kappa}}{(Q)_\kappa}=\sum_j\Bigl(Q^{Kj^2-\rho j}(\delta_{t_1,N}+\delta_{t_1,-N})-Q^{Kj^2+\rho j}(\delta_{t_2,N}+\delta_{t_2,-N})\Bigr),
\]
which is the coefficient of $z^N$ in
\begin{multline*}
\sum_j\Bigl(Q^{Kj^2-\rho j}(z^{t_1}+z^{-t_1})-Q^{Kj^2+\rho j}(z^{t_2}+z^{-t_2})\Bigr)\\
=z^{-r}\vartheta_\rho(z)+z^{r}\vartheta_\rho(1/z)-z^{-r}\vartheta_{-\rho}(z)-z^{r}\vartheta_{-\rho}(1/z).
\end{multline*}
With $j\to-j$, $\vartheta_\rho(1/z)=\vartheta_{-\rho}(z)$. So this is $G_{r,\rho}(z)$, and it is invariant under $z\to1/z$.
\end{proof}

\subsection{A product of two theta series}
Let $1\le\ell\le k$ and $\beta=p'-2\ell$. For an integer $m$ let
\[
b_\beta(m)=\begin{cases}(-1)^{\lfloor m/p'\rfloor}\,Q^{\,m(m+2)/(2p')+((p'-2)^2-\beta^2)/(8p')}&\text{if }m+1\equiv\pm\ell\pmod{p'},\\0&\text{otherwise,}\end{cases}
\]
and let $B_\beta(z)=\sum_{m\in\Z}b_\beta(m)\,z^{-m}$ and $J(z)=\sum_{n\in\Z}(-1)^nQ^{n^2/2}z^n$. By the Jacobi triple product identity $\sum_n(-1)^nQ^{n(n-1)/2}x^n=\Qi(x)_\infty(Q/x)_\infty$ at $x=Q^{1/2}z$,
\begin{equation}\label{eq:J}
J(z)=\Qi\,(Q^{1/2}z)_\infty\,(Q^{1/2}/z)_\infty=\Qi/E(z).
\end{equation}

\begin{lemma}\label{lem:theta2}
The exponents of $Q$ in $B_\beta$ are non-negative half-integers, each occurring finitely often, so $B_\beta\in\mathcal R$; and
\[
\sum_{\rho=1}^{k}(-1)^{\ell-\rho}\,Q^{((\ell-\rho)^2+\ell-1)/2}\,N(\rho,2\ell)\,\bigl(\vartheta_\rho(z)-\vartheta_{-\rho}(z)\bigr)=-z^{-1}\,J(z)\,B_\beta(z).
\]
Hence for every integer $r$
\[
E(z)\sum_{\rho=1}^{k}C_{\ell,\rho}\,G_{r,\rho}(z)=(z^{r-1}-z^{-r-1})\,B_\beta(z).
\]
\end{lemma}

\begin{proof}
In this proof exponents of $Q$ are in $\frac1{4Kp'}\Z$, and $S(c)=\sum_{t\in\Z}Q^{(2Kp't+c)^2/(4Kp')}$ for an integer $c$; $S(-c)=S(c)=S(c+2Kp')$.

\emph{The series $B_\beta$.} Put $\bar m=m+1$. Then $b_\beta(m)\ne0$ exactly for $\bar m=p't+\varepsilon\ell$ with $t\in\Z$, $\varepsilon=\pm1$, and then
\[
b_\beta(m)=\varepsilon\,(-1)^t\,Q^{(\bar m^2-\ell^2)/(2p')+(\ell-1)/2}.
\]
Indeed $m(m+2)=\bar m^2-1$ and $((p'-2)^2-(p'-2\ell)^2)/(8p')=(\ell-1)/2+(1-\ell^2)/(2p')$; for $\bar m=p't+\ell$, $\lfloor m/p'\rfloor=t$, and for $\bar m=p't-\ell$, $m=p'(t-1)+(p'-\ell-1)$ and $\lfloor m/p'\rfloor=t-1$. The exponent is $t(p't+2\varepsilon\ell)/2+(\ell-1)/2$, a non-negative half-integer because $2\ell<p'$.

\emph{The right side.} The coefficient of $z^d$ in $-z^{-1}J(z)B_\beta(z)$ is the sum over $n-\bar m=d$ of $-(-1)^nQ^{n^2/2}b_\beta(\bar m-1)$. For $n=d+\bar m$,
\[
\frac{n^2}2+\frac{\bar m^2}{2p'}=\frac{d^2}{4K}+\frac{(p'd+2K\bar m)^2}{4Kp'},\qquad(-1)^{n+t}=(-1)^{d+(p'+1)t+\varepsilon\ell}=(-1)^{d+\ell},
\]
and $p'd+2K\bar m=2Kp't+(p'd+2K\varepsilon\ell)$. So the coefficient is
\[
R_d=-(-1)^{d+\ell}\,Q^{(\ell-1)/2-\ell^2/(2p')+d^2/(4K)}\,\bigl(S(p'd+2K\ell)-S(p'd-2K\ell)\bigr).
\]

\emph{The left side.} Completing the squares, $N(\rho,2\ell)=Q^{-(p'\rho-2K\ell)^2/(4Kp')}\bigl(S(p'\rho-2K\ell)-S(p'\rho+2K\ell)\bigr)$. The exponents of $z$ in $\vartheta_\rho$ are $d=\rho-2Kj$ and in $\vartheta_{-\rho}$ they are $d=-\rho-2Kj$; for $1\le\rho\le k$ these are all residues modulo $2K$ except $0$ and $K$, each $d$ once.

\emph{Comparison.} For $d=\rho-2Kj$: $S(p'd\pm2K\ell)=S(p'\rho\pm2K\ell)$, so $R_d=(-1)^{\rho+\ell}Q^{e}N(\rho,2\ell)$ with
\[
e=\frac{\ell-1}2-\frac{\ell^2}{2p'}+\frac{(\rho-2Kj)^2}{4K}+\frac{(p'\rho-2K\ell)^2}{4Kp'}=\frac{\ell-1}2+\frac{(\ell-\rho)^2}2+Kj^2-\rho j
\]
(the terms in $\rho^2$: $1/(4K)+p'/(4K)=1/2$; the terms in $\ell^2$: $-1/(2p')+K/p'=1/2$). This is the coefficient of $z^d$ on the left. For $d=-\rho-2Kj$: $S(p'd+2K\ell)=S(p'\rho-2K\ell)$ and $S(p'd-2K\ell)=S(p'\rho+2K\ell)$, so $R_d=-(-1)^{\rho+\ell}Q^{e'}N(\rho,2\ell)$ with $e'=\frac12(\ell-1)+\frac12(\ell-\rho)^2+Kj^2+\rho j$, again the left side. For $d\equiv0\pmod{2K}$: $p'd\equiv0\pmod{2Kp'}$ and $S(2K\ell)-S(-2K\ell)=0$. For $d\equiv K\pmod{2K}$: $p'd\equiv Kp'\pmod{2Kp'}$ and $S(Kp'+2K\ell)=S(-Kp'-2K\ell)=S(Kp'-2K\ell)$, so $R_d=0$.

\emph{The consequence.} Divide by $\Qi$, multiply by $E(z)(z^{-r}-z^{r})$ and use \eqref{eq:J}; $-z^{-1}(z^{-r}-z^{r})=z^{r-1}-z^{-r-1}$.
\end{proof}

In the coordinates $(d,c)=(n-\bar m,\,p'n+\bar m)$ the form $n^2/2+\bar m^2/(2p')$ is $d^2/(4K)+c^2/(4Kp')$: the first part is the exponent of the series $\vartheta_{\pm\rho}$, the second that of the numerators $N(\rho,2\ell)$. No identity between characters is used.

\subsection{The rows as double sums}

\begin{lemma}\label{lem:double}
Let $k\ge1$, $r$ an integer, $1\le\rho\le k$ and $1\le\ell\le k$. In all double sums $n=a+b+1$.
\begin{itemize}
\item[(i)] $\mathfrak N_{r,\rho}=-\frac12\sum_{n\ge1}\gamma_n\,Q^{n/2}\,\CT\bigl[z^n\,E(z)\,G_{r,\rho}(z)\bigr]$.
\item[(ii)] For every integer $n$: $\sum_\rho C_{\ell,\rho}\,\CT[z^nE(z)G_{r,\rho}(z)]=b_\beta(n+r-1)-b_\beta(n-r-1)$.
\item[(iii)] $\sum_\rho C_{\ell,\rho}\,\mathfrak N_{r,\rho}=-\frac12\sum_{a,b\ge0}Q^{ab+n/2}\bigl(b_\beta(n+r-1)-b_\beta(n-r-1)\bigr)$.
\end{itemize}
\end{lemma}

\begin{proof}
(i) Write $E(z)=\sum_iE_iz^i$; $E_i=\sum_{a-b=i}Q^{(a+b)/2}/((Q)_a(Q)_b)$ has order at least $|i|/2$ in $Q$. By Theorem \ref{thm:B},
\[
Q^{-\kappa/2}u_{-\kappa}=-\tfrac12\,\CT\bigl[\Theta\,E\,H_\kappa\,L(Q^{1/2}z)\bigr]=-\tfrac12\sum_{n\ge1}\sum_{i\in\Z}\gamma_n\,Q^{n/2}\,E_i\,\mu_{n+i,\kappa},
\]
and $\mu_{n+i,\kappa}=0$ unless $\kappa\le|n+i|\le n+|i|$. So the family $V_\kappa(r,\rho)\,\gamma_nQ^{n/2}\,E_i\,\mu_{n+i,\kappa}/(Q)_\kappa$, indexed by $(\kappa,n,i)$, has orders at least $(n+|i|)/2$ and finitely many members below any given order: it is summable, and its sum is $-2\,\mathfrak N_{r,\rho}$. Summing over $\kappa$ first, by Lemma \ref{lem:moments} (iii),
\[
\mathfrak N_{r,\rho}=-\tfrac12\sum_{n\ge1}\gamma_nQ^{n/2}\sum_iE_i\,[z^{n+i}]G_{r,\rho}=-\tfrac12\sum_{n\ge1}\gamma_nQ^{n/2}\,\CT\bigl[z^n\,E\,G_{r,\rho}\bigr],
\]
using $[z^{n+i}]G_{r,\rho}=[z^{-n-i}]G_{r,\rho}$.

(ii) By Lemma \ref{lem:theta2} the left side is the coefficient of $z^{-n}$ in $(z^{r-1}-z^{-r-1})\sum_mb_\beta(m)z^{-m}$.

(iii) From (i) and (ii), and $\sum_{n\ge1}\gamma_nQ^{n/2}f(n)=\sum_{a,b\ge0}Q^{ab+n/2}f(n)$.
\end{proof}

\subsection{The folding}

\begin{lemma}\label{lem:fold}
Let $k\ge1$, $1\le\ell\le k$, $\beta=p'-2\ell$, $0\le j\le k$ and $\alpha=p'-2j$. Then
\[
2\,Q^{j/2}\,\Nm_{(\alpha,\beta)}(Q)=\sum_{a,b\ge0}Q^{ab+n/2}\bigl(b_\beta(n+j)-b_\beta(n-j-2)\bigr),\qquad n=a+b+1.
\]
\end{lemma}

\begin{proof}
We write the points of \eqref{eq:Nm} as $X=2pn_0+\alpha$, $Y=2p'\nu+\beta$, so that the term of \eqref{eq:Nm} is $w\,(-1)^{n_0+\nu}Q^{(pY^2-p'X^2+p'\alpha^2-p\beta^2)/(8pp')}$. The summand on the right depends on $a,b$ through $ab$ and $a+b$, so the sum is the sum over $a\ge b\ge0$ with the weight $2$ for $a>b$ and $1$ for $a=b$. For $a\ge b\ge0$ we attach a point to each of the two terms:
\begin{center}
\begin{tabular}{l|l|l|l}
term & $m$ & $X$ & $|Y|$\\\hline
$b_\beta(n+j)$ & $n+j$ & $-(2pb+p+2j+2)$ & $2a+2(p'+1)b+p+2j+2$\\
$-b_\beta(n-j-2)$ & $n-j-2$ & $2pb+\alpha$ & $2a+2(p'+1)b+\alpha$
\end{tabular}
\end{center}
with $Y=\pm|Y|$, the sign being the one for which $Y\equiv\beta\pmod{2p'}$ (see below).

\emph{Exponents.} For both rows
\[
8pp'\Bigl(ab+\frac{n-j}2+\frac{m(m+2)}{2p'}+\frac{(p'-2)^2-\beta^2}{8p'}\Bigr)=pY^2-p'X^2+p'\alpha^2-p\beta^2 .
\]
Indeed $8pp'\,ab+4p\,n^2=4pa^2+4pb^2+8p(p'+1)ab+8p(a+b)+4p$, and $p\,(2a+2(p'+1)b)^2-p'(2pb)^2$ has the same quadratic part, since $4p(p'+1)^2-4p^2p'=4p$. The linear parts are $4p(p'\pm(2j+2))\,n$ and fix the constants $p+2j+2$ in the first row and $\alpha$ in the second. The constant terms agree: for the second row, at $a=b=0$, $4p((1-j)p'+j^2-1)+p((p'-2)^2-\beta^2)-2\alpha^2=p'\alpha^2-p\beta^2$, and for the first row $4p((1-j)p'+(j+1)(j+3))+p((p'-2)^2-\beta^2)-2(p+2j+2)^2=p'\alpha^2-p\beta^2$; both are polynomial identities in $p'$ and $j$ with $p=p'+2$, $\alpha=p'-2j$.

\emph{The cone.} In both rows $|Y|-|X|=2(a-b)$: $a\ge b$ is $|X|\le|Y|$, and $a=b$ is the edge, with the weights $2$ and $1$, which are twice the weights $w$.

\emph{One to one.} In both rows $X\equiv\alpha\pmod{2p}$ (as $-(p+2j+2)\equiv p-2j-2=\alpha$), and $|Y|=2(m+1)+p'+2p'b$. So $|Y|\equiv\pm\beta\pmod{2p'}$ if and only if $m+1\equiv\pm(p'-\beta)/2=\pm\ell\pmod{p'}$, that is, if and only if $b_\beta(m)\ne0$. Conversely a point $(X,Y)$ of the cone with $X>0$ is the second row with $b=(X-\alpha)/(2p)$, a point with $X<0$ is the first row with $b=(-X-p-2j-2)/(2p)\ge0$ (because $X\le\alpha-2p$), and $a=(|Y|-|X|)/2+b\ge b$ is an integer.

\emph{Signs.} Write $m+1=p't+r'$ with $0<r'<p'$, so $\lfloor m/p'\rfloor=t$. If $r'=\ell$ then $|Y|=2p'(t+1+b)-\beta$, $Y=-|Y|$ and $\nu=-(t+b+1)$; if $r'=p'-\ell$ then $|Y|=2p'(t+1+b)+\beta$, $Y=|Y|$ and $\nu=t+b+1$. In the second row $n_0=b$ and $(-1)^{\nu+n_0}=(-1)^{t+1}$, the sign of $-b_\beta(m)$; in the first row $n_0=-b-1$ and $(-1)^{\nu+n_0}=(-1)^t$, the sign of $b_\beta(m)$.

So the right side of the lemma is $2\,Q^{j/2}$ times the sum \eqref{eq:Nm}.
\end{proof}

The terms with $n-j-2<0$ are included: for negative $m$ the definition of $b_\beta(m)$ is used as it stands. The quadratic form is $ab+(a+b)^2/(2p')$; $2p'$ times it is $a^2+2(p'+1)ab+b^2$, of discriminant $4pp'$.

\begin{theorem}\label{thm:rows}
Let $k\ge1$, $1\le r\le k+1$ and $1\le\ell\le k$. Then
\[
\sum_{\rho=1}^{k}C_{\ell,\rho}\;\mathfrak N_{r,\rho}=-\,Q^{(r-1)/2}\,\Nm_{(2k+3-2r,\;2k+1-2\ell)}(Q).
\]
\end{theorem}

\begin{proof}
Lemma \ref{lem:double} (iii), and Lemma \ref{lem:fold} with $j=r-1$, $\alpha=p'-2j=2k+3-2r$.
\end{proof}

\begin{corollary}\label{cor:three}
Theorem \ref{thm:C} holds for the series $B_{2k+1}=F_1$, $A_3$ and $A_1=F_3$: for every $k\ge2$ and $1\le\ell\le k$,
\[
\Rl(F_1(k,\ell))=-\Nm_{(2k+1,\beta)},\qquad\Rl(A_3(k,\ell))=+\Nm_{(3,\beta)},\qquad\Rl(F_3(k,\ell))=+\Nm_{(1,\beta)} .
\]
\end{corollary}

\begin{proof}
Proposition \ref{prop:matrix} and Theorem \ref{thm:rows} with $r=1,k,k+1$: the three rules are $-\Nm_{(2k+1,\beta)}$, $-Q^{(1-k)/2}\cdot(-Q^{(k-1)/2})\Nm_{(3,\beta)}$ and $-Q^{-k/2}\cdot(-Q^{k/2})\Nm_{(1,\beta)}$. For these three series the polynomials of Theorem \ref{thm:C} are empty: $e=(\beta-\alpha)/2<0$ for $\alpha=2k+1$, and $d=(\alpha-\beta)/2\le1$ for $\alpha\le3$.
\end{proof}

For $k=1$, $C_{1,1}=1$, $\mathfrak N_{1,1}=u_0$ and $\mathfrak N_{2,1}=Q^{-1/2}u_{-1}$, and Theorem \ref{thm:rows} is the first statement of Theorem \ref{thm:B}. So for the forms of \cite{BLR} themselves the chain is complete at this point: the rule is a multiple sum with the lattice values of $k=1$ in place of the divergent sums (Section \ref{sec:rule}); it collapses to the matrix $C$ times $k$ single sums (Section \ref{sec:collapse}, Proposition \ref{prop:matrix}); the lattice values are moments against $\Theta EL$ (Theorem \ref{thm:B}), which turns the single sums into double sums of signed powers of $Q$ (Lemmas \ref{lem:moments} to \ref{lem:double}); and folding along the diagonal gives the cone (Lemma \ref{lem:fold}).

\section{The weights}\label{sec:weights}

In this section we prove Theorem \ref{thm:C} for all components. By Proposition \ref{prop:matrix} this needs the sums $\mathfrak M_\rho[\psi_m]$ and $\mathfrak M'_\rho[\varphi_\alpha]$. The idea is that, on the lattice values, multiplication by a weight is multiplication by a character of $\mathfrak{sl}_2$ in the variable $z$, up to constants that come from the $1$ in the relation \eqref{eq:three}; the constants add up to the Laurent polynomials of the theorem.

\subsection{Notation}
Let $k\ge2$, and write $\mathfrak q=Q^{1/2}$ in this section. Let $\mathbb K=\Q[\mathfrak q,\mathfrak q^{-1}]$, let $\mathcal P=\mathbb K[x,x^{-1}]$, and let $\mathrm{Sym}$ be the $\mathbb K$-module of the Laurent polynomials in $z$ over $\mathbb K$ that are invariant under $z\to1/z$; the $H_\kappa$, $\kappa\ge0$, are a basis of it. Put $\zeta=z+z^{-1}$, so that
\begin{equation}\label{eq:zetaH}
\zeta\,H_\kappa=H_{\kappa+1}+(1-Q^\kappa)\,H_{\kappa-1}\qquad(\kappa\ge0,\ H_{-1}=0)
\end{equation}
(from $\sum_\kappa t^\kappa H_\kappa(z)/(Q)_\kappa=1/((tz)_\infty(t/z)_\infty)$, see \cite[proof of Lemma 4.3]{K1}). Let $U_c(z)=z^c+z^{c-2}+\dots+z^{-c}$ for $c\ge0$, $U_{-1}=0$ and $U_{-c-1}=-U_{c-1}$; then $U_c=\zeta U_{c-1}-U_{c-2}$ for all integers $c$, and $U_c(z)(z^{-1}-z)=z^{-c-1}-z^{c+1}$. For a Laurent polynomial $w$ in $x$ over $\Z[q,q^{-1}]$ let $\widetilde w$ be $w$ with $q$ replaced by $1/Q$, so that $w^\vee(x)=\widetilde w(1/x)$. Let $\Lambda_-$ be the $\mathbb K$-linear map from $\mathcal P$ to $\Q((\mathfrak q))$ with $\Lambda_-[x^e]=u_{-e}$. Then, by Definition \ref{def:rule},
\begin{equation}\label{eq:Lminus}
\Lambda\bigl[x^{-\kappa}w^\vee(x)\bigr]=\Lambda_-\bigl[x^{\kappa}\,\widetilde w(x)\bigr],\qquad
\Lambda'\bigl[x^{1-\kappa}w^\vee(x)\bigr]=\Lambda_-\bigl[(x/Q)^{\kappa}\,\widetilde w(x/Q)\bigr].
\end{equation}
For $F,G\in\mathcal P$ let
\begin{gather*}
(\eta F)(x)=F(Qx),\qquad \mathcal DG(x)=G(x)+Q^{-1}x(1-x/Q)\,G(x/Q),\\
\mathbf ZF(x)=\mathfrak q\Bigl(\frac xQ\,F(x)+\frac{F(x)-F(Qx)}{x}\Bigr).
\end{gather*}
Let $\tau:\mathrm{Sym}\to\mathcal P$ be the $\mathbb K$-linear map with $\tau(H_\kappa)=\mathfrak q^{-\kappa}x^\kappa$, and $M[f]=\Lambda_-[\tau f]$. So $M[H_\kappa]=\mathfrak q^{-\kappa}u_{-\kappa}$, and by Theorem \ref{thm:B}
\begin{equation}\label{eq:M}
M[f]=-\tfrac12\,\CT\bigl[\Theta(z)\,E(z)\,L(\mathfrak qz)\,f(z)\bigr]=-\tfrac12\sum_{n\ge1}\gamma_n\,\mathfrak q^{n}\sum_{i\in\Z}E_i\,\CT\bigl[\Theta\,z^{n+i}f\bigr]\qquad(f\in\mathrm{Sym}).
\end{equation}
Finally let, for $m\ge0$,
\[
\mathcal U_m=\mathfrak q^{1-m}\,U_{m-1}(z),\qquad \Gamma_m(z)=\sum_{i=1}^{m-1}\gamma_i\;\mathcal U_{m-i}(z)
\]
($\mathcal U_0=0$, $\Gamma_0=\Gamma_1=0$).

\begin{lemma}\label{lem:basic}
\begin{itemize}
\item[(i)] $\Lambda_-[\mathcal DG]=G(1)$ for every $G\in\mathcal P$.
\item[(ii)] $\tau(\zeta f)=\mathbf Z\,\tau(f)$ for $f\in\mathrm{Sym}$.
\item[(iii)] $\CT[\Theta H_\kappa H_\lambda]=2(Q)_\kappa\delta_{\kappa,\lambda}$, and $(\tau f)(Q)=\frac12\CT[\Theta\,E\,f]$ for $f\in\mathrm{Sym}$.
\item[(iv)] $\gamma_1=1$, $\gamma_2=2$ and $\gamma_{n+2}=Q^n\gamma_n+2$ for $n\ge0$ (with $\gamma_0=0$); equivalently $L(x)=x^2L(Qx)+x(1+x)/(1-x)$.
\end{itemize}
\end{lemma}

\begin{proof}
(i) $\mathcal Dx^e=x^e+Q^{-e-1}x^{e+1}-Q^{-e-2}x^{e+2}$, and $\Lambda_-$ of it is $u_{-e}+Q^{-e-1}u_{-e-1}-Q^{-e-2}u_{-e-2}=1$, which is \eqref{eq:three} at $j=-e$. (ii) $\mathbf Z(\mathfrak q^{-\kappa}x^\kappa)=\mathfrak q^{-\kappa-1}x^{\kappa+1}+\mathfrak q^{1-\kappa}(1-Q^\kappa)x^{\kappa-1}$; compare \eqref{eq:zetaH}. (iii) The first statement was shown in the proof of Lemma \ref{lem:moments} (ii). Since $E=\sum_\lambda\mathfrak q^\lambda H_\lambda/(Q)_\lambda$, it gives $\CT[\Theta EH_\kappa]=2\mathfrak q^\kappa=2(\tau H_\kappa)(Q)$. (iv) In $\gamma_{n+2}=\sum_{b=0}^{n+1}Q^{b(n+1-b)}$ the terms $b=0$ and $b=n+1$ are $1$, and the others are $Q^{n}\cdot Q^{(b-1)(n-b)}$.
\end{proof}

\subsection{The series \texorpdfstring{$B_\alpha$}{B}}

\begin{lemma}\label{lem:psit}
\begin{itemize}
\item[(i)] $\widetilde\psi_0=0$, $\widetilde\psi_1=1$, and for $m\ge1$
\[
\widetilde\psi_{m+1}(x)=(x^{-1}+x/Q)\,\widetilde\psi_m(x)+(1-x/Q)\,\widetilde\psi_m(x/Q)-Q^{-1}\,\widetilde\psi_{m-1}(x).
\]
\item[(ii)] $\widetilde\psi_m(1)=\gamma_m$ for every $m\ge0$.
\end{itemize}
\end{lemma}

\begin{proof}
(i) In the proof of Lemma \ref{lem:weights} we saw that $\psi_m=\sum_rd_{m,r}\,x^{-r}(qx)_r$ with $d_{m,r}=d_{m-1,r-1}+(q^{r+1}+q^{-r})d_{m-1,r}-q\,d_{m-2,r}$ for $m\ge2$. At $q=1/Q$, $x^{-r}(qx)_r$ becomes $e_r(x)=\prod_{i=1}^{r}(x^{-1}-Q^{-i})$, and with $\widetilde d_{m,r}$ for $d_{m,r}$ at $q=1/Q$, since $e_{r+1}=e_r\,(x^{-1}-Q^{-r-1})$,
\[
\widetilde\psi_{m+1}=\sum_r\widetilde d_{m,r}\,e_r\,(x^{-1}+Q^{r})-Q^{-1}\widetilde\psi_{m-1}.
\]
Now $e_r(x/Q)=Q^{r}e_r(x)\,(x^{-1}-Q^{-r-1})/(x^{-1}-Q^{-1})$ and $1-x/Q=x\,(x^{-1}-Q^{-1})$, so $(1-x/Q)\,e_r(x/Q)=Q^re_r(x)-(x/Q)\,e_r(x)$, that is $Q^re_r=(1-x/Q)\,e_r(x/Q)+(x/Q)\,e_r$. This gives (i).

(ii) Let $\Psi(x,y)=\sum_{m\ge1}\widetilde\psi_m(x)\,y^{m-1}$. By (i), $(1-y/x)(1-yx/Q)\,\Psi(x,y)=1+y\,(1-x/Q)\,\Psi(x/Q,y)$. At $x=Q^{-i}$ the factors are $(1-yQ^i)(1-yQ^{-i-1})$ and $1-Q^{-i-1}$, so, iterating from $x=1$ (the $n$-th term is divisible by $y^n$),
\[
T(y):=\Psi(1,y)=\sum_{n\ge0}T_n(y),\qquad T_n(y)=\frac{y^n\,(Q^{-1};Q^{-1})_n}{(y;Q)_{n+1}\,(y/Q;Q^{-1})_{n+1}}.
\]
Write $\bar q=1/Q$, $A_n(y)=1-\bar q^n-\bar q^ny$ and $t_n=y^n(\bar q;\bar q)_{n-1}A_n(y)/((y;Q)_n(y\bar q;\bar q)_n)$. For $n\ge1$,
\[
T_n(y)-Q\,y^2\,T_{n-1}(Qy)=t_n-t_{n+1}:
\]
with the common factor $y^n(\bar q;\bar q)_{n-1}/((y;Q)_{n+1}(y\bar q;\bar q)_{n+1})$ taken out, the left side is $(1-\bar q^n)-y\,\bar q^{-n}(1-y\bar q^n)(1-y\bar q^{n+1})$ and the right side is $A_n(y)(1-y\bar q^{-n})(1-y\bar q^{n+1})-y(1-\bar q^n)A_{n+1}(y)$; both are $1-\bar q^n-\bar q^{-n}y+(1+\bar q)y^2-\bar q^{n+1}y^3$. The $t_n$ tend to $0$ in the $y$-adic sense, so
\[
T(y)-Q\,y^2\,T(Qy)=T_0(y)+t_1=\frac{1+y(1-\bar q-\bar qy)}{(1-y)(1-y\bar q)}=\frac{1+y}{1-y}.
\]
By Lemma \ref{lem:basic} (iv) the series $\sum_{m\ge1}\gamma_my^{m-1}=L(y)/y$ satisfies the same equation, and the equation determines the coefficients one after the other.
\end{proof}

\begin{lemma}\label{lem:mult}
\begin{itemize}
\item[(i)] For all $\psi,F\in\mathcal P$: $\bigl[(x^{-1}+x/Q)\,\psi+(1-x/Q)\,\psi(x/Q)\bigr]F=\psi\cdot\mathfrak q^{-1}\mathbf ZF+\mathcal D\bigl(x^{-1}\psi\cdot\eta F\bigr)$.
\item[(ii)] For every $m\ge0$ and every $f\in\mathrm{Sym}$:
\[
\Lambda_-\bigl[\widetilde\psi_m\cdot\tau f\bigr]=M\bigl[\mathcal U_m\,f\bigr]+\tfrac12\,\CT\bigl[\Theta\,E\,\Gamma_m\,f\bigr].
\]
\end{itemize}
\end{lemma}

\begin{proof}
(i) $\mathcal D(x^{-1}\psi\cdot\eta F)=x^{-1}\psi\cdot\eta F+(1-x/Q)\,\psi(x/Q)\,F$, and $\psi\cdot\mathfrak q^{-1}\mathbf ZF=(x/Q)\psi F+x^{-1}\psi F-x^{-1}\psi\cdot\eta F$.

(ii) For $f\in\mathrm{Sym}$ put $W_m(f)=\widetilde\psi_m\cdot\tau f-\tau(\mathcal U_mf)\in\mathcal P$. From $U_m=\zeta U_{m-1}-U_{m-2}$, $\mathcal U_{m+1}=\mathfrak q^{-1}\zeta\,\mathcal U_m-Q^{-1}\mathcal U_{m-1}$. By Lemma \ref{lem:psit} (i), by (i) with $\psi=\widetilde\psi_m$, $F=\tau f$, and by Lemma \ref{lem:basic} (ii),
\[
\widetilde\psi_{m+1}\,\tau f=\widetilde\psi_m\,\tau(\mathfrak q^{-1}\zeta f)+\mathcal D\bigl(x^{-1}\widetilde\psi_m\cdot\eta\tau f\bigr)-Q^{-1}\widetilde\psi_{m-1}\,\tau f ,
\]
so $W_{m+1}(f)=W_m(\mathfrak q^{-1}\zeta f)-Q^{-1}W_{m-1}(f)+\mathcal D(x^{-1}\widetilde\psi_m\cdot\eta\tau f)$, and $W_0=W_1=0$. By induction $W_m(f)=\mathcal D(G_m(f))$ with $G_0=G_1=0$ and $G_{m+1}(f)=G_m(\mathfrak q^{-1}\zeta f)-Q^{-1}G_{m-1}(f)+x^{-1}\widetilde\psi_m\cdot\eta\tau f$. The value at $x=1$ of the last term is $\widetilde\psi_m(1)\,(\tau f)(Q)=\gamma_m\,(\tau f)(Q)$ (Lemma \ref{lem:psit} (ii)). Hence $c_m(f):=G_m(f)(1)$ satisfies
\[
c_{m+1}(f)=c_m(\mathfrak q^{-1}\zeta f)-Q^{-1}c_{m-1}(f)+\gamma_m\,(\tau f)(Q),\qquad c_0=c_1=0.
\]
The functions $d_m(f)=(\tau(\Gamma_mf))(Q)$ satisfy the same recurrence, because $\Gamma_0=\Gamma_1=0$ and
\[
\Gamma_{m+1}-\mathfrak q^{-1}\zeta\,\Gamma_m+Q^{-1}\Gamma_{m-1}=\gamma_m\,\mathcal U_1+\sum_{i=1}^{m-1}\gamma_i\bigl(\mathcal U_{m+1-i}-\mathfrak q^{-1}\zeta\,\mathcal U_{m-i}+Q^{-1}\mathcal U_{m-1-i}\bigr)=\gamma_m .
\]
So $c_m=d_m$, and by Lemma \ref{lem:basic} (i), (iii), $\Lambda_-[\widetilde\psi_m\tau f]=\Lambda_-[\tau(\mathcal U_mf)]+\Lambda_-[\mathcal DG_m(f)]=M[\mathcal U_mf]+c_m(f)$ with $c_m(f)=\frac12\CT[\Theta E\,\Gamma_mf]$.
\end{proof}

\begin{proposition}\label{prop:B}
Theorem \ref{thm:C} holds for the series $B_\alpha$: for $k\ge2$, $1\le\ell\le k$ and odd $1\le\alpha\le2k+1$, with $e=(\beta-\alpha)/2$,
\[
\Rl(B_\alpha(k,\ell))=-\Nm_{(\alpha,\beta)}(Q)+\sum_{i=0}^{e}Q^{i(e-i)} .
\]
\end{proposition}

\begin{proof}
Let $m=(p-\alpha)/2$, so $1\le m\le k+1$, $\alpha=2k+3-2m$ and $e=m-\ell-1$. By Proposition \ref{prop:matrix}, \eqref{eq:Lminus} and $\mathfrak q^{-\kappa}x^\kappa=\tau(H_\kappa)$,
\[
\Rl(B_\alpha)=\sum_\rho C_{\ell,\rho}\,\mathfrak M_\rho[\psi_m],\qquad\mathfrak M_\rho[\psi_m]=\sum_{\kappa\ge0}\frac{V_\kappa(1,\rho)}{(Q)_\kappa}\;\Lambda_-\bigl[\widetilde\psi_m\cdot\tau H_\kappa\bigr].
\]
By Lemma \ref{lem:mult} (ii), $\Lambda_-[\widetilde\psi_m\cdot\tau H_\kappa]=\mathfrak q^{1-m}M[U_{m-1}H_\kappa]+\frac12\CT[\Theta E\,\Gamma_mH_\kappa]$. By \eqref{eq:zetaH}, $U_{m-1}H_\kappa$ and $\Gamma_mH_\kappa$ are combinations of the $H_\lambda$ with $\lambda\ge\kappa-m+1$, with coefficients of bounded order, and $M[H_\lambda]=\mathfrak q^{-\lambda}u_{-\lambda}$, $\frac12\CT[\Theta EH_\lambda]=\mathfrak q^\lambda$ have order at least $\lambda/2$ in $Q$; so both parts are summable against $V_\kappa(1,\rho)/(Q)_\kappa$.

\emph{The first part.} By \eqref{eq:M} and $\CT[\Theta z^NU_{m-1}H_\kappa]=\sum_{t=0}^{m-1}\mu_{N+m-1-2t,\kappa}$, and as in the proof of Lemma \ref{lem:double} (i), Lemma \ref{lem:moments} (iii) gives
\begin{align*}
\sum_\kappa\frac{V_\kappa(1,\rho)}{(Q)_\kappa}M[U_{m-1}H_\kappa]&=-\tfrac12\sum_{n\ge1}\gamma_n\mathfrak q^n\,\CT\bigl[z^nE\,U_{m-1}G_{1,\rho}\bigr]\\
&=-\tfrac12\sum_{n\ge1}\gamma_n\mathfrak q^n\,\CT\bigl[z^nE\,G_{m,\rho}\bigr]=\mathfrak N_{m,\rho},
\end{align*}
because $U_{m-1}(z)(z^{-1}-z)=z^{-m}-z^m$. By Theorem \ref{thm:rows}, $\mathfrak q^{1-m}\sum_\rho C_{\ell,\rho}\mathfrak N_{m,\rho}=-\Nm_{(\alpha,\beta)}$.

\emph{The second part.} In the same way $\sum_\kappa V_\kappa(1,\rho)\cdot\frac12\CT[\Theta E\,\Gamma_mH_\kappa]/(Q)_\kappa=\frac12\CT[\Gamma_m\,E\,G_{1,\rho}]$, and by Lemma \ref{lem:theta2} with $r=1$, $\sum_\rho C_{\ell,\rho}E\,G_{1,\rho}=(1-z^{-2})B_\beta(z)$. For $c\ge0$, $U_c(z)(1-z^{-2})=z^c-z^{-c-2}$, so $\CT[U_c(z)(1-z^{-2})B_\beta(z)]=b_\beta(c)-b_\beta(-c-2)$, and
\[
\tfrac12\,\CT\bigl[\Gamma_m(1-z^{-2})B_\beta\bigr]=\tfrac12\sum_{i=1}^{m-1}\gamma_i\,\mathfrak q^{1+i-m}\bigl(b_\beta(m-i-1)-b_\beta(i-m-1)\bigr).
\]
Here $1\le m-i\le k$, and $b_\beta(n)\ne0$ only for $n+1\equiv\pm\ell\pmod{p'}$; among the integers $n+1$ of absolute value at most $k$ these are $n+1=\pm\ell$, with $b_\beta(\ell-1)=\mathfrak q^{\ell-1}$ and $b_\beta(-\ell-1)=-\mathfrak q^{\ell-1}$ (proof of Lemma \ref{lem:theta2}). So only $i=m-\ell$ contributes, if $m-\ell\ge1$, and the value is $\frac12\gamma_{m-\ell}\,\mathfrak q^{1-\ell}\cdot2\mathfrak q^{\ell-1}=\gamma_{m-\ell}=\sum_{i=0}^{e}Q^{i(e-i)}$.
\end{proof}

\subsection{The series \texorpdfstring{$A_\alpha$}{A}: the weights}
For $j\ge-1$ let $\varphi^*_j(x)=\widetilde\varphi_{2j+3}(x)/x$, and let $\varphi^*_{-2}=1$. So $\varphi^*_{-1}=1$ and $\varphi^*_0=x^{-1}$. Let $\tau':\mathrm{Sym}\to\mathcal P$ be the $\mathbb K$-linear map with $\tau'(H_\lambda)=(x/Q)^{\lambda+1}$, let $M'[f]=\Lambda_-[\tau'f]$, so that $M'[H_\lambda]=Q^{-\lambda-1}u_{-\lambda-1}$, and let $\Sigma(f)$ be the sum of the coefficients of $f\in\mathrm{Sym}$ in the basis $(H_\lambda)$. By \eqref{eq:Lminus}, for $\alpha=2j+3$,
\begin{equation}\label{eq:LA}
\Lambda'\bigl[x^{1-\kappa}\varphi_\alpha^\vee(x)\bigr]=\Lambda_-\bigl[\varphi^*_j(x/Q)\cdot\tau'H_\kappa\bigr].
\end{equation}

\begin{lemma}\label{lem:phit}
\begin{itemize}
\item[(i)] For $j\ge0$: $\varphi^*_j(x)=(x^{-1}+x)\,\varphi^*_{j-1}(x)+(1-x)\,\varphi^*_{j-1}(x/Q)-\varphi^*_{j-2}(x)$.
\item[(ii)] For every $j\ge-1$ and $f\in\mathrm{Sym}$:
\[
\Lambda_-\bigl[\varphi^*_j(x/Q)\cdot\tau'f\bigr]=M'\bigl[(U_{j+1}-U_j)\,f\bigr]+\sum_{i=-1}^{j-1}\varphi^*_i(1/Q)\;\Sigma\bigl(U_{j-1-i}\,f\bigr).
\]
\item[(iii)] $\varphi^*_n(1/Q)=Q^{n+1}\gamma_{n+1}-Q^n\gamma_n$ for $n\ge0$; so $\sum_{i=-1}^{n}\varphi^*_i(1/Q)=1+Q^{n+1}\gamma_{n+1}$ for $n\ge-1$.
\end{itemize}
\end{lemma}

\begin{proof}
(i) In the proof of Lemma \ref{lem:weights} we saw that $\Phi_j:=\varphi_{2j+3}-x=\sum_rc_{j,r}\nu_r$ with $\nu_r=x^{-r}(x)_{r+1}$ and $c_{j,r}=\delta_{r,0}+c_{j-1,r-1}+(q^{r+1}+q^{-r-1})c_{j-1,r}-c_{j-2,r}$; this holds for $j\ge0$ with $c_{-1,r}=c_{-2,r}=0$. Since $\nu_{r+1}=\nu_r\,(x^{-1}-q^{r+1})$ and $q^{-r-1}\nu_r(x)=q^{-1}(1-x)\,\nu_r(qx)+x\,\nu_r(x)$,
\[
\Phi_j=(1-x)+(x^{-1}+x)\,\Phi_{j-1}+q^{-1}(1-x)\,\Phi_{j-1}(qx)-\Phi_{j-2}\qquad(j\ge0,\ \Phi_{-1}=\Phi_{-2}=0).
\]
Put $q=1/Q$, divide by $x$ and add $1$: with $\widetilde\Phi_j(x)/x=\varphi^*_j(x)-1$ the terms without $\varphi^*$ are $-1$ on both sides, which gives (i).

(ii) Let $\mathbf Z'F=(x/Q)F+x^{-1}(QF-\eta F)$. As in Lemma \ref{lem:mult} (i), for all $\psi,F\in\mathcal P$,
\[
\bigl[(Q/x+x/Q)\,\psi+(1-x/Q)\,\psi(x/Q)\bigr]F=\psi\cdot\mathbf Z'F+\mathcal D\bigl(x^{-1}\psi\cdot\eta F\bigr),
\]
and $\mathbf Z'\tau'f=\tau'(\zeta f)$ by \eqref{eq:zetaH}, because $\mathbf Z'(x/Q)^{\lambda+1}=(x/Q)^{\lambda+2}+(1-Q^{\lambda})(x/Q)^{\lambda}$; and $(\tau'f)(Q)=\Sigma(f)$. Put $D_j=U_{j+1}-U_j$; then $D_{-2}=D_{-1}=1$ and $D_j=\zeta D_{j-1}-D_{j-2}$. Let $W_j(f)=\varphi^*_j(x/Q)\cdot\tau'f-\tau'(D_jf)$, so $W_{-2}=W_{-1}=0$. By (i) at $x/Q$ and the identity with $\psi=\varphi^*_{j-1}(x/Q)$, $F=\tau'f$,
\[
W_j(f)=W_{j-1}(\zeta f)-W_{j-2}(f)+\mathcal D\bigl(x^{-1}\varphi^*_{j-1}(x/Q)\cdot\eta\tau'f\bigr)\qquad(j\ge0).
\]
So $W_j(f)=\mathcal D(G_j(f))$, and $c_j(f):=G_j(f)(1)$ satisfies $c_j(f)=c_{j-1}(\zeta f)-c_{j-2}(f)+\varphi^*_{j-1}(1/Q)\,\Sigma(f)$ with $c_{-2}=c_{-1}=0$. The sum in (ii) satisfies the same recurrence, by $\zeta U_c-U_{c-1}=U_{c+1}$ and $U_1=\zeta$, $U_0=1$. With Lemma \ref{lem:basic} (i), $\Lambda_-[\varphi^*_j(x/Q)\tau'f]=M'[D_jf]+c_j(f)$.

(iii) Let $\mathfrak m(x,y)=\sum_{j\ge-1}\varphi^*_j(x)\,y^{j+1}$. By (i), $(1-y/x)(1-yx)\,\mathfrak m(x,y)=1-y+y(1-x)\,\mathfrak m(x/Q,y)$. Iterating from $x=1/Q$,
\[
\mathfrak m(1/Q,y)=(1-y)\sum_{n\ge0}S_n(y),\qquad S_n(y)=\frac{y^n\,(Q^{-1};Q^{-1})_n}{\prod_{i=1}^{n+1}(1-yQ^i)(1-yQ^{-i})}.
\]
Write $\bar q=1/Q$, $A_n(y)=1-\bar q^n-\bar q^{-1}y+\bar q^{n-1}y^2$ and $t_n=y^n(\bar q;\bar q)_{n-1}A_n(y)/\bigl(\prod_{i=1}^{n}(1-y\bar q^{-i})\prod_{i=0}^{n}(1-y\bar q^{i})\bigr)$. For $n\ge1$, $S_n(y)-Q^2y^2S_{n-1}(Qy)=t_n-t_{n+1}$: over the common denominator this is
\begin{multline*}
(1-\bar q^n)(1-y)-y\,\bar q^{-n-1}(1-y\bar q^{-1})(1-y\bar q^n)(1-y\bar q^{n+1})\\
=A_n(y)(1-y\bar q^{-n-1})(1-y\bar q^{n+1})-y(1-\bar q^n)A_{n+1}(y),
\end{multline*}
both sides being $(1-\bar q^n)-(1-\bar q^n+\bar q^{-n-1})y+(1+\bar q^{-1}+\bar q^{-n-2})y^2-(\bar q^{-2}+\bar q^{-1}+\bar q^n)y^3+\bar q^{n-1}y^4$. So $S=\sum_nS_n$ satisfies
\[
S(y)-Q^2y^2S(Qy)=S_0(y)+t_1=\frac{1-Qy^2}{(1-y)(1-Qy)} .
\]
By Lemma \ref{lem:basic} (iv), $1/(1-y)+L(Qy)$ satisfies the same equation, and the equation determines the coefficients. So $\mathfrak m(1/Q,y)=1+(1-y)L(Qy)$, which is (iii).
\end{proof}

\subsection{Raising the index}
Let $\mathbf T$ be the $\mathbb K$-linear map on $\mathrm{Sym}$ with $\mathbf TH_\lambda=\mathfrak q^{-\lambda-1}H_{\lambda+1}$. Then $M'[f]=M[\mathbf Tf]$.

\begin{lemma}\label{lem:raise}
\begin{itemize}
\item[(i)] For $\kappa\ge0$: $H_\kappa(z/\mathfrak q)-H_\kappa(\mathfrak qz)=(z-z^{-1})\,\mathfrak q^{-\kappa}(1-Q^\kappa)\,H_{\kappa-1}(z)$.
\item[(ii)] For $f\in\mathrm{Sym}$ and every integer $N$: $\CT[\Theta\,z^N\,\mathbf Tf]=\frac12(\mathfrak q^{-N}-\mathfrak q^{N})\,\CT[\Theta\,U_{N-1}\,f]$.
\item[(iii)] $\Sigma(f)=\frac12\CT[\Theta\,E\,\mathbf Tf]$ for $f\in\mathrm{Sym}$.
\end{itemize}
\end{lemma}

\begin{proof}
(i) Let $K_t(z)=\sum_\kappa t^\kappa H_\kappa(z)/(Q)_\kappa=1/((tz)_\infty(t/z)_\infty)$. Since $(a)_\infty=(1-a)(aQ)_\infty$, $K_t(z/\mathfrak q)=(1-t/(\mathfrak qz))\,K_{t/\mathfrak q}(z)$ and $K_t(\mathfrak qz)=(1-tz/\mathfrak q)\,K_{t/\mathfrak q}(z)$. So $K_t(z/\mathfrak q)-K_t(\mathfrak qz)=(t/\mathfrak q)(z-z^{-1})K_{t/\mathfrak q}(z)$; the coefficient of $t^\kappa$ is (i).

(ii) Let $N\ge0$. By Lemma \ref{lem:moments} (ii), $z^N+z^{-N}=\sum_\kappa\mu_{N,\kappa}H_\kappa/(Q)_\kappa$. Apply $g\mapsto g(z/\mathfrak q)-g(\mathfrak qz)$: the left side becomes $(\mathfrak q^{-N}-\mathfrak q^N)(z^N-z^{-N})=(\mathfrak q^{-N}-\mathfrak q^N)(z-z^{-1})U_{N-1}$, the right side $(z-z^{-1})\sum_\lambda\mathfrak q^{-\lambda-1}\mu_{N,\lambda+1}H_\lambda/(Q)_\lambda$ by (i). Divide by $z-z^{-1}$ and pair with $\Theta H_\lambda$ (Lemma \ref{lem:basic} (iii)): $(\mathfrak q^{-N}-\mathfrak q^N)\CT[\Theta U_{N-1}H_\lambda]=2\mathfrak q^{-\lambda-1}\mu_{N,\lambda+1}=2\,\CT[\Theta z^N\,\mathbf TH_\lambda]$. Both sides are even in $N$.

(iii) By Lemma \ref{lem:basic} (iii), $\frac12\CT[\Theta E\,\mathbf TH_\lambda]=\mathfrak q^{-\lambda-1}\mathfrak q^{\lambda+1}=1$.
\end{proof}

\subsection{The row sums with the raised index}
For $1\le\rho\le k$ write $\rho'=k+1-\rho$. For $c\ge0$ and integers $n$ let
\begin{gather*}
R_c(\rho')=\sum_{\kappa\ge0}\frac{V_\kappa(1,\rho')}{(Q)_\kappa}\,M'[U_cH_\kappa],\qquad S_c(\rho')=\sum_{\kappa\ge0}\frac{V_\kappa(1,\rho')}{(Q)_\kappa}\,\Sigma(U_cH_\kappa),\\
w_c(n)=\mathfrak q^{-k-1}\sum_{i=0}^{c}\Bigl(\mathfrak q^{c-2i}\,b_\beta(n+k-c+2i)-\mathfrak q^{2i-c}\,b_\beta(n-k-2-c+2i)\Bigr),
\end{gather*}
and $R_{-1}=0$, $w_{-1}=0$. The sum $S_c(\rho')$ converges by Lemma \ref{lem:V} (iv), since $\Sigma(U_cH_\kappa)$ is a polynomial in $Q$ with at most $c+1$ terms $H_\lambda$; for $R_c(\rho')$ see the proof below. In this subsection we compute in the ring $\Q[z,z^{-1}]((\mathfrak q))$; the substitutions $z\to\mathfrak q^{\pm1}z$ are applied to Laurent polynomials and to series whose coefficient of $z^d$ has an order that grows quadratically with $|d|$.

\begin{lemma}\label{lem:raised}
\begin{itemize}
\item[(i)] $b_\beta(-m-2)=-b_\beta(m)$ and $b_\beta(m+p')=-Q^{m+p'/2+1}\,b_\beta(m)$ for all integers $m$.
\item[(ii)] $\mathfrak q^{-\rho}\bigl(\vartheta_{\rho'}(z)-\vartheta_{-\rho'}(z)\bigr)=-z^{-k-1}\bigl(\vartheta_\rho-\vartheta_{-\rho}\bigr)(z/\mathfrak q)$.
\item[(iii)] For every $c\ge0$:
\[
\sum_{\rho=1}^{k}C_{\ell,\rho}\,\mathfrak q^{-\rho}\,R_c(\rho')=-\tfrac12\sum_{n\ge1}\gamma_n\,\mathfrak q^n\,w_c(n),\qquad\sum_{\rho=1}^{k}C_{\ell,\rho}\,\mathfrak q^{-\rho}\,S_c(\rho')=\tfrac12\,w_c(0).
\]
\end{itemize}
\end{lemma}

\begin{proof}
(i) With $\bar m=m+1$, $b_\beta(m)=\varepsilon(-1)^tQ^{(\bar m^2-\ell^2)/(2p')+(\ell-1)/2}$ for $\bar m=p't+\varepsilon\ell$, and $0$ otherwise (proof of Lemma \ref{lem:theta2}). $\bar m\to-\bar m$ changes $\varepsilon$; $\bar m\to \bar m+p'$ changes $t$ by $1$ and the exponent by $\bar m+p'/2$.

(ii) The coefficient of $z^{K-\rho-2Ki}$ in $\vartheta_{K-\rho}$ is $Q^{Ki^2-(K-\rho)i}$, and in $\mathfrak q^\rho z^{-K}\vartheta_{-\rho}(z/\mathfrak q)$ the term $j=i-1$ has the same power of $z$ and the coefficient $\mathfrak q^\rho\,Q^{Kj^2+\rho j}\,\mathfrak q^{\rho+2Kj}=Q^{Kj^2+Kj+\rho j+\rho}$, which is the same. In the same way $\vartheta_{-(K-\rho)}(z)=\mathfrak q^\rho z^{-K}\vartheta_\rho(z/\mathfrak q)$ (term by term in $j$: $Q^{Kj^2-\rho j}\,\mathfrak q^{-\rho+2Kj}\,\mathfrak q^\rho=Q^{Kj^2+(K-\rho)j}$).

(iii) \emph{Step 1.} Let $a_{c,\rho'}(N)=\CT[U_{N-1}\,G_{c+1,\rho'}]$. We claim
\[
R_c(\rho')=-\tfrac14\sum_{n\ge1}\gamma_n\mathfrak q^n\sum_{i\in\Z}E_i\,(\mathfrak q^{-(n+i)}-\mathfrak q^{n+i})\,a_{c,\rho'}(n+i),\qquad
S_c(\rho')=\tfrac14\sum_{i\in\Z}E_i\,(\mathfrak q^{-i}-\mathfrak q^{i})\,a_{c,\rho'}(i).
\]
By \eqref{eq:M}, $M'[g]=M[\mathbf Tg]=-\frac12\sum_{n\ge1}\gamma_n\mathfrak q^n\sum_iE_i\,\CT[\Theta z^{n+i}\,\mathbf Tg]$. For $g=H_\lambda$ the constant term is $\mathfrak q^{-\lambda-1}\mu_{n+i,\lambda+1}$, which vanishes for $|n+i|\le\lambda$ and has order at least $-(\lambda+1)/2$ in $Q$; and $U_cH_\kappa$ is a combination of the $H_\lambda$ with $\kappa-c\le\lambda\le\kappa+c$, with coefficients in $\Z[Q]$. So the member $(\kappa,n,i)$ of the family $V_\kappa(1,\rho')\,\gamma_n\mathfrak q^nE_i\,\CT[\Theta z^{n+i}\mathbf T(U_cH_\kappa)]/(Q)_\kappa$ vanishes unless $\kappa<|n+i|+c$, and by Lemma \ref{lem:V} (iv) its order is at least $\frac14(\kappa-k)+\frac12(n+|i|)-\frac12(\kappa+c+1)\ge\frac14(n+|i|)-c'$ with a constant $c'$: the family is summable, and its sum is $-2R_c(\rho')$. Summing over $\kappa$ first, by Lemma \ref{lem:raise} (ii) and Lemma \ref{lem:moments} (iii) (applied to each monomial of $U_{N-1}U_c$),
\[
\sum_\kappa\frac{V_\kappa(1,\rho')}{(Q)_\kappa}\,\CT\bigl[\Theta z^N\,\mathbf T(U_cH_\kappa)\bigr]=\tfrac12(\mathfrak q^{-N}-\mathfrak q^N)\,\CT\bigl[U_{N-1}U_c\,G_{1,\rho'}\bigr]=\tfrac12(\mathfrak q^{-N}-\mathfrak q^N)\,a_{c,\rho'}(N),
\]
since $U_cG_{1,\rho'}=G_{c+1,\rho'}$. For $S_c$ use Lemma \ref{lem:raise} (iii), $\Sigma(U_cH_\kappa)=\frac12\sum_iE_i\CT[\Theta z^i\,\mathbf T(U_cH_\kappa)]$, and the same computation.

\emph{Step 2.} Put $\Delta_{\rho'}=\vartheta_{\rho'}-\vartheta_{-\rho'}$; it changes sign under $z\to1/z$. Since $U_{N-1}(z)(z^{-c-1}-z^{c+1})=-(z^N-z^{-N})U_c(z)$, $a_{c,\rho'}(N)=2\,[z^N]\,(U_c\Delta_{\rho'})$. By (ii) and Lemma \ref{lem:theta2}, with $J(x)/\Qi=(\mathfrak qx)_\infty(\mathfrak q/x)_\infty$ at $x=z/\mathfrak q$,
\[
\mathfrak H_c(z):=\sum_\rho C_{\ell,\rho}\,\mathfrak q^{-\rho}\,U_c(z)\,\Delta_{\rho'}(z)=\mathfrak q\,z^{-k-2}\,U_c(z)\,(z)_\infty(Q/z)_\infty\,B_\beta(z/\mathfrak q).
\]
So $\frac12\sum_\rho C_{\ell,\rho}\mathfrak q^{-\rho}\sum_iE_i(\mathfrak q^{-(n+i)}-\mathfrak q^{n+i})\,a_{c,\rho'}(n+i)=\sum_iE_i(\mathfrak q^{-(n+i)}-\mathfrak q^{n+i})\,[z^{n+i}]\mathfrak H_c$, which is the coefficient of $z^n$ in $E(z)\bigl(\mathfrak H_c(z/\mathfrak q)-\mathfrak H_c(\mathfrak qz)\bigr)$, because $E_{-i}=E_i$.

\emph{Step 3.} $E(z)\,(\mathfrak qz)_\infty(\mathfrak q/z)_\infty=1$ gives $E(z)\,\mathfrak H_c(\mathfrak qz)=\mathfrak q^{-k-1}z^{-k-2}\,U_c(\mathfrak qz)\,B_\beta(z)$. Next $(z/\mathfrak q)_\infty(Q\mathfrak q/z)_\infty\,(1-\mathfrak q/z)=(1-z/\mathfrak q)\,(\mathfrak qz)_\infty(\mathfrak q/z)_\infty$, so $E(z)\,(z/\mathfrak q)_\infty(Q\mathfrak q/z)_\infty=(1-z/\mathfrak q)/(1-\mathfrak q/z)=-z/\mathfrak q$ and
\[
E(z)\,\mathfrak H_c(z/\mathfrak q)=-\mathfrak q^{k+2}\,z^{-k-1}\,U_c(z/\mathfrak q)\,B_\beta(z/Q)=\mathfrak q^{-k-1}\,z^{k}\,U_c(z/\mathfrak q)\,B_\beta(z),
\]
because $B_\beta(z/Q)=-Q^{-p'/2-1}z^{p'}B_\beta(z)$ by the second formula of (i). The coefficient of $z^n$ in $z^eB_\beta(z)$ is $b_\beta(e-n)$, so the coefficient of $z^n$ in $E(z)(\mathfrak H_c(z/\mathfrak q)-\mathfrak H_c(\mathfrak qz))$ is
\[
\mathfrak q^{-k-1}\sum_{i=0}^{c}\Bigl(\mathfrak q^{2i-c}\,b_\beta(k+c-2i-n)-\mathfrak q^{c-2i}\,b_\beta(-k-2+c-2i-n)\Bigr),
\]
and with $b_\beta(-m-2)=-b_\beta(m)$ this is $w_c(n)$. With Step 1 this gives both formulas of (iii).
\end{proof}

\subsection{The double sums for \texorpdfstring{$a$}{a} and for \texorpdfstring{$p'-a$}{p'-a}}
For integers $m$ and $a$ let
\[
\bar b(m)=\mathfrak q^{-m}\,b_\beta(m),\qquad\mathcal A(a)=\sum_{n\ge1}\gamma_n\,\mathfrak q^{n-a}\,b_\beta(n+a),\qquad\mathcal W(a)=\mathcal A(a)-Q^{-a-1}\mathcal A(-a-2).
\]

\begin{lemma}\label{lem:pairs2}
\begin{itemize}
\item[(i)] $\bar b(p'-2-m)=\bar b(m)$ for all $m$, and for $0\le m\le p'-2$: $\bar b(m)=1$ if $m=\ell-1$ or $m=p'-\ell-1$, and $\bar b(m)=0$ otherwise.
\item[(ii)] $\mathcal W(a)=2\,\Nm_{(p'-2a,\beta)}$ for $0\le a\le k$.
\item[(iii)] For $1\le a\le k$: $\mathcal W(p'-a)=\mathcal W(a)+2\bigl([\ell\ge a+1]+[\ell\ge a]\bigr)$.
\item[(iv)] For $c\ge0$: $\sum_{n\ge1}\gamma_n\mathfrak q^n\,w_c(n)=\mathfrak q^{-1}\sum_{i=0}^{c}\mathcal W(k-c+2i)$. For $0\le c\le k-1$: $w_c(0)=2\,\mathfrak q^{-1}\,[c\ge k-\ell]$.
\end{itemize}
\end{lemma}

\begin{proof}
(i) By Lemma \ref{lem:raised} (i), $b_\beta(p'-2-m)=-Q^{-m-1+p'/2}\,b_\beta(-m-2)=Q^{-m-1+p'/2}\,b_\beta(m)$, and $\mathfrak q^{-(p'-2-m)}Q^{-m-1+p'/2}=\mathfrak q^{-m}$. For $0\le m\le p'-2$, $\bar m=m+1$ is $\ell$ or $p'-\ell$ if $b_\beta(m)\ne0$: with $t=0$, $\varepsilon=1$ and exponent $(\ell-1)/2=m/2$, or with $t=1$, $\varepsilon=-1$ and exponent $(p'-2\ell)/2+(\ell-1)/2=m/2$.

(ii) By Lemma \ref{lem:raised} (i), $\mathcal W(a)=\mathfrak q^{-a}\sum_n\gamma_n\mathfrak q^n\bigl(b_\beta(n+a)-b_\beta(n-a-2)\bigr)$, which is $2\Nm_{(p'-2a,\beta)}$ by Lemma \ref{lem:fold} with $j=a$.

(iii) From the formula in (ii) and $b_\beta(n-a-2)=-b_\beta(a-n)$: $\mathcal W(a)=\sum_{n\ge1}\gamma_n\bigl(Q^n\,\bar b(a+n)+\bar b(a-n)\bigr)$ for every integer $a$. For $p'-a$, by the symmetry (i), $\bar b(p'-a+n)=\bar b(a-n-2)$ and $\bar b(p'-a-n)=\bar b(a+n-2)$, so $\mathcal W(p'-a)=\sum_{n\ge1}\gamma_n\bigl(\bar b(a+n-2)+Q^n\,\bar b(a-n-2)\bigr)$. With Lemma \ref{lem:basic} (iv),
\begin{align*}
\sum_{n\ge1}\gamma_n\,\bar b(a+n-2)-\sum_{n\ge1}\gamma_nQ^n\,\bar b(a+n)&=\bar b(a-1)+2\sum_{m\ge a}\bar b(m),\\
\sum_{n\ge1}\gamma_nQ^n\,\bar b(a-n-2)-\sum_{n\ge1}\gamma_n\,\bar b(a-n)&=-\bar b(a-1)-2\sum_{m\le a-2}\bar b(m)
\end{align*}
(in the first line shift $n$ by $2$ and use $\gamma_{n+2}=Q^n\gamma_n+2$; in the second, $\sum_{n\ge3}\gamma_{n-2}Q^{n-2}\bar b(a-n)=\sum_{n\ge3}(\gamma_n-2)\bar b(a-n)$). By the symmetry, $\sum_{m\le a-2}\bar b(m)=\sum_{m\ge p'-a}\bar b(m)$. So $\mathcal W(p'-a)-\mathcal W(a)=2\sum_{m=a}^{p'-a-1}\bar b(m)$, and by (i) the two values $1$ lie in this range exactly if $\ell-1\ge a$, respectively if $p'-\ell-1\le p'-a-1$.

(iv) $\sum_n\gamma_n\mathfrak q^n\cdot\mathfrak q^{-k-1}\mathfrak q^{c-2i}\,b_\beta(n+a_i)=\mathfrak q^{-1}\mathcal A(a_i)$ for $a_i=k-c+2i$, and $\sum_n\gamma_n\mathfrak q^n\cdot\mathfrak q^{-k-1}\mathfrak q^{2i-c}\,b_\beta(n-a_{c-i}-2)=\mathfrak q^{-1}Q^{-a_{c-i}-1}\mathcal A(-a_{c-i}-2)$. For $n=0$, with $b_\beta(-k-2-c+2i)=-b_\beta(k+c-2i)$: $w_c(0)=2\mathfrak q^{-k-1}\sum_i\mathfrak q^{c-2i}b_\beta(k-c+2i)=2\mathfrak q^{-1}\sum_{i=0}^{c}\bar b(k-c+2i)$. For $c\le k-1$ the points $k-c+2i$ lie in $[1,p'-2]$; $\ell-1$ is one of them exactly if $c-(k-\ell)$ is odd and at least $1$, and $p'-\ell-1=2k-\ell$ exactly if $c-(k-\ell)$ is even and at least $0$.
\end{proof}

\subsection{Proof of Theorem \ref{thm:C}}
For the series $B_\alpha$ and $k\ge2$ the theorem is Proposition \ref{prop:B}. Let $k\ge2$ and $\alpha=2j+3$ with $-1\le j\le k-1$; then $d=(\alpha-\beta)/2=\ell-k+j+1$. By Proposition \ref{prop:matrix}, \eqref{eq:LA} and Lemma \ref{lem:phit} (ii) with $f=H_\kappa$,
\[
\Rl(A_\alpha)=-\mathfrak q\sum_\rho C_{\ell,\rho}\,\mathfrak q^{-\rho}\Bigl(R_{j+1}(\rho')-R_j(\rho')+\sum_{i=-1}^{j-1}\varphi^*_i(1/Q)\,S_{j-1-i}(\rho')\Bigr),
\]
and by Lemma \ref{lem:raised} (iii)
\[
\Rl(A_\alpha)=\frac{\mathfrak q}2\sum_{n\ge1}\gamma_n\mathfrak q^n\bigl(w_{j+1}(n)-w_j(n)\bigr)-\frac{\mathfrak q}2\sum_{i=-1}^{j-1}\varphi^*_i(1/Q)\,w_{j-1-i}(0).
\]

\emph{The first part.} By Lemma \ref{lem:pairs2} (iv), $\sum_n\gamma_n\mathfrak q^n(w_{j+1}(n)-w_j(n))=\mathfrak q^{-1}\sum_{a=k-j-1}^{k+j+1}(-1)^{a-k+j+1}\,\mathcal W(a)$. The term $a=k-j-1$ is $2\Nm_{(\alpha,\beta)}$ by Lemma \ref{lem:pairs2} (ii), as $p'-2(k-j-1)=2j+3$. The others come in the pairs $a=k-t$ and $p'-a=k+1+t$, $0\le t\le j$, with opposite signs, and by Lemma \ref{lem:pairs2} (iii), with $\theta_t=[\ell\ge k-t]$ and $\theta_{-1}=0$,
\[
\sum_{t=0}^{j}(-1)^{j+t}\bigl(\mathcal W(k+1+t)-\mathcal W(k-t)\bigr)=2\sum_{t=0}^{j}(-1)^{j+t}(\theta_{t-1}+\theta_t)=2\,\theta_j .
\]
So the first part is $\Nm_{(\alpha,\beta)}+\theta_j$, and $\theta_j=[d\ge1]$.

\emph{The second part.} By Lemma \ref{lem:pairs2} (iv), $w_{j-1-i}(0)=2\mathfrak q^{-1}[\,j-1-i\ge k-\ell\,]=2\mathfrak q^{-1}[\,i\le d-2\,]$, so the second part is $-\sum_{i=-1}^{d-2}\varphi^*_i(1/Q)$, which is $0$ for $d\le0$ and $-(1+Q^{d-1}\gamma_{d-1})$ for $d\ge1$ by Lemma \ref{lem:phit} (iii).

\emph{Together.} $\Rl(A_\alpha)=\Nm_{(\alpha,\beta)}-[d\ge1]\,Q^{d-1}\gamma_{d-1}$, and $Q^{d-1}\gamma_{d-1}=\sum_{b=0}^{d-2}Q^{(b+1)(d-1-b)}=\sum_{i=1}^{d-1}Q^{i(d-i)}$. This is the theorem for $A_\alpha$ and $k\ge2$.

\emph{The case $k=1$.} Here $\ell=1$, $\beta=1$, there is one (empty) tuple with $R(x)=\psi_m^\vee(x)$, respectively $-x\,\varphi_\alpha^\vee(x)$ (Lemma \ref{lem:R}), and the four series are $B_3=F_1$, $B_1$, $A_3$ and $A_1=F_3$. By Theorem \ref{thm:B}, $\Rl(B_3)=u_0=-\Nm_{(3,1)}$ and $\Rl(A_1)=-\Lambda'[1]=-Q^{-1}u_{-1}=\Nm_{(1,1)}$. Since $\varphi_3=1$, $\Rl(A_3)=-\Lambda'[x]=-u_0=\Nm_{(3,1)}$, and $d=1$. Since $\psi_2=1+x^{-1}$, $\Rl(B_1)=\Lambda[1+x]=u_0+u_1=1+Q^{-1}u_{-1}=1-\Nm_{(1,1)}$ by \eqref{eq:three} at $j=1$, and $e=0$. \qed

\section{The second family: the lattice values}\label{sec:second}

In this section and the next $p=2k+2$, $p'=2k+1$, as in Section \ref{sec:setting}. The rule of the second family uses the series $V_j$ of \eqref{eq:V}. The paper \cite{K1} treats the first family only, so the facts about the $V_j$ that correspond to \cite[Sections 3 to 7]{K1} are proved here: in this section the $V_j$ are written as regularised double sums, which gives their size; in Section \ref{sec:second2} they are written as constant terms, which gives Theorem \ref{thm:D}.

\subsection{Windows}
As in \cite{K1} let $\Omega(r)=Q^r\gamma_r$ and $\Omega(-r)=-\gamma_r$ for $r\ge0$; so $\Omega(r)=\sum_{a=1}^{r}Q^{a(r+1-a)}$ for $r\ge1$, $\Omega(0)=0$, $\Omega(-1)=-1$, and $\Omega(M)$ has order $M$ for $M\ge1$. By Lemma \ref{lem:basic} (iv),
\begin{equation}\label{eq:Omega}
\Omega(M)=Q^{M}\bigl(\Omega(M-2)+2\bigr)\quad(M\in\Z),\qquad \Omega(-r)=-2-\Omega(r-2)\quad(r\ge1)
\end{equation}
(the first is \cite[Lemma 3.1 (i)]{K1}; the second is $\gamma_r=2+Q^{r-2}\gamma_{r-2}$ for $r\ge2$, and $\gamma_1=1$). Let $\mathfrak D(Q)=\sum_{n\ge1}Q^n/(1-Q^n)$, and for $j\in\Z$ let
\begin{equation}\label{eq:calA}
\mathcal A_j=\sum_{N\ge0}(Q^{2N+2};Q^2)_\infty\;\Omega(2N+j)\ \in\Z[[Q]].
\end{equation}
Formally, $\sum_{n}Q^{jn}Q^{-n(n+1)}(Q^2;Q^2)_n$ becomes, after Euler's expansion of $(Q^2;Q^2)_n=(Q^2;Q^2)_\infty/(Q^{2n+2};Q^2)_\infty$, a double sum over $N$ and $n$ in which the exponent of $Q$ is positive exactly for $0\le n\le2N+j-1$; $\frac12Q^{-j}\mathcal A_j$ keeps this window and halves it. Only the definition \eqref{eq:calA} is used below.

\begin{lemma}\label{lem:tail}
\begin{itemize}
\item[(i)] For every integer $i\ge0$: $\displaystyle\sum_{N>i}Q^{(i+1)N}\,(Q^{N+1})_\infty=Q^{i(i+1)}\sum_{n\ge i}Q^{n+1}\,(Q)_n\,\qbin ni$.
\item[(ii)] Let $c_1,c_2,\dots$ be Laurent monomials in $Q$ such that the orders of $c_mQ^{mN}$, $1\le m\le N$, tend to infinity with $N$, uniformly in $m$. Then
\[
\sum_{N\ge1}(Q^{N+1})_\infty\sum_{m=1}^{N}c_m\,Q^{mN}=\sum_{n\ge0}Q^{n+1}\,(Q)_n\sum_{i=0}^{n}c_{i+1}\,Q^{i(i+1)}\,\qbin ni .
\]
\end{itemize}
\end{lemma}

\begin{proof}
(i) Both sides equal $Q^{(i+1)^2}\sum_{l\ge0}(-1)^lQ^{l(l+1)/2+(i+1)l}/((Q)_l(1-Q^{i+l+1}))$. For the left side use Euler's expansion $(Q^{N+1})_\infty=\sum_l(-1)^lQ^{l(l+1)/2+Nl}/(Q)_l$ and $\sum_{N>i}Q^{N(i+1+l)}=Q^{(i+1)(i+1+l)}/(1-Q^{i+1+l})$. For the right side put $n=i+t$; then $(Q)_n=(Q)_i(Q^{i+1})_t$ and $(Q^{i+1})_t=\sum_l(-1)^lQ^{l(l-1)/2+(i+1)l}\qbin tl$. Since $\qbin{i+t}{t}\qbin tl=\qbin{i+l}{l}\qbin{i+t}{t-l}$ and $\sum_{t'\ge0}Q^{t'}\qbin{i+l+t'}{t'}=1/(Q)_{i+l+1}$,
\[
\sum_{t\ge0}Q^t\,\qbin{i+t}{t}\,(Q^{i+1})_t=\sum_l\frac{(-1)^lQ^{l(l+1)/2+(i+1)l}\qbin{i+l}{l}}{(Q)_{i+l+1}}=\frac1{(Q)_i}\sum_l\frac{(-1)^lQ^{l(l+1)/2+(i+1)l}}{(Q)_l\,(1-Q^{i+l+1})} ;
\]
multiply by $Q^{i(i+1)}Q^{i+1}(Q)_i$. (ii) Exchange the sums on the left ($m=i+1$, $N>i$), apply (i), and exchange again.
\end{proof}

\begin{lemma}\label{lem:calA}
\begin{itemize}
\item[(i)] $\mathcal A_{j-2}=(1+Q^{-j})\,\mathcal A_j-2$ for every integer $j$.
\item[(ii)] $\mathcal A_0=-\sigma^*(Q^2)$ and $\mathcal A_{-1}=-\sigma(-Q)$.
\item[(iii)] $\mathcal A_{-\kappa}=-\kappa+2\,\mathfrak D(Q^2)+O(Q^{\kappa})$ for every $\kappa\ge1$.
\end{itemize}
\end{lemma}

\begin{proof}
(i) By \eqref{eq:Omega}, $\mathcal A_j=Q^j\sum_{N\ge0}Q^{2N}(Q^{2N+2};Q^2)_\infty X_N$ with $X_N=\Omega(2N+j-2)+2$. Now $Q^{2N}(Q^{2N+2};Q^2)_\infty=(Q^{2N+2};Q^2)_\infty-(Q^{2N};Q^2)_\infty$, and $(Q^0;Q^2)_\infty=0$. Summation by parts, as in the proof of \cite[Lemma 3.1 (ii)]{K1}: for $K\to\infty$, $X_K\to2$, and $X_N-X_{N+1}=\Omega(2N+j-2)-\Omega(2N+j)$, so $\mathcal A_j=Q^j(2+\mathcal A_{j-2}-\mathcal A_j)$.

(ii) We use $\sigma^*(Q)=-2\sum_{n\ge0}Q^{n+1}(Q^2;Q^2)_n$ \cite[(2)]{Co}. For $N\ge1$ the exponent $a(2N+1-a)$ of $\Omega(2N)$ is invariant under $a\to2N+1-a$, so $\Omega(2N)=2\sum_{m=1}^{N}Q^{m(2N+1-m)}$. Lemma \ref{lem:tail} (ii) in the base $Q^2$ with $c_m=Q^{-m(m-1)}$ (so that $c_mQ^{2mN}=Q^{m(2N+1-m)}$ and $c_{i+1}Q^{2i(i+1)}=Q^{i(i+1)}$), and $\sum_iQ^{i(i+1)}\qbin ni_{Q^2}=(-Q^2;Q^2)_n$, give
\[
\mathcal A_0=2\sum_{n\ge0}Q^{2n+2}\,(Q^2;Q^2)_n\,(-Q^2;Q^2)_n=2\sum_{n\ge0}Q^{2n+2}\,(Q^4;Q^4)_n=-\sigma^*(Q^2).
\]
For $N\ge1$ the exponent $a(2N-a)$ of $\Omega(2N-1)$ is invariant under $a\to2N-a$, so $\Omega(2N-1)=2\sum_{a=1}^{N}Q^{a(2N-a)}-Q^{N^2}$; and $\Omega(-1)=-1$. Lemma \ref{lem:tail} (ii) in the base $Q^2$ with $c_a=Q^{-a^2}$ (so that $c_{i+1}Q^{2i(i+1)}=Q^{i^2-1}$), and $\sum_iQ^{i^2}\qbin ni_{Q^2}=(-Q;Q^2)_n$, give
\[
\mathcal A_{-1}=-\sum_{N\ge0}Q^{N^2}(Q^{2N+2};Q^2)_\infty+2\sum_{n\ge0}Q^{2n+1}\,(Q^2;Q^2)_n\,(-Q;Q^2)_n .
\]
By Euler the first sum is $(Q^2;Q^2)_\infty(-Q;Q^2)_\infty$. Replace $Q$ by $-Q$: since $(Q^2;Q^2)_n(Q;Q^2)_n=(Q)_{2n}$, $-\mathcal A_{-1}(-Q)=\Qi+2\sum_{n\ge0}Q^{2n+1}(Q)_{2n}$. On the other hand $\sum_{n\ge0}Q^{n+1}(Q)_n=1-\Qi$ (the sum telescopes), so $1+\sum_{n\ge0}(-1)^nQ^{n+1}(Q)_n=\Qi+2\sum_{n\ge0}Q^{2n+1}(Q)_{2n}$. It remains to recall that $1+\sum_{n\ge0}(-1)^nQ^{n+1}(Q)_n=\sum_{l\ge0}Q^{l(l+1)/2}/(-Q)_l=\sigma(Q)$: with $g(z)=\sum_{n\ge0}(-1)^nz^{n+1}(Q)_n$ we have $(1+z)g(z)=z+zg(zQ)$, and with $d_l=\prod_{m=1}^{l}(1+Q^{-m})=Q^{-l(l+1)/2}(-Q)_l$ and $g_l=g(Q^{l+1})/d_l$ this reads $g_l=g_{l-1}-1/d_l$, where $g_l\to0$; so $g(Q)=g_0=\sum_{l\ge1}1/d_l$.

(iii) Split the sum \eqref{eq:calA} for $j=-\kappa$ according to the sign of $M=2N-\kappa$. For $M\ge1$ the term is $(Q^{\kappa+M+2};Q^2)_\infty\Omega(M)=\Omega(M)+O(Q^{\kappa+3})$, and these terms sum to $\sum_{M\ge1,\,M\equiv\kappa\,(2)}\Omega(M)+O(Q^{\kappa+3})$. For $M=-r$ with $1\le r\le\kappa$, $r\equiv\kappa\pmod2$, the term is $(Q^{\kappa-r+2};Q^2)_\infty(-2-\Omega(r-2))$ by \eqref{eq:Omega}; the term $M=0$ is $0$. There are $\lceil\kappa/2\rceil$ such $r$, and
\[
-2\sum_{i=1}^{\lceil\kappa/2\rceil}(Q^{2i};Q^2)_\infty=-2\lceil\kappa/2\rceil+2\,\mathfrak D(Q^2)+O(Q^{\kappa+1}),
\]
because $\sum_{i\ge1}[1-(Q^{i})_\infty]=\mathfrak D(Q)$ (see the proof of \cite[Lemma 3.1 (iii)]{K1}) and $1-(Q^{2i};Q^2)_\infty=O(Q^{2i})$. In the remaining sum, $-\sum_r(Q^{\kappa-r+2};Q^2)_\infty\Omega(r-2)$, the factor is $1+O(Q^{\kappa-r+2})$ and $\Omega(r-2)=O(Q^{r-2})$ for $r\ge2$, so it equals $-\sum_{M\equiv\kappa\,(2),\ M\le\kappa-2}\Omega(M)+O(Q^{\kappa})$, where $M=r-2$ starts at $M=-1$ if $\kappa$ is odd and at $M=0$ if $\kappa$ is even. Adding the first part, the terms $\Omega(M)$ with $1\le M\le\kappa-2$ cancel, $\sum_{M\ge\kappa}\Omega(M)=O(Q^\kappa)$, and for odd $\kappa$ the term $-\Omega(-1)=1$ remains. So $\mathcal A_{-\kappa}=-2\lceil\kappa/2\rceil+[\kappa\text{ odd}]+2\mathfrak D(Q^2)+O(Q^\kappa)$.
\end{proof}

\begin{corollary}\label{cor:V}
$V_j=\frac12Q^{-j}\mathcal A_j$ for every integer $j$. Hence $V_j\in\frac12\Z[[Q]]$ for every $j$, $V_{-\kappa}$ has order at least $\kappa$ for $\kappa\ge0$, and
\begin{equation}\label{eq:Vsize}
-2\,Q^{-\kappa}\,V_{-\kappa}=\kappa-2\,\mathfrak D(Q^2)+O(Q^{\kappa})\qquad(\kappa\ge1).
\end{equation}
\end{corollary}

\begin{proof}
By Lemma \ref{lem:calA} (ii) the series $\frac12Q^{-j}\mathcal A_j$ have the values \eqref{eq:V} at $j=0$ and $j=-1$, and by (i), $Q^{j-2}\cdot\frac12Q^{2-j}\mathcal A_{j-2}=\frac12(1+Q^{-j})\mathcal A_j-1=(1+Q^j)\cdot\frac12Q^{-j}\mathcal A_j-1$, which is the relation of \eqref{eq:V}; the relation determines all $V_j$ from $V_0$ and $V_{-1}$ in both directions. For $j=-\kappa\le0$, $V_{-\kappa}=\frac12Q^\kappa\mathcal A_{-\kappa}$ with $\mathcal A_{-\kappa}\in\Z[[Q]]$; for $j\ge1$ the relation gives $V_j=(1+Q^{j-2}V_{j-2})/(1+Q^j)$, and $Q^{-1}V_{-1}=\frac12\mathcal A_{-1}$. The last statement is Lemma \ref{lem:calA} (iii).
\end{proof}

\subsection{The rule of the second family}
For a tuple $\mathbf n$ and $b\in\{0,1\}$ let $R_{\mathbf n}(x)=Q^{e_0(\mathbf n)}P_{\mathbf n}\,x^{-c}(xQ^{1-\mu})_c/(Q)_c$, the polynomial \eqref{eq:RB} with $\psi_m=1$; by Lemma \ref{lem:R} and its proof, $H_n(k,\ell;b;1/Q)=\sum_{\mathbf n}R_{\mathbf n}(Q^n)$ for $b=0$, $n\ge0$ and for $b=1$, $n\ge1$. Since $(1/Q^2;1/Q^2)_n=(-1)^nQ^{-n(n+1)}(Q^2;Q^2)_n$, the term of $F_2$ with indices $(\mathbf n,n)$ at $q=1/Q$ is $Q^{-n(n+1)}(Q^2;Q^2)_n\,R_{\mathbf n}(Q^n)$ with $b=0$, and that of $F_4$ is $-2\,Q^{-n^2}(Q^2;Q^2)_{n-1}\,R_{\mathbf n}(Q^n)$ with $b=1$; these are the polynomials meant in Section \ref{sec:setting}, and $\Rl(F_2(k,\ell))=\sum_{\mathbf n}\Lambda_2[R_{\mathbf n}]$, $\Rl(F_4(k,\ell))=-2\sum_{\mathbf n}\Lambda_2'[R_{\mathbf n}]$. For $b=1$ the polynomial $R_{\mathbf n}$ is minus the one of \eqref{eq:RA} for $\varphi_1=x$.

The proof of Proposition \ref{prop:summable} and Sections \ref{sec:collapse} and \ref{sec:rows} up to Proposition \ref{prop:matrix} use of the lattice values only that $u_t\in\frac12\Z[[Q]]$ for all $t$ and that $u_{-\kappa}$ has order at least $\kappa$. By Corollary \ref{cor:V} they hold with $V$ in place of $u$: the two rules are summable, and for $k\ge2$
\begin{equation}\label{eq:rule24}
\Rl(F_2(k,\ell))=\sum_{\rho=1}^{k}C_{\ell,\rho}\;\mathfrak N_{1,\rho}[V],\qquad
\Rl(F_4(k,\ell))=-2\,Q^{-k/2}\sum_{\rho=1}^{k}C_{\ell,\rho}\;\mathfrak N_{k+1,\rho}[V],
\end{equation}
where $\mathfrak N_{r,\rho}[V]=\sum_{\kappa\ge0}Q^{-\kappa/2}V_\kappa(r,\rho)\,V_{-\kappa}/(Q)_\kappa$ is the sum $\mathfrak N_{r,\rho}$ of Section \ref{sec:rows} with the lattice values $V_{-\kappa}$ in place of $u_{-\kappa}$ (the polynomials $V_\kappa(r,\rho)$ are not to be confused with the series $V_j$), and $C$ is the matrix of Section \ref{sec:rows}: the first formula is that of $\Rl(F_1)$ in Proposition \ref{prop:matrix}, and the second is $-2$ times that of $\Rl(F_3)$ with the sign of $R_{\mathbf n}$ changed. For $k=1$ there is one term: $\Rl(F_2(1,1))=V_0$ and $\Rl(F_4(1,1))=-2Q^{-1}V_{-1}$, and \eqref{eq:rule24} holds as well ($C_{1,1}=1$, $\mathfrak N_{1,1}[V]=V_0$, $\mathfrak N_{2,1}[V]=Q^{-1/2}V_{-1}$).

\section{The second family: constant terms, and the proof of Theorem \ref{thm:D}}\label{sec:second2}

\subsection{The statement}
Recall $\tilde\gamma_n=\sum_{b=0}^{n-1}Q^{b(2n-1-b)/2}$ for $n\ge1$ and $\tilde\gamma_0=0$, and let
\begin{gather*}
\widetilde L(x)=\sum_{n\ge1}\tilde\gamma_n\,x^n=\sum_{a,b\ge0}Q^{ab+b(b+1)/2}\,x^{a+b+1},\\
\tilde y_\kappa=Q^{\kappa/2}\,\CT\bigl[\Theta(z)\,E(z)\,H_\kappa(z)\,\widetilde L(Q^{1/2}z)\bigr]\quad(\kappa\ge0).
\end{gather*}
So $\widetilde L$ is $L$ with the kernel $Q^{ab+b(b+1)/2}$ in place of $Q^{ab}$, and $\tilde\gamma_{n+1}=1+Q^n\tilde\gamma_n$ for $n\ge0$ (the term $b=0$ is $1$, and $b\to b+1$ in the others).

\begin{theorem}\label{thm:Vct}
For every $\kappa\ge0$,
\[
V_{-\kappa}=-\tfrac12\,Q^{\kappa/2}\,\CT\bigl[\Theta(z)\,E(z)\,H_\kappa(z)\,\widetilde L(Q^{1/2}z)\bigr].
\]
\end{theorem}

This is the second statement of Theorem \ref{thm:B} with $\widetilde L$ in place of $L$. The proof follows \cite{K1}: both sides satisfy the same recurrence with step two (Lemma \ref{lem:yrec} and Lemma \ref{lem:calA} (i)), and their sizes for large $\kappa$ (Proposition \ref{prop:ysize} and \eqref{eq:Vsize}) fix the two free constants. From \cite{K1} we use, for $m\ge0$ and $j\in\Z$, $e_{m,j}=(Q^j)_m+Q^j(Q^{j+1})_m$ and $\varphi_m=\sum_{j\ge0}(-1)^jQ^{j(j+1)/2}\qbin{m+j}{j}$, and
\begin{gather}
\CT\bigl[\Theta\,H_m\,z^{m+2j}\bigr]=(-1)^jQ^{j(j-1)/2}\,e_{m,j},\qquad e_{m,j}=\frac{(1-Q^{m+2j})\,(Q)_{m+j-1}}{(Q)_j}\quad(j\ge1),\label{eq:emj}\\
e_{m,0}=(Q)_m\ (m\ge1),\qquad e_{0,0}=2,\qquad\sum_{m\ge i}\qbin miQ^m\varphi_m=Q^i\quad(i\ge0)\notag
\end{gather}
(\cite[Lemma 4.1 (ii), (iii) and Lemma 4.2 (iii)]{K1}).

\subsection{The recurrence}
Let $\tilde x_m=Q^{m/2}\,\CT[\Theta\,H_m\,\widetilde L(Q^{1/2}z)]$ and $\widetilde G_i=\sum_{l\ge0}\tilde x_{i+l}/(Q)_l$.

\begin{lemma}\label{lem:xt}
\begin{itemize}
\item[(i)] $\tilde x_m=Q^m\sum_{j\ge0}(-1)^jQ^{j(j+1)/2}\,e_{m,j}\,\tilde\gamma_{m+2j}$; so $\tilde x_m\in\Z[[Q]]$ and $\tilde x_m=O(Q^m)$.
\item[(ii)] $\tilde x_{m+2}=Q^{m+2}\,\tilde x_m-Q\,\tilde x_{m+1}+2\,Q^{m+2}\,(Q)_m\,\varphi_m$ for every $m\ge0$.
\end{itemize}
\end{lemma}

\begin{proof}
(i) As \cite[Lemma 4.2 (i)]{K1}, from \eqref{eq:emj}. (ii) Fix $m$ and write $\theta=Q^m$, $\xi=Q^j$ and $g_j=\tilde\gamma_{m+1+2j}$. By $\tilde\gamma_{n+1}=1+Q^n\tilde\gamma_n$,
\[
\tilde\gamma_{m+2j}=\frac{g_j-1}{\theta\xi^2},\qquad\tilde\gamma_{m+2+2j}=1+Q\theta\xi^2g_j,\qquad g_j=1+\theta\xi^2+Q^{-1}\theta^2\xi^4g_{j-1}\quad(j\ge1).
\]
Let $m\ge1$ and $\varepsilon_j=(-1)^jQ^{j(j+1)/2}(Q)_{m+j-1}/(Q)_j$. By \eqref{eq:emj}, $(-1)^jQ^{j(j+1)/2}$ times $e_{m,j}$, $e_{m+1,j}$, $e_{m+2,j}$ is $\varepsilon_j$ times $(1-\theta\xi^2)$, $(1-\theta\xi)(1-Q\theta\xi^2)$, $(1-\theta\xi)(1-Q\theta\xi)(1-Q^2\theta\xi^2)$, also for $j=0$. So, by (i),
\begin{gather*}
\mathcal C:=\frac{\tilde x_m}{\theta}-\frac{\tilde x_{m+1}}{Q\theta^2}-\frac{\tilde x_{m+2}}{Q^2\theta^2}=\sum_{j\ge0}\varepsilon_j\,c(\xi)\,g_j-\sum_{j\ge0}\varepsilon_j\,d(\xi),\\
c(\xi)=\frac{1-\theta\xi^2}{\theta\xi^2}-\frac{(1-\theta\xi)(1-Q\theta\xi^2)}{\theta}-Q\xi^2(1-\theta\xi)(1-Q\theta\xi)(1-Q^2\theta\xi^2),\\
d(\xi)=\frac{1-\theta\xi^2}{\theta\xi^2}+\frac{(1-\theta\xi)(1-Q\theta\xi)(1-Q^2\theta\xi^2)}{\theta}.
\end{gather*}
Let $\pi(\xi)=1+\xi-\theta\xi^2$, $\Phi_j=\varepsilon_j(1-\xi)\,\pi(\xi)/(\theta\xi^2)$ and $\Psi_j=\theta\xi^2\Phi_j$. Since $\varepsilon_{j+1}=-\varepsilon_jQ\xi(1-\theta\xi)/(1-Q\xi)$, we have $\Phi_{j+1}=-\varepsilon_j(1-\theta\xi)\,\pi(Q\xi)/(Q\theta\xi)$. There are two polynomial identities in $\xi$, $\theta$, $Q$ (checked by expansion):
\begin{align*}
\textup{(P1)}\quad&\theta\xi^2\,c(\xi)=(1-\xi)\,\pi(\xi)+Q^2\theta^2\xi^5(1-\theta\xi)\,\pi(Q\xi),\\
\textup{(P2)}\quad&(1-\xi)\,\pi(\xi)-\theta\xi^2\,d(\xi)+2\xi^2(1-\theta\xi)=Q\theta\xi^3(1-\theta\xi)\,\pi(Q\xi).
\end{align*}
(P1) says $\varepsilon_jc(\xi)=\Phi_j-Q^3\theta^2\xi^4\Phi_{j+1}$, and $Q^3\theta^2\xi^4$ is the factor $Q^{-1}\theta^2(Q\xi)^4$ of $g_j$ in $g_{j+1}$. As $\Phi_0=0$,
\[
\sum_{j\ge0}\varepsilon_j\,c(\xi)\,g_j=\sum_{j\ge1}\Phi_j\,\bigl(g_j-Q^{-1}\theta^2\xi^4g_{j-1}\bigr)=\sum_{j\ge1}\Phi_j\,(1+\theta\xi^2).
\]
(P2) says $\Phi_j(1+\theta\xi^2)-\varepsilon_jd(\xi)+2\varepsilon_j(1-\theta\xi)/\theta=(\Psi_j-\Psi_{j+1})/\theta$, for $j=0$ too. Summed over $j\ge0$: $\mathcal C+2\theta^{-1}\sum_j\varepsilon_j(1-\theta\xi)=\Psi_0/\theta=0$. And $\varepsilon_j(1-\theta\xi)=(Q)_m(-1)^jQ^{j(j+1)/2}\qbin{m+j}{j}$. So $\mathcal C=-2\theta^{-1}(Q)_m\varphi_m$, which is (ii) multiplied by $-Q^{-2}\theta^{-2}$. All sums over $j$ converge: the $j$-th terms have order at least $j(j+1)/2-2j$.

For $m=0$: $e_{0,j}=1+\xi$ for every $j\ge0$, $e_{1,j}=1-Q\xi^2$, $e_{2,j}=(1-Q\xi)(1-Q^2\xi^2)$. The computation is the same with $\varepsilon^\circ_j=(-1)^jQ^{j(j+1)/2}$ in place of $\varepsilon_j(1-\xi)$ and with (P1), (P2) at $\theta=1$ divided by $1-\xi$; now $\Phi_j=\varepsilon^\circ_j\pi(\xi)/\xi^2$, $\Psi_j=\xi^2\Phi_j$, $\Phi_0=\Psi_0=\pi(1)=1$ and $g_0=\tilde\gamma_1=1$, so $\sum_j\varepsilon^\circ_jc\,g_j=\Phi_0g_0+\sum_{j\ge1}\Phi_j(1+\xi^2)=-\Phi_0+\sum_{j\ge0}\Phi_j(1+\xi^2)$ and $\mathcal C+2\varphi_0=-\Phi_0+\Psi_0=0$.
\end{proof}

\begin{lemma}\label{lem:yrec}
\begin{itemize}
\item[(i)] $\widetilde G_i=\sum_{\kappa=0}^{i}\qbin i\kappa(-1)^{i-\kappa}Q^{(i-\kappa)(i-\kappa+1)/2}\,\tilde y_\kappa$, and $\tilde y_\kappa=\sum_{i=0}^{\kappa}\qbin\kappa iQ^{\kappa-i}\widetilde G_i$; so $\tilde y_\kappa\in\Z[[Q]]$ and $\tilde y_\kappa=O(Q^\kappa)$.
\item[(ii)] $\widetilde G_{i+2}+(Q+Q^{i+2})\,\widetilde G_{i+1}-Q^{i+2}\,\widetilde G_i=2\,Q^{i+2}\,(Q)_i$ for every $i\ge0$.
\item[(iii)] $\tilde y_{\kappa+2}=(Q^2+Q^{\kappa+2})\,\tilde y_\kappa+2\,Q^{\kappa+2}$ for every $\kappa\ge0$.
\end{itemize}
\end{lemma}

\begin{proof}
(i) The proof of \cite[Lemma 4.4]{K1} multiplies an identity of $\Q[w][z,z^{-1}][[Q^{1/2}]]$ by $\Theta(z)L(Q^{1/2}z)$ and takes the constant term; it uses of $L$ only that $L(Q^{1/2}z)$ is an element of $\mathcal R$. So it holds with $\widetilde L$, which is the first formula. The second is its inverse, as in the proof of \cite[Proposition 4.6]{K1}; with Lemma \ref{lem:xt} (i), $\widetilde G_i\in\Z[[Q]]$ and $\widetilde G_i=O(Q^i)$.

(ii) By Lemma \ref{lem:xt} (ii), $\widetilde G_{i+2}=\sum_l\bigl(Q^{i+l+2}\tilde x_{i+l}-Q\tilde x_{i+l+1}+2Q^{i+l+2}(Q)_{i+l}\varphi_{i+l}\bigr)/(Q)_l$. With $Q^l/(Q)_l=1/(Q)_l-1/(Q)_{l-1}$, $\sum_lQ^l\tilde x_{i+l}/(Q)_l=\widetilde G_i-\widetilde G_{i+1}$. With $(Q)_{i+l}/(Q)_l=(Q)_i\qbin{i+l}{i}$ and the last formula of \eqref{eq:emj}, the third sum is $2Q^{i+2}(Q)_i$.

(iii) Let $U(w)=\sum_\kappa\tilde y_\kappa w^\kappa/(Q)_\kappa$, $e(w)=1/(Qw)_\infty$ and $W=U/e=\sum_i\widetilde G_iw^i/(Q)_i$ (by (i)); let $Tf(w)=f(Qw)$ and $D=(1-T)/w$, so that $D(w^\kappa/(Q)_\kappa)=w^{\kappa-1}/(Q)_{\kappa-1}$, $TD=Q^{-1}DT$, $Te=(1-Qw)e$ and $D(eW)=e\,(D+QT)W$. Comparing coefficients of $w^\kappa/(Q)_\kappa$, the claim for all $\kappa$ is $(D^2-Q^2-Q^2T)U=2Q^2e$, that is $\mathcal LW=2Q^2$ with
\[
\mathcal L=(D+QT)^2-Q^2-Q^2(1-Qw)T=D^2+(1+Q)DT+Q^2T^2-Q^2-Q^2T+Q^3wT .
\]
The coefficient of $w^i/(Q)_i$ in $\mathcal LW=2Q^2$ is, for $i\ge0$ (with $\widetilde G_{-1}=0$),
\[
\widetilde G_{i+2}+(1+Q)Q^{i+1}\widetilde G_{i+1}+(Q^{2i+2}-Q^2-Q^{i+2})\widetilde G_i+Q^{i+2}(1-Q^i)\widetilde G_{i-1}=2Q^2\delta_{i,0} .
\]
Let $\Delta_i=\widetilde G_{i+2}+(Q+Q^{i+2})\widetilde G_{i+1}-Q^{i+2}\widetilde G_i-2Q^{i+2}(Q)_i$. The left side minus the right side is $\Delta_0$ for $i=0$ and $\Delta_i+(Q^{i+1}-Q)\Delta_{i-1}$ for $i\ge1$; the inhomogeneous terms cancel because $Q^{i+2}(Q)_i+(Q^{i+1}-Q)Q^{i+1}(Q)_{i-1}=0$. By (ii) every $\Delta_i$ is $0$.
\end{proof}

\subsection{The size}
Let $E(z)=\sum_iE_iz^i$ and $E(z)\widetilde L(Q^{1/2}z)=\sum_Nf_Nz^N$, and
\begin{gather*}
S(i)=\sum_{j\ge0}(-1)^jQ^{j(j+1)/2+ji},\qquad\mathfrak r=\sum_{i\ge1}\frac{Q^{i(i+1)/2}}{1-Q^i},\\
a^+(N)=\Qi^2\,Q^{-N/2}f_N\quad(N\ge1),\qquad a^-(N)=\Qi^2\,Q^{-N/2}f_{-N}\quad(N\ge0).
\end{gather*}
By \cite[Lemma 6.1 (i)]{K1}, $E_i=E_{-i}=Q^{|i|/2}S(|i|)/\Qi^2$, and $S(i)=1+O(Q^{i+1})$.

\begin{lemma}\label{lem:ELt}
\begin{itemize}
\item[(i)] $a^+(N)=N+\mathfrak r+O(Q^N)$ for $N\ge1$, and $a^-(N)=\mathfrak r+O(Q^{N+2})$ for $N\ge0$.
\item[(ii)] $\mathfrak r=\mathfrak D(Q)-\mathfrak D(Q^2)$.
\end{itemize}
\end{lemma}

\begin{proof}
(i) $f_N=\sum_{n\ge1}\tilde\gamma_nQ^{n/2}E_{N-n}$, and $Q^{n/2}Q^{|N-n|/2}$ is $Q^{N/2}$ for $n\le N$ and $Q^{N/2}Q^{n-N}$ for $n>N$. So
\[
a^+(N)=\sum_{n=1}^{N}\tilde\gamma_n\,S(N-n)+\sum_{d\ge1}\tilde\gamma_{N+d}\,Q^d\,S(d).
\]
Write $\tilde\gamma_n=1+\rho_n$ with $\rho_n=\sum_{b=1}^{n-1}Q^{b(2n-1-b)/2}=O(Q^{n-1})$; then $\sum_{n\ge1}\rho_n=\sum_{b\ge1}\sum_{n>b}Q^{b(2n-1-b)/2}=\mathfrak r$. In the first sum the part with $j=0$ of $S$ is $\sum_{n=1}^{N}\tilde\gamma_n=N+\mathfrak r+O(Q^N)$. The part with a fixed $j\ge1$ is $(-1)^jQ^{j(j+1)/2}\sum_{d=0}^{N-1}(1+\rho_{N-d})Q^{jd}=(-1)^jQ^{j(j+1)/2}/(1-Q^j)+O(Q^N)$. The second sum is $\sum_{d\ge1}Q^dS(d)+O(Q^{N+1})$, and
\[
\sum_{d\ge1}Q^d\,S(d)=\sum_{j\ge0}(-1)^jQ^{j(j+1)/2}\,\frac{Q^{j+1}}{1-Q^{j+1}}=-\sum_{i\ge1}\frac{(-1)^iQ^{i(i+1)/2}}{1-Q^i},
\]
which cancels the parts with $j\ge1$ of the first sum. Next $f_{-N}=\sum_n\tilde\gamma_nQ^{n/2}E_{N+n}$, so $a^-(N)=\sum_{n\ge1}\tilde\gamma_nQ^nS(N+n)=\widetilde L(Q)+O(Q^{N+2})$, and $\widetilde L(Q)=\sum_{a,b\ge0}Q^{ab+b(b+1)/2+a+b+1}=\sum_{b\ge0}Q^{(b+1)(b+2)/2}/(1-Q^{b+1})=\mathfrak r$.

(ii) $\mathfrak r=\sum_{i\ge1,\,t\ge0}Q^{i(i+1+2t)/2}$ and $\mathfrak D(Q)-\mathfrak D(Q^2)=\sum_nQ^n/(1-Q^{2n})=\sum_{n\ge1,\ h\ge1\text{ odd}}Q^{nh}$. For odd $i$ put $h=i$, $n=(i+1+2t)/2$; for even $i$ put $n=i/2$, $h=i+1+2t$. This is a bijection from the pairs $(i,t)$ onto the pairs $(n,h)$: the first case gives the pairs with $h<2n$, the second those with $h>2n$.
\end{proof}

\begin{proposition}\label{prop:ysize}
$Q^{-\kappa}\,\tilde y_\kappa=\kappa-2\,\mathfrak D(Q^2)+O(Q^\kappa)$ for every $\kappa\ge1$.
\end{proposition}

\begin{proof}
As in the proof of \cite[Proposition 6.2]{K1}: $\tilde y_\kappa=Q^{\kappa/2}\sum_Nf_N\CT[\Theta H_\kappa z^N]$, and by \eqref{eq:emj} and the invariance of $\Theta$ and $H_\kappa$ under $z\to1/z$ the constant term is $(-1)^jQ^{j(j-1)/2}e_{\kappa,j}$ for $N=\pm(\kappa+2j)$, $j\ge0$, and $0$ otherwise. So
\[
\Qi^2\,Q^{-\kappa}\tilde y_\kappa=\sum_{j\ge0}(-1)^jQ^{j(j+1)/2}\,e_{\kappa,j}\,\bigl(a^+(\kappa+2j)+a^-(\kappa+2j)\bigr).
\]
Here $e_{\kappa,j}=(\Qi/(Q)_j)(1+O(Q^\kappa))$ and, by Lemma \ref{lem:ELt}, $a^+(\kappa+2j)+a^-(\kappa+2j)=\kappa+2j+2\mathfrak r+O(Q^\kappa)$. With $\sum_j(-1)^jQ^{j(j+1)/2}/(Q)_j=\Qi$ and $\sum_j(-1)^jjQ^{j(j+1)/2}/(Q)_j=-\Qi\,\mathfrak D(Q)$ \cite[(2.5)]{K1},
\[
\Qi\,Q^{-\kappa}\tilde y_\kappa=\Qi\bigl(\kappa+2\mathfrak r-2\mathfrak D(Q)\bigr)+O(Q^\kappa),
\]
and $2\mathfrak r-2\mathfrak D(Q)=-2\mathfrak D(Q^2)$.
\end{proof}

\begin{proof}[Proof of Theorem \ref{thm:Vct}]
Let $\eta_\kappa=Q^{-\kappa}\tilde y_\kappa$ and $a_\kappa=-\mathcal A_{-\kappa}=-2Q^{-\kappa}V_{-\kappa}$; these are power series (Lemma \ref{lem:yrec} (i), Corollary \ref{cor:V}). By Lemma \ref{lem:yrec} (iii), $\eta_{\kappa+2}=(1+Q^\kappa)\eta_\kappa+2$, and by Lemma \ref{lem:calA} (i) at $j=-\kappa$, $a_{\kappa+2}=(1+Q^\kappa)a_\kappa+2$. So $d_\kappa=\eta_\kappa-a_\kappa$ satisfies $d_{\kappa+2}=(1+Q^\kappa)d_\kappa$:
\[
d_{2m}=d_0\prod_{i=0}^{m-1}(1+Q^{2i}),\qquad d_{2m+1}=d_1\prod_{i=0}^{m-1}(1+Q^{2i+1}).
\]
By Proposition \ref{prop:ysize} and \eqref{eq:Vsize}, $d_\kappa=O(Q^\kappa)$ for $\kappa\ge1$. The two products are power series with constant term $2$ (for $m\ge1$) and $1$. If $d_0\ne0$, then $d_{2m}$ has the order of $d_0$ for every $m\ge1$, against $d_{2m}=O(Q^{2m})$; so $d_0=0$, in the same way $d_1=0$, and then every $d_\kappa$ is $0$.
\end{proof}

\subsection{The rows and the folding}

\begin{lemma}\label{lem:fold2}
Let $k\ge1$, $1\le\ell\le k$, $\beta=p'-2\ell$, $0\le j\le k$ and $\alpha=2k-2j$. Then, for the cone sums of $p=2k+2$, $p'=2k+1$ and with $n=a+b+1$,
\[
Q^{j/2}\,\Nm_{(\alpha,\beta)}(Q)=\sum_{a,b\ge0}Q^{ab+b(b+1)/2+n/2}\bigl(b_\beta(n+j)-b_\beta(n-j-2)\bigr).
\]
\end{lemma}

\begin{proof}
As for Lemma \ref{lem:fold}. Write the points as $X=2pn_0+\alpha$, $Y=2p'\nu+\beta$. For $a,b\ge0$ attach to the two terms the points
\begin{center}
\begin{tabular}{l|l|l|l}
term & $m$ & $X$ & $|Y|$\\\hline
$b_\beta(n+j)$ & $n+j$ & $-(2pb+p+2j+2)$ & $2a+2pb+p+2j+3$\\
$-b_\beta(n-j-2)$ & $n-j-2$ & $2pb+\alpha$ & $2a+2pb+\alpha+1$
\end{tabular}
\end{center}
with $Y=\pm|Y|$, the sign being the one for which $Y\equiv\beta\pmod{2p'}$.

\emph{Exponents.} For both rows
\[
8pp'\Bigl(ab+\frac{b(b+1)}2+\frac{n-j}2+\frac{m(m+2)}{2p'}+\frac{(p'-2)^2-\beta^2}{8p'}\Bigr)=pY^2-p'X^2+p'\alpha^2-p\beta^2 .
\]
The quadratic part of $8pp'\,ab+4pp'\,b^2+4p\,n^2$ is $4pa^2+8p(p'+1)ab+4p(p'+1)b^2=p(2a+2pb)^2-p'(2pb)^2$, because $p'+1=p$. With $m=n+c$ ($c=j$ or $c=-j-2$) the linear part is $4p(p+2c+3)\,a+8p(p+c+1)\,b$, which is the linear part of $p|Y|^2-p'|X|^2$ for $|Y|=2a+2pb+y_0$, $|X|=2pb+x_0$ exactly when $y_0=p+2c+3$ and $x_0=p+2c+2$. The constant terms agree; with $p=p'+1$ and $\alpha=p'-1-2j$ this is a polynomial identity in $p'$ and $j$, checked by expansion.

\emph{The cone.} In both rows $|Y|-|X|=2a+1$, so every point has $|X|<|Y|$; and $X$ is even and $Y$ is odd, so the cone has no point with $|X|=|Y|$. All weights are $1$.

\emph{One to one.} In both rows $X\equiv\alpha\pmod{2p}$, since $-(p+2j+2)=\alpha-2p$, and $|Y|=2(m+1)+p'+2p'b$; so $|Y|\equiv\pm\beta\pmod{2p'}$ if and only if $m+1\equiv\pm\ell\pmod{p'}$, that is, if and only if $b_\beta(m)\ne0$. Conversely a point of the cone with $X\ge0$ is the second row with $b=(X-\alpha)/(2p)$, a point with $X<0$ is the first row with $b=(-X-2p+\alpha)/(2p)\ge0$, and $a=(|Y|-|X|-1)/2\ge0$ is an integer.

\emph{Signs.} As in the proof of Lemma \ref{lem:fold}: with $m+1=p't+r'$, $0<r'<p'$, the sign of $b_\beta(m)$ is $(-1)^t$ and $\nu=\mp(t+b+1)$; in the second row $n_0=b$ and $(-1)^{\nu+n_0}=(-1)^{t+1}$, in the first row $n_0=-b-1$ and $(-1)^{\nu+n_0}=(-1)^t$.
\end{proof}

Against Lemma \ref{lem:fold}: there the kernel is $Q^{ab}$, the sum is symmetric in $a$ and $b$, and the diagonal is the edge of the cone with the weight $\frac12$; here the kernel is $Q^{ab+b(b+1)/2}$, the quadrant is the whole cone, and the edge is empty.

\begin{theorem}\label{thm:rows2}
Let $k\ge1$, $1\le r\le k+1$ and $1\le\ell\le k$. Then, with the cone sums of $p=2k+2$, $p'=2k+1$,
\[
\sum_{\rho=1}^{k}C_{\ell,\rho}\;\mathfrak N_{r,\rho}[V]=-\tfrac12\,Q^{(r-1)/2}\,\Nm_{(2k+2-2r,\;2k+1-2\ell)}(Q).
\]
\end{theorem}

\begin{proof}
The proof of Lemma \ref{lem:double} (i) uses Theorem \ref{thm:B} only in the form $Q^{-\kappa/2}u_{-\kappa}=-\frac12\CT[\Theta EH_\kappa L(Q^{1/2}z)]$, together with the order of $u_{-\kappa}$ and Lemma \ref{lem:moments}. With Theorem \ref{thm:Vct} and Corollary \ref{cor:V} in their place, and $\tilde\gamma_n$ for $\gamma_n$ (a polynomial with constant term $1$, like $\gamma_n$), it gives $\mathfrak N_{r,\rho}[V]=-\frac12\sum_{n\ge1}\tilde\gamma_nQ^{n/2}\CT[z^nE\,G_{r,\rho}]$. Lemma \ref{lem:double} (ii) does not contain the lattice values. Hence
\[
\sum_\rho C_{\ell,\rho}\,\mathfrak N_{r,\rho}[V]=-\tfrac12\sum_{a,b\ge0}Q^{ab+b(b+1)/2+n/2}\bigl(b_\beta(n+r-1)-b_\beta(n-r-1)\bigr),
\]
and Lemma \ref{lem:fold2} with $j=r-1$, $\alpha=2k+2-2r$ gives the claim.
\end{proof}

\begin{proof}[Proof of Theorem \ref{thm:D}]
By \eqref{eq:rule24} and Theorem \ref{thm:rows2} with $r=1$: $\Rl(F_2(k,\ell))=-\frac12\Nm_{(2k,\beta)}$. With $r=k+1$: $\Rl(F_4(k,\ell))=-2Q^{-k/2}\cdot(-\frac12Q^{k/2})\Nm_{(0,\beta)}=\Nm_{(0,\beta)}$.
\end{proof}

\begin{corollary}\label{cor:hecke}
For the cone sums of $p=4$, $p'=3$: $\Nm_{(2,1)}(Q)=\sigma^*(Q^2)$ and $\Nm_{(0,1)}(Q)=\sigma(-Q)$, that is, the two formulas after Theorem \ref{thm:D} hold.
\end{corollary}

\begin{proof}
Theorem \ref{thm:D} for $k=1$, with $\Rl(F_2(1,1))=V_0=-\frac12\sigma^*(Q^2)$ and $\Rl(F_4(1,1))=-2Q^{-1}V_{-1}=\sigma(-Q)$; in \eqref{eq:Nm}, $X=8n+\alpha$ and $Y=6\nu+1$.
\end{proof}

The proof of Corollary \ref{cor:hecke} is not circular: the series $V_0$ and $V_{-1}$ are defined by \eqref{eq:V} through $\sigma^*$ and $\sigma$, and Theorem \ref{thm:Vct} identifies them with constant terms by the recurrence and the sizes; no Bailey pair and no arithmetic of a quadratic field enters. In the proof of Proposition \ref{prop:ysize} the constant comes out as $\mathfrak D(Q)-\mathfrak D(Q^2)$ by Lemma \ref{lem:ELt} (ii), which is the theorem of Sylvester that a number is a sum of consecutive positive integers in as many ways as it has odd divisors.

\section{The other rows of the second family, and the Maass forms}\label{sec:rowsE}

In this section we prove Theorem \ref{thm:E} and Proposition \ref{prop:maass2}. The proof of the theorem is that of Proposition \ref{prop:B}; it is shorter, because the relation of the $V_j$ has two terms.

\subsection{The rule of \texorpdfstring{$T_r$}{T}}
We use the notation of Section \ref{sec:weights}, which does not depend on $k$ and $p$: $\mathfrak q=Q^{1/2}$, $\mathcal P$, $\mathrm{Sym}$, $\zeta$, $U_c$, $\eta$, $\mathbf Z$, $\tau$, $\mathcal U_m$, and $\widetilde w$, $w^\vee$ for a Laurent polynomial $w$. At $q=1/Q$ the factor $\omega_r(q^n)$ is $\omega_r^\vee(Q^n)$, so the term of $T_r$ with indices $(\mathbf n,n)$ is $Q^{-n(n+1)}(Q^2;Q^2)_n\,\omega_r^\vee(Q^n)R_{\mathbf n}(Q^n)$ with the $R_{\mathbf n}$ of Section \ref{sec:second} for $b=0$, and
\[
\Rl\bigl(T_r(k,\ell)\bigr)=\sum_{\mathbf n}\Lambda_2\bigl[\omega_r^\vee R_{\mathbf n}\bigr].
\]
The proof of Proposition \ref{prop:summable} and Sections \ref{sec:collapse} and \ref{sec:rows} up to the first formula of Proposition \ref{prop:matrix} use of the weight $\psi_m$ only that $\psi_m^\vee$ is a polynomial in $x$, and of the lattice values only what was said in Section \ref{sec:second}. So the family is summable, and for $k\ge2$
\begin{equation}\label{eq:ruleT}
\Rl\bigl(T_r(k,\ell)\bigr)=\sum_{\rho=1}^{k}C_{\ell,\rho}\;\mathfrak M_\rho[\omega_r;V],\qquad
\mathfrak M_\rho[w;V]=\sum_{\kappa\ge0}\frac{Q^{-\kappa/2}\,V_\kappa(1,\rho)}{(Q)_\kappa}\;\Lambda_2\bigl[x^{-\kappa}w^\vee(x)\bigr].
\end{equation}
For $k=1$ there is one tuple, with $R_{\mathbf n}=1$, and $\Rl(T_r(1,1))=\Lambda_2[\omega_r^\vee]$.

\subsection{The weights}

\begin{lemma}\label{lem:omega}
Let $\widetilde\omega_0=0$.
\begin{itemize}
\item[(i)] For $r\ge1$,
\[
\widetilde\omega_r(x)=\sum_{t=0}^{\lfloor(r-1)/2\rfloor}(-1)^t\,Q^{t^2}\,(-Q;Q)_{r-1-2t}\,\qbin{r-1-t}{t}_{Q^2}\,x^{-(r-1-2t)} .
\]
\item[(ii)] For $r\ge1$,
\[
\widetilde\omega_{r+1}(x)=\Bigl(\frac xQ+\frac1x\Bigr)\widetilde\omega_r(x)-\Bigl(\frac xQ-\frac Qx\Bigr)\widetilde\omega_r(x/Q)-Q^{-1}\,\widetilde\omega_{r-1}(x).
\]
\item[(iii)] $\widetilde\omega_r(1)=\tilde\gamma_r$ for every $r\ge0$.
\end{itemize}
\end{lemma}

So $\widetilde\omega_2=(1+Q)/x$ and $\widetilde\omega_3=(1+Q)(1+Q^2)/x^2-Q$.

\begin{proof}
(i) $(-1/Q;1/Q)_m=Q^{-m(m+1)/2}(-Q;Q)_m$, and a Gaussian binomial $\qbin nt$ in the base $1/B$ is $B^{-t(n-t)}$ times the one in the base $B$; here $B=Q^2$, $n-t=m$, and the exponent of $Q$ is $t^2+2tm+m(m+1)/2-m(m+1)/2-2tm=t^2$.

(ii) For a monomial, $(x/Q+1/x)\,x^{-i}-(x/Q-Q/x)\,Q^{i}x^{-i}=(1+Q^{i+1})\,x^{-i-1}+Q^{-1}(1-Q^{i})\,x^{1-i}$. Let $a_{r,i}$ be the coefficient of $x^{-i}$ in the right side of (i), so $a_{r,r-1-2t}=c_{r,t}:=(-1)^tQ^{t^2}(-Q;Q)_{r-1-2t}\qbin{r-1-t}{t}_{Q^2}$. The claim is that for $i=r-2t$
\[
c_{r+1,t}=(1+Q^{i})\,a_{r,i-1}+Q^{-1}(1-Q^{i+1})\,a_{r,i+1}-Q^{-1}a_{r-1,i},
\]
where $a_{r,i-1}=c_{r,t}$, $a_{r,i+1}=c_{r,t-1}$ and $a_{r-1,i}=c_{r-1,t-1}$. For $r=1$ this is $\widetilde\omega_2=(1+Q)/x$. In general, divide by $(-1)^tQ^{t^2}(-Q;Q)_i$ and write $B=Q^2$, $n=r-t$, so that $(1-Q^{i+1})(1+Q^{i+1})=1-B^{n-t+1}$; the claim becomes, for Gaussian binomials in the base $B$,
\[
\qbin nt=\qbin{n-1}t+B^{-t}\Bigl(\qbin{n-1}{t-1}-(1-B^{n-t+1})\qbin n{t-1}\Bigr).
\]
Since $(1-B^{n-t+1})\qbin n{t-1}=(1-B^t)\qbin nt$ and $\qbin nt-\qbin{n-1}{t-1}=B^t\qbin{n-1}t$, the bracket is $B^t\bigl(\qbin nt-\qbin{n-1}t\bigr)$.

(iii) Let $\Psi(x,y)=\sum_{r\ge1}\widetilde\omega_r(x)\,y^{r-1}$. By (ii), $(1-y/x)(1-yx/Q)\,\Psi(x,y)=1-y\,(x/Q-Q/x)\,\Psi(x/Q,y)$. At $x=Q^{-i}$ the factors are $(1-yQ^i)(1-yQ^{-i-1})$ and $Q^{-i-1}(1-Q^{2i+2})$, so, iterating from $x=1$,
\[
\Xi(y):=\Psi(1,y)=\sum_{n\ge0}\Xi_n(y),\qquad \Xi_n(y)=\frac{(-y)^n\,Q^{-n(n+1)/2}\,(Q^2;Q^2)_n}{(y;Q)_{n+1}\,\prod_{i=1}^{n+1}(1-yQ^{-i})}.
\]
Let $\xi_n=(-y)^nQ^{-n(n+1)/2}(Q^2;Q^2)_{n-1}/\bigl((y;Q)_n\prod_{i=1}^{n}(1-yQ^{-i})\bigr)$ for $n\ge1$. Then $\Xi_n(y)-Qy\,\Xi_{n-1}(Qy)=\xi_n-\xi_{n+1}$ for $n\ge1$: with the common factor $(-y)^nQ^{-n(n+1)/2}(Q^2;Q^2)_{n-1}/\bigl((y;Q)_{n+1}\prod_{i=1}^{n+1}(1-yQ^{-i})\bigr)$ taken out, the left side is $(1-Q^{2n})+Q^{2n}(1-yQ^{-n})(1-yQ^{-n-1})$ and the right side is $(1-yQ^{n})(1-yQ^{-n-1})+yQ^{-n-1}(1-Q^{2n})$; both are $1-yQ^n-yQ^{n-1}+y^2/Q$. The $\xi_n$ tend to $0$ in the $y$-adic sense, so
\[
\Xi(y)-Qy\,\Xi(Qy)=\Xi_0(y)+\xi_1=\frac{1-y/Q}{(1-y)(1-y/Q)}=\frac1{1-y}.
\]
Since $\tilde\gamma_{n+1}=1+Q^n\tilde\gamma_n$, the series $\sum_{r\ge1}\tilde\gamma_ry^{r-1}=\widetilde L(y)/y$ satisfies the same equation, and the equation determines the coefficients one after the other.
\end{proof}

\subsection{Multiplication by the weights}
Let $\Lambda_{2,-}$ be the $\mathbb K$-linear map from $\mathcal P$ to $\Q((\mathfrak q))$ with $\Lambda_{2,-}[x^e]=V_{-e}$, and $M_2[f]=\Lambda_{2,-}[\tau f]$ for $f\in\mathrm{Sym}$. As in \eqref{eq:Lminus}, $\Lambda_2[x^{-\kappa}w^\vee(x)]=\Lambda_{2,-}[x^\kappa\widetilde w(x)]$; and $M_2[H_\kappa]=\mathfrak q^{-\kappa}V_{-\kappa}$, so by Theorem \ref{thm:Vct}
\begin{equation}\label{eq:M2}
M_2[f]=-\tfrac12\,\CT\bigl[\Theta(z)\,E(z)\,\widetilde L(\mathfrak qz)\,f(z)\bigr]\qquad(f\in\mathrm{Sym}).
\end{equation}
The relation \eqref{eq:V} at $j=-e$ is $V_{-e-2}=(Q^2+Q^{e+2})V_{-e}-Q^{e+2}$. For $G=x^e$, and hence for every $G\in\mathcal P$, this says
\begin{equation}\label{eq:E2}
\Lambda_{2,-}[\eta G]=\Lambda_{2,-}\bigl[(x^2/Q^2-1)\,G\bigr]+G(Q).
\end{equation}
Let $\widetilde\Gamma_r(z)=\sum_{i=1}^{r-1}\tilde\gamma_i\,\mathcal U_{r-i}(z)$ for $r\ge0$.

\begin{lemma}\label{lem:mult2}
\begin{itemize}
\item[(i)] For all $\psi,F\in\mathcal P$:
\[
\Lambda_{2,-}\bigl[\psi\cdot\mathfrak q^{-1}\mathbf ZF\bigr]=\Lambda_{2,-}\Bigl[\Bigl(\Bigl(\frac xQ+\frac1x\Bigr)\psi-\Bigl(\frac xQ-\frac Qx\Bigr)\psi(x/Q)\Bigr)F\Bigr]-\psi(1)\,F(Q).
\]
\item[(ii)] For every $r\ge0$ and every $f\in\mathrm{Sym}$:
\[
\Lambda_{2,-}\bigl[\widetilde\omega_r\cdot\tau f\bigr]=M_2\bigl[\mathcal U_r\,f\bigr]+\tfrac12\,\CT\bigl[\Theta\,E\,\widetilde\Gamma_r\,f\bigr].
\]
\end{itemize}
\end{lemma}

\begin{proof}
(i) $\psi\cdot\mathfrak q^{-1}\mathbf ZF=(x/Q+1/x)\,\psi F-x^{-1}\psi\cdot\eta F$, and $x^{-1}\psi\cdot\eta F=\eta g$ for $g(x)=(Q/x)\,\psi(x/Q)\,F(x)$. By \eqref{eq:E2}, $\Lambda_{2,-}[\eta g]=\Lambda_{2,-}[(x/Q-Q/x)\,\psi(x/Q)\,F]+\psi(1)F(Q)$.

(ii) Put $c_r(f)=\Lambda_{2,-}[\widetilde\omega_r\cdot\tau f]-M_2[\mathcal U_rf]$. By Lemma \ref{lem:omega} (ii), by (i) with $\psi=\widetilde\omega_r$ and $F=\tau f$, by Lemma \ref{lem:basic} (ii) and by Lemma \ref{lem:omega} (iii),
\[
\Lambda_{2,-}\bigl[\widetilde\omega_{r+1}\,\tau f\bigr]=\Lambda_{2,-}\bigl[\widetilde\omega_r\,\tau(\mathfrak q^{-1}\zeta f)\bigr]+\tilde\gamma_r\,(\tau f)(Q)-Q^{-1}\Lambda_{2,-}\bigl[\widetilde\omega_{r-1}\,\tau f\bigr]\qquad(r\ge1).
\]
With $\mathcal U_{r+1}=\mathfrak q^{-1}\zeta\,\mathcal U_r-Q^{-1}\mathcal U_{r-1}$ this gives $c_{r+1}(f)=c_r(\mathfrak q^{-1}\zeta f)-Q^{-1}c_{r-1}(f)+\tilde\gamma_r\,(\tau f)(Q)$, and $c_0=c_1=0$. As in the proof of Lemma \ref{lem:mult} (ii), with $\tilde\gamma$ for $\gamma$, the functions $d_r(f)=(\tau(\widetilde\Gamma_rf))(Q)$ satisfy the same recurrence with $d_0=d_1=0$. So $c_r=d_r$, and $d_r(f)=\frac12\CT[\Theta E\,\widetilde\Gamma_rf]$ by Lemma \ref{lem:basic} (iii).
\end{proof}

Compare Lemma \ref{lem:mult}: there the relation \eqref{eq:three} has three terms, and $\eta$ is removed with the help of the operator $\mathcal D$; here \eqref{eq:E2} removes it at once.

\subsection{Proof of Theorem \ref{thm:E}}
Let $k\ge2$. By \eqref{eq:ruleT} and $\mathfrak q^{-\kappa}x^\kappa=\tau(H_\kappa)$,
\[
\Rl(T_r)=\sum_\rho C_{\ell,\rho}\,\mathfrak M_\rho[\omega_r;V],\qquad\mathfrak M_\rho[\omega_r;V]=\sum_{\kappa\ge0}\frac{V_\kappa(1,\rho)}{(Q)_\kappa}\;\Lambda_{2,-}\bigl[\widetilde\omega_r\cdot\tau H_\kappa\bigr],
\]
and by Lemma \ref{lem:mult2} (ii), $\Lambda_{2,-}[\widetilde\omega_r\cdot\tau H_\kappa]=\mathfrak q^{1-r}M_2[U_{r-1}H_\kappa]+\frac12\CT[\Theta E\,\widetilde\Gamma_rH_\kappa]$. Both parts are summable against $V_\kappa(1,\rho)/(Q)_\kappa$, as in the proof of Proposition \ref{prop:B} ($M_2[H_\lambda]=\mathfrak q^{-\lambda}V_{-\lambda}$ has order at least $\lambda/2$ by Corollary \ref{cor:V}).

\emph{The first part.} As in the proof of Proposition \ref{prop:B}, with \eqref{eq:M2} in place of \eqref{eq:M},
\[
\sum_\kappa\frac{V_\kappa(1,\rho)}{(Q)_\kappa}\,M_2[U_{r-1}H_\kappa]=-\tfrac12\sum_{n\ge1}\tilde\gamma_n\,\mathfrak q^n\,\CT\bigl[z^nE\,G_{r,\rho}\bigr]=\mathfrak N_{r,\rho}[V]
\]
(the last equality is in the proof of Theorem \ref{thm:rows2}). By Theorem \ref{thm:rows2}, $\mathfrak q^{1-r}\sum_\rho C_{\ell,\rho}\,\mathfrak N_{r,\rho}[V]=-\frac12\Nm_{(2k+2-2r,\beta)}$.

\emph{The second part.} This step of the proof of Proposition \ref{prop:B} contains neither the lattice values nor $p$: with $\tilde\gamma_i$ for $\gamma_i$ and $r$ for $m$ it gives
\[
\sum_\rho C_{\ell,\rho}\sum_\kappa\frac{V_\kappa(1,\rho)}{(Q)_\kappa}\,\tfrac12\CT\bigl[\Theta E\,\widetilde\Gamma_rH_\kappa\bigr]=\tfrac12\sum_{i=1}^{r-1}\tilde\gamma_i\,\mathfrak q^{1+i-r}\bigl(b_\beta(r-i-1)-b_\beta(i-r-1)\bigr),
\]
where $1\le r-i\le k$ because $r\le k+1$; only $i=r-\ell$ contributes, if $r-\ell\ge1$, and the value is $\tilde\gamma_{r-\ell}$. This proves the theorem for $k\ge2$.

Let $k=1$, so $\ell=1$ and $r\in\{1,2\}$. $\Rl(T_1(1,1))=\Lambda_2[1]=V_0=-\frac12\Nm_{(2,1)}$ by Corollary \ref{cor:hecke}. And $\omega_2^\vee=(1+Q)\,x$, so by \eqref{eq:V} with $j=1$ and by Corollary \ref{cor:hecke}
\[
\Rl(T_2(1,1))=(1+Q)\,V_1=1+Q^{-1}V_{-1}=1-\tfrac12\,\sigma(-Q)=-\tfrac12\,\Nm_{(0,1)}+\tilde\gamma_1 ,
\]
which is the theorem for $k=1$. \qed

\begin{remark}\label{rem:tilt}
(a) By Theorem \ref{thm:D} and Theorem \ref{thm:E} with $r=k+1$, the component $(0,\beta)$ has two series: $\Rl(F_4(k,\ell))+2\,\Rl(T_{k+1}(k,\ell))=2\tilde\gamma_{k+1-\ell}$.

(b) The weights $\omega_r$ were found from Lemma \ref{lem:omega} (ii), which is what Lemma \ref{lem:mult2} (i) asks for. They are also the weights that Bailey's lemma with $a=q$, $\rho_1=q^{1+j}$, $\rho_2=-q^{1+j'}$ would assign, term by term, to the Hecke-type sum of the coset $\alpha=2k+2-2r$; but for $r\ge2$ the lemma is used outside its range, the series $T_r$ diverges for $|q|<1$, and we make no statement at $q$.

(c) The range $r\le k+1$ is that of Theorem \ref{thm:rows2}. In the cases computed ($k\le3$, every $\ell$; Section \ref{sec:comp}) the formula of Theorem \ref{thm:E} holds for $r=k+2$ as well, where $\alpha=-2$. It does not hold beyond: for $k=1$ the two sides differ by $Q$ for $r=4$ and by $Q^2+Q^3$ for $r=5$.
\end{remark}

\subsection{Proof of Proposition \ref{prop:maass2}}
For $\lambda,\mu\in\Q^2$ let $\mathsf Q(\lambda)=p\lambda_1^2-p'\lambda_2^2$ and $\mathsf B(\lambda,\mu)=2p\lambda_1\mu_1-2p'\lambda_2\mu_2$; this is the quadratic form of \cite[Section 3.1]{BLR} for the value $4k+3$ of the parameter of that paper, which is $2p-1=2p'+1$. Let $a=(\alpha/(2p),\beta/(2p'))$ and $b=(1/(4p),1/(4p'))$; for $\alpha=2k$ and for $\alpha=0$ these are the vectors of $F_2$ and of $F_4$ in the proof of \cite[Theorem 1.1]{BLR}. For $\lambda=a+(n,\nu)$ we have $\lambda=(X/(2p),Y/(2p'))$, so
\[
\mathsf Q(\lambda)=\frac{X^2}{4p}-\frac{Y^2}{4p'}=2c+2\Bigl(\frac{X^2}{8p}-\frac{Y^2}{8p'}-c\Bigr),\qquad e^{2\pi i\mathsf B(\lambda,b)}=e^{\pi i(\lambda_1-\lambda_2)}=(-1)^{n+\nu}\,e^{2\pi i\mathsf B(a,b)} .
\]
With the vectors $c_1,c_2$ of \cite[Section 3.1]{BLR}, $\mathsf B(\lambda,c_1)\mathsf B(\lambda,c_2)$ is a positive multiple of $\lambda_2^2-\lambda_1^2$, and $c_1^\perp$, $c_2^\perp$ are $(1,-1)$ and $(1,1)$, so that $\mathsf B(\lambda,c_1^\perp)\mathsf B(\lambda,c_2^\perp)=X^2-Y^2$. Hence, in the function $\Phi_{a,b}=\Phi^{c_1,c_2}_{a,b}$ of \cite[Definition 2.1]{Zw}, the point $\lambda$ has the weight $1$ in the first sum if $p'|X|>p|Y|$ and $0$ if $p'|X|<p|Y|$, and in the second sum the weight $1$ if $|X|<|Y|$ and $0$ if $|X|>|Y|$. No point lies on an edge: $|X|\ne|Y|$ by parity; and $p'|X|=p|Y|$ would give $p\mid X$, so $p\mid\alpha$, $\alpha=0$ and $2p'|n|=|Y|$, which is impossible because $Y$ is odd. On the first cone $\mathsf Q(\lambda)\ge\lambda_1^2>0$, and on the second $\mathsf Q(\lambda)<0$, because $p|\lambda_1|<p'|\lambda_2|$ there (and $\mathsf Q\ne0$ on all of $a+\Z^2$, since $pp'$ lies strictly between $(2k+1)^2$ and $(2k+2)^2$ and is not a square). So with $\tau=x+iy$
\[
e^{-2\pi i\mathsf B(a,b)}\,\Phi_{a,b}(\tau)=\pm\,y^{1/2}\sum_{(n,\nu)}(-1)^{n+\nu}\,K_0\bigl(2\pi|\mathsf Q(\lambda)|\,y\bigr)\,e^{2\pi i\mathsf Q(\lambda)x},
\]
the sum over the points of the two cones, with one sign for both. The terms with $\mathsf Q(\lambda)>0$ are those of the first cone, and $\sum(-1)^{n+\nu}q^{\mathsf Q(\lambda)}$ over it is $q^{2c}\Np_{(\alpha,\beta)}(q^2)$; the others are those of the second cone, and $\sum(-1)^{n+\nu}Q^{-\mathsf Q(\lambda)}$ over it is $Q^{-2c}\Nm_{(\alpha,\beta)}(Q^2)$.

$\Phi_{a,b}$ is a Maass form by the criterion \cite[Theorem 1.2]{BLR}, whose hypotheses hold for every pair $(\alpha,\beta)$ (in \cite{BLR} they are verified for $\alpha=2k$ and $\alpha=0$). Let $\gamma=\bigl(\begin{smallmatrix}2p-1&2p'\\2p&2p'+1\end{smallmatrix}\bigr)$, the matrix of \cite[(2.8)]{BLR} for this parameter, and $\lambda^*=(-\lambda_1,\lambda_2)$. Since $pa_1=\alpha/2$ and $p'a_2=\beta/2$,
\[
\gamma a=a^*+(\alpha+\beta)(1,1),\quad \gamma a^*=a+(\beta-\alpha)(1,1),\quad \gamma b=b^*+(1,1),\quad \gamma b^*=b,
\]
and $\mathsf B(\,\cdot\,,(1,1))$ is integral on $a$, on $a^*$ and on $\Z^2$. Moreover $a\ne0$, and $a_1\pm a_2=(p'\alpha\pm p\beta)/(2pp')$ is not an integer, because $0<|p'\alpha\pm p\beta|<2pp'$ ($p'\alpha=\pm p\beta$ would give $p\mid\alpha$, so $\alpha=0$ and $\beta=0$; and $p'\alpha+p\beta\le2kp'+(2k-1)p$). This is the second alternative of \cite[Theorem 1.2]{BLR}. In that case its proof gives $2\widehat\Phi_{a,b}=\Phi_{a,b}+\Phi_{a^*,b^*}$ for the completed function $\widehat\Phi_{a,b}$ of \cite[Theorem 2.4]{Zw}, which is an eigenfunction of the Laplace operator with eigenvalue $1/4$ and transforms like a Maass form on a congruence subgroup (with a multiplier); and $\Phi_{a^*,b^*}=\Phi_{a,b}$ term by term, because $\lambda\mapsto\lambda^*$ maps $a+\Z^2$ onto $a^*+\Z^2$ and preserves $\mathsf Q$, the two weights and $\mathsf B(\lambda,b)=\mathsf B(\lambda^*,b^*)$.

Finally, by \cite[Proposition 3.2]{BLR},
\begin{align*}
2F_2(k,\ell;q)&=\sum_{n\ge0}\sum_{|\nu|\le n}(-1)^{n+\nu}q^{(k+1)n^2+kn-(p'\nu^2+\beta\nu)/2}\,(1-q^{2n+1}),\\
-F_4(k,\ell;q)&=2\sum_{n\ge1}\sum_{\nu=-n}^{n-1}(-1)^{n+\nu}q^{(k+1)n^2-(p'\nu^2+\beta\nu)/2}.
\end{align*}
For $\alpha=2k$ the exponent of \eqref{eq:Np} is $(k+1)n^2+kn-(p'\nu^2+\beta\nu)/2$, and $(k+1)n^2+kn+2n+1$ is its value at $-n-1$; the cone $|n+a_1|>|\nu+a_2|$ is $-n\le\nu\le n$ for $n\ge0$ and $n+1\le\nu\le-n-1$ for $n<0$, because $0<a_1-a_2$ (as $k(2k+1)>(k+1)\beta$) and $a_1+a_2<1$. So the first line is $\Np_{(2k,\beta)}$. For $\alpha=0$ the cone $|n|>|\nu+a_2|$ is $-|n|\le\nu\le|n|-1$, and the terms of $n$ and $-n$ are equal; so the second line is $\Np_{(0,\beta)}$. \qed

\section{Computations and formalisation}\label{sec:comp}

\subsection*{Formalisation}
The statements that enter the proofs of Theorems \ref{thm:C}, \ref{thm:D}, \ref{thm:E}, and of Theorem \ref{thm:A} given Lemma \ref{lem:pairs}, are formalised in Lean~4 (version 4.36.0, with Mathlib) in the project repository \url{https://github.com/Quasimondo/mock-theta-census}, folder \texttt{lean/}. Section \ref{sec:pos} is formalised for Laurent series in $q$ over any field, Sections \ref{sec:rule} to \ref{sec:rowsE} over $K((s))$ with $s=Q^{1/2}$, for a field $K$ in which $2\ne0$. The main declarations, in the namespace \texttt{MockTheta}, are the following.
\begin{itemize}
\item \texttt{V105.corollary9} (Theorem \ref{thm:A}; file \texttt{MockTheta/Corollary9.lean}) and \texttt{V128.theorem113\_closed} (Proposition \ref{prop:hecke}; \texttt{LemmaP104.lean}). Bailey's lemma is proved there in the two limits that are needed. The sequences $\beta_n$ are defined from the $\alpha_n$ by the Bailey relation; that they are the sums $H_n$ is Lemma \ref{lem:pairs}, which is not formalised.
\item \texttt{V152.theorem141} (Proposition \ref{prop:summable} and the convergence of the sums of Section \ref{sec:rows}), \texttt{V152.theorem143} (Proposition \ref{prop:collapse}) and \texttt{V152.corollary21} (Proposition \ref{prop:matrix}), all in \texttt{Corollary23.lean}; \texttt{RS.theorem146} (Theorem \ref{thm:rows}; \texttt{LemmaP137.lean}).
\item \texttt{V152.theorem147} (Proposition \ref{prop:B}; \texttt{Theorem147.lean}), \texttt{V152.theorem148} (the series $A_\alpha$; \texttt{Theorem148.lean}) and \texttt{V152.corollary28} (Theorem \ref{thm:C} for $k\ge2$; \texttt{Corollary28.lean}). For $k=1$ the theorem is reduced in Section \ref{sec:weights} to Theorem \ref{thm:B}, which is formalised with \cite{K1}.
\item \texttt{ZS.theorem211} (Theorem \ref{thm:Vct}; \texttt{LatticeA.lean}), \texttt{RS.theorem208\_rows} (Theorem \ref{thm:rows2}; \texttt{Theorem208.lean}), \texttt{V152.corollary63\_whole} (Theorem \ref{thm:D}; \texttt{Corollary63.lean}) and \texttt{V152.theorem214\_whole} (Theorem \ref{thm:E}; \texttt{Theorem214.lean}).
\end{itemize}
In the formalisation the rule is defined as the sum over the tuples with the polynomials of Lemma \ref{lem:R}. Not formalised: Lemma \ref{lem:pairs}; the convergence of the series for $|q|<1$; everything about Maass forms, that is the paragraph after \eqref{eq:Nm} and Proposition \ref{prop:maass2}; and the remarks. The statements about paths in Remark \ref{rem:lit} (b), which are not used here, are proved in the repository (addendum v271) and are formalised there (\texttt{N13.n13\_observationM112}, \texttt{N10.n10\_lemmaP366}, \texttt{N10.n10\_lemmaP367}). Each formal statement was compared with the written one by a second model; the comparison is the file \texttt{docs/lean-review.md} of the repository.

\subsection*{Computations}
The ancillary files contain seven programs in exact arithmetic (Python~3, no packages) with their logs. They test the statements from their definitions, for small $k$ and up to a power of $q$ or $Q$.
\begin{itemize}
\item \texttt{anc/verify\_paper.py} (Section \ref{sec:pos}; a few seconds): Lemma \ref{lem:pairs} for $n\le5$, Lemmas \ref{lem:unit} and \ref{lem:weights}, and Proposition \ref{prop:hecke} and Theorem \ref{thm:A} for $k\le3$ and every component, to $q^{60}$.
\item \texttt{anc/verify\_rule.py} (Section \ref{sec:rule}): the lattice values; Lemma \ref{lem:R} exactly for $k\le3$, $n\le4$; Lemma \ref{lem:E}; and Theorem \ref{thm:C} from Definition \ref{def:rule}, for $k\le3$ and every component, to $Q^{24}$.
\item \texttt{anc/verify\_collapse.py} (Section \ref{sec:collapse}): Lemmas \ref{lem:Xrec}, \ref{lem:Y}, \ref{lem:paths} and Proposition \ref{prop:collapse} for $k\le4$.
\item \texttt{anc/verify\_rows.py} (Section \ref{sec:rows}; about a minute): Lemmas \ref{lem:durfee}, \ref{lem:V}, \ref{lem:moments}, \ref{lem:theta2}, \ref{lem:fold} and Theorem \ref{thm:rows} for $k\le3$ below $Q^{40}$, and Proposition \ref{prop:matrix} together with Theorem \ref{thm:C} for every component below $Q^{16}$.
\item \texttt{anc/verify\_weights.py} (Section \ref{sec:weights}; half a minute): Lemmas \ref{lem:psit}, \ref{lem:mult} and \ref{lem:phit} to \ref{lem:pairs2}, and Theorem \ref{thm:C} for the series $A_\alpha$ from the two parts of its proof, for $k\le3$ below $Q^{18}$.
\item \texttt{anc/verify\_second.py} (Sections \ref{sec:second} to \ref{sec:rowsE}; about three minutes): Lemmas \ref{lem:tail}, \ref{lem:calA} and Corollary \ref{cor:V}; \eqref{eq:rule24} from the sums over the tuples for $k=2$; Theorems \ref{thm:D} and \ref{thm:rows2} for $k\le3$ below $Q^{40}$; Lemmas \ref{lem:xt} to \ref{lem:ELt}, Proposition \ref{prop:ysize} and Theorem \ref{thm:Vct} for $\kappa\le9$; Lemma \ref{lem:fold2}; Lemmas \ref{lem:omega} and \ref{lem:mult2}; Theorem \ref{thm:E} for $k\le3$ below $Q^{28}$ through \eqref{eq:ruleT}, and for $k=2$ from the sums over the tuples below $Q^{10}$; and the two computed statements of Remark \ref{rem:tilt} (c).
\item \texttt{anc/check\_literature.py}: the two statements of the literature that Remark \ref{rem:lit} (a) combines, \cite[Theorem 5]{Wa} for $k\le3$ and \cite[(1.3)]{BLR} for $k\le4$, $n\le4$, as quoted.
\end{itemize}
A second model read the proofs and tested the statements with programs of its own, which share no code with those above; they are in the repository (folder \texttt{papers/blr-negative-coefficients-all-k/review}). In the repository the theorems were also tested further than here, for instance Theorem \ref{thm:C} for $k=2,3$ below $Q^{300}$ and for $k=4$ below $Q^{100}$ (addendum v105).

\subsection*{Concordance}
The repository uses its own labels and, in places, other names. Theorem \ref{thm:A} is Theorem 113 with Corollary 9 there (addendum v105), and Lemma \ref{lem:weights} is Lemma P104 (v128). Proposition \ref{prop:summable} with Lemma \ref{lem:E} is Theorem 141 (a) (v145). Section \ref{sec:collapse} is Lemmas P120 to P122 and Theorem 143 (v146). Section \ref{sec:rows} is Lemma P117 and Corollary 20 (v143), Lemma P118 and Corollary 21 (v144), Lemma P134 (v150), and Lemmas P135 to P137, Theorem 146 and Corollary 27 (v151); Theorem \ref{thm:rows} is Theorem 146 and Proposition \ref{prop:matrix} is Corollary 21. Section \ref{sec:weights} is Lemmas P138, P139 and Theorem 147 (v152) for the series $B_\alpha$ and Lemma P140 (v152), Lemmas P141 to P144, Theorem 148 and Corollary 28 (v153) for the series $A_\alpha$. Section \ref{sec:second} is Lemma P204 (v195) and Lemmas P208, P209, Theorem 206 and Corollary 57 (v196). In Section \ref{sec:second2}, Lemmas \ref{lem:xt} and \ref{lem:yrec} are Lemmas P212, P213 and Theorem 209 (v199), Lemma \ref{lem:ELt} and Proposition \ref{prop:ysize} are Lemmas P214, P215 and Theorem 210 (v200), Theorem \ref{thm:Vct} is Theorem 211 (v200), Lemma \ref{lem:fold2} and Theorem \ref{thm:rows2} are Lemma P211 and Theorem 208 (v198), Theorem \ref{thm:D} is Corollary 63 and Corollary \ref{cor:hecke} is Corollary 62 (v200). In Section \ref{sec:rowsE}, Lemmas \ref{lem:omega} and \ref{lem:mult2} are Lemmas P220 to P222 (v202) and P223 (v203), Theorem \ref{thm:E} is Theorem 214 (v202), and the proof of Proposition \ref{prop:maass2} is Lemma P225 (v204).

The names differ as follows. The repository writes $s$ for $Q^{1/2}$, $p$ for $k+1$ in some of the addenda of Sections \ref{sec:collapse} and \ref{sec:rows}, $Y_\kappa(r,\rho)$ for the polynomials $V_\kappa(r,\rho)$, $\mathfrak M^3_\rho$ for $\mathfrak M'_\rho$, and $B^2_r$, $\psi_r$ for $T_r$, $\omega_r$. For the series $A_\alpha$ its index $\kappa$ is larger by one than the one used here. Its functional $\Lambda$ is the $\Lambda_-$ of Section \ref{sec:weights}.

\section*{Use of AI tools}

The proofs and the text of this paper were produced with AI systems (Claude Fable 5.2 and Claude Opus 5.5, Anthropic; Gemini Neon, Google), which also wrote the formalisation and the programs of Section \ref{sec:comp} and carried out the literature search. The author directed the project and is responsible for the content.

\end{document}